\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{needspace}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareFontFamily{U}{euf}{}
\DeclareFontShape{U}{euf}{m}{n}{<-> eufm10}{}
\DeclareFontShape{U}{euf}{b}{n}{<-> eufb10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={On the algebraic independence of functions satisfying nonlinear Mahler equations}}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\newtheorem{problem}[lemma]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Norm}{Norm}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\newcommand{\CV}{\mathrm{CV}}
\newcommand{\Puis}{\mathfrak{P}}
\newcommand{\Zalg}{\mathcal{Z}}
\newcommand{\Jet}{\mathcal{J}}

\title[Functions satisfying nonlinear Mahler equations]{On the algebraic independence of functions satisfying nonlinear Mahler equations}
\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}
\date{December 29, 2026}

\begin{document}

\begin{abstract}
Let $\tau$ be the substitution $z\mapsto z^d$ or its inverse, acting on Puiseux series. We give a criterion for the algebraic independence of solutions of towers of nonlinear Mahler equations $\tau f=\psi(f)$, with $\psi$ rational over a difference field. Over a base, a field with no proper finite $\tau$-stable extension, a solution is algebraic only if it lies in the base, and adjoining it gives a base again outside explicit ramification structures with nine signatures. A tower is independent if and only if no step lies in the closure of the earlier ones. Derivatives are independent unless the fiber carries an invariant affine connection or a first-order equation has a solution. For $G_{d,t}(z)=z+G_{d,t}(z^d)^t$ we determine all algebraic relations among all derivatives at all arguments $\xi z^q$, for any finite set of pairs $(d,t)$. We also prove independence for further towers, two of them over $z^k+z^d$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The results}\label{sec:introresults}

Let $d\ge2$. The substitution $\sigma\colon g(z)\mapsto g(z^d)$ is an
automorphism of the field of Puiseux series
\[
\mathfrak P=\bigcup_{n\ge1}\C((z^{1/n})),
\]
and it preserves the field $\mathcal Z=\bigcup_{n\ge1}\C(z^{1/n})$. Let
$\tau\in\{\sigma,\sigma^{-1}\}$. A nonlinear Mahler equation solved for
$f(z)$, or for $f(z^d)$, is a \emph{fiber} $\tau f=\psi(f)$, with $\psi$ a
rational function whose coefficients lie in a subfield $\Lambda$ of
$\mathfrak P$ with $\tau\Lambda=\Lambda$. Such fields are called inversive.
The coefficients may themselves be transcendental Mahler functions, such as
$U=\sum_{k\ge0}z^{d^k}$. This paper gives a criterion for the algebraic
independence of solutions of towers of fibers, and applies it.

The unit of the criterion is a \emph{base}: an inversive field
$\Lambda\supset\mathcal Z$ that has no finite extension
$\Lambda'\ne\Lambda$ in $\mathfrak P$ with $\tau\Lambda'\subset\Lambda'$.
The field $\mathcal Z$ is a base (Proposition~\ref{p7:prop:1.5}). Every
inversive field $\Lambda$ has a \emph{$\tau$-closure} $\Lambda^{\rm cl}$, the
union of its finite $\tau$-stable extensions, and this is a base when
$\Lambda\supset\mathcal Z$ (Lemma~\ref{p7:lem:1.4}). For a solution $f$ of a
fiber over $\Lambda$ we write $\Lambda\langle
f\rangle=\bigcup_k\Lambda(\tau^{-k}f)$, the inversive field generated by $f$.
Over a base, a solution of a fiber is algebraic only if it lies in the base
(Proposition~\ref{p7:prop:2.1}). If it does not, $\Lambda\langle f\rangle$ is
a base again unless the fiber carries an explicit structure. In degree $1$
this is a two-point invariant set, type (M). In degree at least $2$ it is a
ramification function with one of nine signatures, and the fiber is then
called \emph{geometrically special} (Definition~\ref{p7:def:admissible}).

\begin{theorem}[towers]\label{p7:thm:B}\label{thm:towers}
Let $\Lambda_0$ be a base and let $f_1,\dots,f_n\in\mathfrak P$ satisfy
$\tau f_i=\psi_i(f_i)$, with $\psi_i\in E_{i-1}(Y)$ rational of any degree,
where $E_i=\Lambda_0(f_1,\dots,f_i)$. Let $\Lambda_i$ be the $\tau$-closure
of $\Lambda_{i-1}\langle f_i\rangle$.
\begin{enumerate}
\item[(a)] The functions $f_1,\dots,f_n$ are algebraically independent over
$\Lambda_0$ if and only if $f_i\notin\Lambda_{i-1}$ for every $i$.
\item[(b)] If $f_i\notin\Lambda_{i-1}$, then
$\Lambda_i=\Lambda_{i-1}\langle f_i\rangle$, unless $\psi_i$ is of type (M)
(degree $1$) or geometrically special over $\Lambda_{i-1}$ with a form as in
Proposition~\ref{p7:prop:2.8}\textup{(a)}, \textup{(d)} (degree $\ge2$). In
that case $\Lambda_i$ is the union of the fields $M'\cdot\Lambda_{i-1}\langle
f_i\rangle$ of Proposition~\ref{p7:prop:2.8}\textup{(a)}. It is a finite
extension of $\Lambda_{i-1}\langle f_i\rangle$, except possibly for the types
(M), (P) and genus $1$. For the types (M) and (P) it is the union of the
radical extensions by $(c\,y)^{1/N}$ with $\gcd(N,t)=1$ and $c$ as in
Theorem~\ref{p7:thm:2.10}\textup{(a)}, and possibly there is none.
\item[(c)] Suppose that $\Lambda_j=\Lambda_{j-1}\langle f_j\rangle$ for every
$j<i$, for instance when no earlier step is of type (M) or geometrically
special. Then $\Lambda_{i-1}=\bigcup_k\tau^{-k}E_{i-1}$. For a Möbius
$\psi_i$, $f_i\in\Lambda_{i-1}$ if and only if $f_i\in E_{i-1}$. If all
earlier fibers are Möbius, then $\Lambda_{i-1}=E_{i-1}$.
\end{enumerate}
So for a tower as in \textup{(c)}, independence holds unless, at some step
$i$, the equation $\tau y=\psi_i(y)$ of the fiber has the solution $y=f_i$ in
$\bigcup_k\tau^{-k}E_{i-1}$.
\end{theorem}

Here type (P) is the power fiber $\tau f=b\,f^t$ with $t\ge2$
(Definition~\ref{p7:def:1.6}). Power and multiplicative fibers are decided
completely by Theorem~\ref{p7:thm:2.10}. For Möbius and unicritical fibers
$a+bY^t$ the only exceptions are the types (M) and (P)
(Theorem~\ref{p7:thm:2.5}), and pairs of such fibers are classified by
Theorem~\ref{p7:thm:2.7}. Pairs of rational fibers of degree at least $2$
are treated in Theorem~\ref{p7:thm:2.13}.

Derivatives are coded by jets. For a family $f_c$ with $\tau f_c=\psi_c(f_c)$
the functions $X_{(a,i)}=\delta^a\partial_c^if_c|_{c=0}$, with
$\delta=z\,d/dz$, form a \emph{jet solution} $F=(X_j)_{j\in\N^2}$ for the
\emph{jet lift} $\psi^\natural$ given by the jets of $\psi_c$ at
$ze^\varepsilon$ (Definition~\ref{p7:def:4.1}). Let $\kappa=d$ for
$\tau=\sigma^{-1}$ and $\kappa=1/d$ for $\tau=\sigma$. The basic indices are
$l=(1,0)$ and $l=(0,1)$. Put $\lambda_{(1,0)}=\kappa$ and
$\lambda_{(0,1)}=1$, and let $\psi_l\in\Lambda(Y)$ be the first-order jet of
$\psi$ in the direction $l$. Consider the conditions
\begin{itemize}
\item[(Conn)] there is no $r\in\Lambda(Y)$ with
$(r^\tau\circ\psi)\cdot\psi'=r+\psi''/\psi'$,
\item[(FO$_l$)] there is no $s\in\Lambda(Y)$ with
$s^\tau\circ\psi=\lambda_l\cdot(\psi'\cdot s+\psi_l)$,
\end{itemize}
where $r^\tau$ is $r$ with $\tau$ applied to the coefficients. A solution
$r$ is a $\tau$-invariant affine connection on the fiber. When $\delta\Lambda
\subset\Lambda$ and $X_{(k,0)}=\delta^kf$, the equation of (FO$_{(1,0)}$)
reads $s^\tau\circ\psi=\kappa\,(\psi's+\delta\psi)$, where $\delta\psi$ is
$\psi$ with $\delta$ applied to the coefficients. We call it
(FO$_\delta$). We also consider the equation
\[
(\mathrm{Proj})\qquad (q^\tau\circ\psi)\cdot\psi'^2=q+S_\psi,\qquad
q\in\Lambda(Y),
\]
where $S_\psi$ is the Schwarzian derivative of $\psi$. A solution is a
$\tau$-invariant projective structure on the fiber.

\begin{theorem}[jets]\label{thm:jets}
Let $\Lambda$ be inversive with $\mathcal Z\subset\Lambda\subset\mathfrak P$,
let $f\in\mathfrak P$ be transcendental over $\Lambda$ with $\tau f=\psi(f)$,
$\psi\in\Lambda(Y)$ of degree $\ge1$, and let $F=(X_j)$ be a jet solution
for a jet lift $\psi^\natural$.
\begin{enumerate}
\item[(a)] Assume \textup{(Conn)}, \textup{(FO$_{(1,0)}$)} and
\textup{(FO$_{(0,1)}$)}. Then for every finite $I\subset\N^2$ the $X_j$,
$j\in I$, are algebraically independent over $\Lambda$. For
$I\subset\N\times\{0\}$, respectively $I\subset\{0\}\times\N$, the condition
\textup{(FO$_{(0,1)}$)}, respectively \textup{(FO$_{(1,0)}$)}, is not needed.
\item[(b)] Let $\delta\Lambda\subset\Lambda$, take $X_{(k,0)}=\delta^kf$,
assume \textup{(Conn)}, and let $s$ solve \textup{(FO$_\delta$)}. Then $s$ is
unique. Put $y=\delta f-s(f)$.
\begin{enumerate}
\item[(i)] $\tau y=\kappa\psi'(f)\,y$, and $y=0$ or $y$ is transcendental
over $\Lambda(f)$. If $y=0$, all $\delta^kf$ lie in $\Lambda(f)$. If
$y\neq0$, then $\kappa\cdot\lc(\psi'(f))=1$, where $\lc$ is the leading
coefficient in $\mathfrak P$.
\item[(ii)] If $y\neq0$, then $f,\delta f,\delta^2f$ are algebraically
independent over $\Lambda$. If moreover \textup{(Proj)} has no solution,
then all $\delta^kf$, $k\ge0$, are algebraically independent over $\Lambda$.
\item[(iii)] If $y\neq0$ and $q$ solves \textup{(Proj)}, then
$\Lambda(f,\delta^kf:k\ge0)=\Lambda(f,\delta f,\delta^2f)$ has transcendence
degree exactly $3$ over $\Lambda$, with the relation
$\delta y_1-s''(f)\,y-y_1^2/2-q(f)\,y^2=0$, where $y_1=\delta y/y-s'(f)$.
\end{enumerate}
\end{enumerate}
So, under \textup{(Conn)} and with a solution of \textup{(FO$_\delta$)}, the
$\delta$-jets are independent if and only if $y\ne0$ and \textup{(Proj)} has
no solution.
\end{theorem}

For unicritical fibers $a+bY^t$ with $a\ne0$, and for Möbius fibers without
a finite invariant set, (Conn) holds and (FO$_l$) is a finite check
(Proposition~\ref{p7:prop:4.4}). Unicritical fibers with $a\ne0$ have no
invariant projective structure (Corollary~\ref{p7:cor:4.9}). The resonant
case of (b) occurs for the inverse Böttcher functions, whose
$\delta$-jets are all independent (Theorem~\ref{p7:thm:4.10}).

The next theorem concerns the simplest nonlinear Mahler functions. A
\emph{law} is a pair $\lambda=(d,t)$ of integers $d,t\ge2$. Its function
$G_\lambda\in z\Z_{\ge0}[[z]]$ is the solution of
\[
G_\lambda(z)=z+G_\lambda(z^d)^t,
\]
and we put $G_{\lambda,j}=(z\,d/dz)^jG_\lambda$ and $H_\lambda=dt-1$. An
\emph{argument} is an element $x=\xi z^q$ of $\mathcal Z$ with $\xi$ a root
of unity and $q\in\Q_{>0}$. A \emph{reading} is the element
$G_{\lambda,j}(x)\in\mathfrak P$ obtained by substituting $x$ for $z$ in
$G_{\lambda,j}$. Two arguments $x$, $y$ are \emph{$\lambda$-linked} if
$x^{d^u}=\omega\,y^{d^v}$ for some integers $u,v\ge0$ and some $\omega$ with
$\omega^{H_\lambda}=1$. This is an equivalence relation. A \emph{slot} is a
pair $(\lambda,c)$ of a law and a $\lambda$-linkage class. The readings of a
slot are tied by two rules: $G_{\lambda,j}(\omega x)=\omega\,
G_{\lambda,j}(x)$ for $\omega^{H_\lambda}=1$, and $(z\,d/dz)^j$ of the
equation of $G_\lambda$, which expresses $G_{\lambda,j}(x)$ through the
$G_{\lambda,\ell}(x^d)$ with $\ell\le j$. Given a finite list of readings
$G_{\lambda_s,j_s}(x_s)$, $1\le s\le S$, each slot that occurs has a
\emph{terminal} $x^*=x^*_{\lambda,c}$, an argument of the class from which every
listed argument $x$ of the slot is reached as $x^{d^u}=\omega x^*$ with
$u\ge0$ and $\omega^{H_\lambda}=1$. The two rules express the $s$-th reading as a polynomial
$B_s$ over $\mathcal Z$ in the readings $G_{\lambda,\ell}$ at the
terminals (Section~\ref{sec:readings}).

\begin{theorem}[the functions $G_{d,t}$]\label{thm:laws}\leavevmode
\begin{enumerate}
\item[(i)] Choose one argument $x_{\lambda,c}$ in every slot $(\lambda,c)$,
over all laws $\lambda$. The readings $G_{\lambda,j}(x_{\lambda,c})$, over
all slots and all $j\ge0$, are algebraically independent over $\mathcal Z$.
\item[(ii)] For every finite list of readings, the ideal of all polynomial
relations over $\mathcal Z$ among them is the kernel of the homomorphism of
$\mathcal Z$-algebras
\[
\mathcal Z[Y_1,\dots,Y_S]\longrightarrow\mathcal Z[T_{\lambda,c,\ell}],\qquad
Y_s\longmapsto B_s ,
\]
where $T_{\lambda,c,\ell}$ stands for $G_{\lambda,\ell}(x^*_{\lambda,c})$. In
particular, two values $G_\lambda(x)$ and $G_{\lambda'}(y)$ are algebraically
dependent over $\mathcal Z$ if and only if $\lambda=\lambda'$ and $x$ and $y$
are $\lambda$-linked.
\item[(iii)] Suppose that for each slot of the list the list contains
$G_{\lambda,0}(x),\dots,G_{\lambda,k}(x)$ at one argument $x$ of the slot,
where $k=k_{\lambda,c}$ is the largest order listed in the slot. Then the
transcendence degree over $\mathcal Z$ of the field generated by the list is
$\sum_{(\lambda,c)}(k_{\lambda,c}+1)$.
\end{enumerate}
\end{theorem}

For one law and the argument $z$, part (i) says that
$G,\delta G,\delta^2G,\dots$ are algebraically independent over $\mathcal Z$,
hence that $z,G,\delta G,\dots$ are algebraically independent over $\C$
(Section~\ref{sec:lawsremarks}).

The last theorem collects further families. Let $U=\sum_{k\ge0}z^{d^k}$ and
$U_a=\delta^aU$, and let $t\ge2$. For $p=z^d$ or $p=z^k+z^d$ we write
$F\circ p$ for $F(p(z))$.

\begin{theorem}[families]\label{thm:families}\leavevmode
\begin{enumerate}
\item[(a)] For every $m$ the functions $z,U_0,\dots,U_m$ are algebraically
independent over $\C$, and $\Lambda_U=\mathcal Z(U_a:a\ge0)$ is a base.
\item[(b)] Let $W_c\in\Z_{\ge0}[[z,c]]$ be the solution without constant
term of $W_c=U+c+(\sigma W_c)^t$. The functions $z$, $\delta^aU$ and
$\delta^a\partial_c^iW_c|_{c=0}$, $a,i\ge0$, are algebraically independent
over $\C$.
\item[(c)] Let $K_c\in(z,c)\Z[[z,c]]$ solve $K_c\cdot(1+\sigma K_c)=U+c$. The
functions $z$, $\delta^aU$ and $\delta^a\partial_c^iK_c|_{c=0}$, $a,i\ge0$,
are algebraically independent over $\C$.
\item[(d)] Let $V\in\Z[[z]]$ solve $V=1+U\cdot\sigma V$. Then
$z,U_0,\dots,U_m,V$ are algebraically independent over $\C$ for every $m$.
\item[(e)] Let $A,B\in z\Z[[z]]$ solve $A=z+A(z^d)^2+B(z^d)^2$ and
$B=z+A(z^d)B(z^d)$. Then $z,A,B$ are algebraically independent over $\C$.
\item[(f)] Let $p=z^d$, or $p=z^k+z^d$ with $d>k\ge2$, and let $F\in
z\Z_{\ge0}[[z]]$ solve $F=z+(F\circ p)^2+F\circ p\circ p$. Then $z,F,F\circ
p$ are algebraically independent over $\C$.
\item[(g)] For the same $p$, let $A,B$ with $A(0)=B(0)=1$ solve
$A=z-1+B\circ p+(A\circ p)^4$ and $B=(A\circ p)^2$. Then $z,A,B$ are
algebraically independent over $\C$.
\end{enumerate}
\end{theorem}

All series of Theorem~\ref{thm:families} have integer coefficients, so by
Lemma~\ref{lem:coefficients} their independence over $\C$ is independence
over $\Q$. The series of (f) and (g) converge on the disc $|z|<z_*$ bounded
by the positive fixed point $z_*$ of $p$, and those of (e) on $|z|<1$
(Lemmas~\ref{p7:lem:7.5.8} and~\ref{p8:lem:6.2}).

These statements are the functional input of Mahler's method. The value
theorems for nonlinear Mahler functions in \cite{Litsey07039} assume the
algebraic independence of the functions over $\C$ and pass from it to values
at algebraic points. The criterion uses that $z\mapsto z^d$ induces an
automorphism of $\mathfrak P$ that preserves $\mathcal Z$. For $p=z^k+z^d$
the substitution $g\mapsto g\circ p$ does not preserve $\mathcal Z$, so there
is no base. We prove independence of two towers by an argument that uses no
automorphism preserving $\mathcal Z$.

\subsection{Earlier work}\label{sec:introlit}

\emph{Autonomous equations.} For equations $f(p(z))=q(f(z))$ with polynomial
or rational $p$ and $q$, the results concern hypertranscendence: Becker and
Bergweiler \cite{BB95}, Aschenbrenner and Bergweiler
\cite{AschenbrennerBergweiler}, and the survey of Fernandes \cite{Fernandes}.

\emph{Linear Mahler equations.} For linear equations the difference Galois
theory of Dreyfus, Hardouin and Roques \cite{DHR}, of Adamczewski, Dreyfus
and Hardouin \cite{ADH}, and of Adamczewski, Dreyfus, Hardouin and Wibmer
\cite{ADHW} decides hypertranscendence and algebraic independence. The
Brent, Coons and Zudilin proved that $F(z)$,
$F(z^4)$, $F'(z)$ and $F'(z^4)$ are algebraically independent over $\C(z)$
for the Dilcher--Stolarsky function
$F(z)=(1+z+z^2)F(z^4)-z^4F(z^{16})$. They expect all derivatives to be
independent, and note that present methods seem inadequate for this
\cite{BCZ16}.

\emph{Polynomial type and several bases.} Medvedev, Nguyen and Scanlon call a
Puiseux series $f$ \emph{$p$-Mahler of non-exceptional polynomial type} if
$f(t^p)=P(f(t))$ for a polynomial $P$ over $\C(t)^{\rm alg}$ of degree at
least $2$ that is not conjugate to a monomial or to $\pm$ a Chebyshev
polynomial, for $p\in\Q_{>0}\setminus\{1\}$ \cite{MNS}. Mahler's case is
$p=1/d$. They prove that a $p$-Mahler and a $q$-Mahler function of
non-exceptional polynomial type are algebraically independent over $\C(t)$
when $p$ and $q$ are multiplicatively independent
\cite[Theorem~1.1]{MNS}. More generally such a function is independent from
any functions that satisfy difference equations for an independent
substitution \cite[Theorem~1.2]{MNS}. Their proof rests on a classification
of the skew-invariant curves of $(P,P^\tau)$ as lines or skew-twist curves
\cite[Theorem~1.3]{MNS}, which refines the classification of invariant
varieties of split polynomial dynamical systems by Medvedev and Scanlon
\cite{MedvedevScanlon14}. The functions $G_{d,t}(z^q)$ are
$1/d$-Mahler of non-exceptional polynomial type
(Section~\ref{sec:lawsremarks}). So the independence over $\C(z)$, equivalently over
$\mathcal Z$, of two values of laws whose degrees are multiplicatively
independent is a case of \cite[Theorem~1.1]{MNS}. The independence of one
value from several values of laws that share a substitution independent of
its own holds over $\C(z)^{\rm alg}\supset\mathcal Z$ by
\cite[Theorem~1.2]{MNS}, applied as in \cite[Section~3]{MNS}. Everything else in Theorem~\ref{thm:laws} is new:
arguments of one law, all rotations and rescalings, commensurable laws, the
joint independence of three or more laws, all derivatives, and the complete
ideal of relations.

\emph{Values.} The value theorems for nonlinear Mahler functions of
\cite{Litsey07039} take the algebraic independence of the functions as a
hypothesis. Theorems~\ref{thm:laws} and~\ref{thm:families} supply it for the
families treated there.

\subsection{What is needed beyond the existing methods}\label{sec:introneeded}

The difference Galois theory of linear equations does not apply to
nonlinear fibers. The theorem of Medvedev, Nguyen and Scanlon needs two
independent substitutions and a polynomial fiber with coefficients in
$\C(t)^{\rm alg}$. For one substitution, with rational fibers whose
coefficients are themselves transcendental, as in $W=U+(\sigma W)^t$, three
things are needed. The first is a replacement for the Galois group: a
description of the finite $\tau$-stable extensions of the field generated by
a solution. The second is a way to add derivatives, which satisfy affine
equations over the fiber but are not covered by the scalar theory. The third
is an independence statement across several arguments of one function, where
all fibers share the same substitution, and across laws without a common
substitution. For towers that are not triangular, and for transformations
$p$ other than $z^d$, a fourth input is needed: an argument that does not use
bases, since the substitution $g\mapsto g\circ p$ does not preserve
$\mathcal Z$.

\subsection{The new ideas}\label{sec:introideas}

\begin{enumerate}
\item \emph{Bases and descent.} A proper finite $\tau$-stable extension of
$\Lambda\langle f\rangle$ over a base descends to a function field of one
variable over $\bar\Lambda$ with an endomorphism lifting $\tau$
(Lemma~\ref{p7:lem:2.2}). Abhyankar's lemma then constrains its ramification
along the dynamics of \mbox{$\nu=\tau^{-1}\circ\psi$}.
\item \emph{Signatures.} The covers that obstruct a base are Galois of genus
$0$ or $1$, and their ramification functions satisfy one compatibility
condition with the fiber. This leaves nine signatures
(Proposition~\ref{p7:prop:2.8}). Power and multiplicative fibers are decided
completely by a Kummer argument (Theorem~\ref{p7:thm:2.10}).
\item \emph{Towers with explicit closures.} Independence of a tower is
membership in an explicitly described closure, step by step
(Theorem~\ref{thm:towers}).
\item \emph{Jets.} The jets of a solution form a triangular affine tower over
the fiber. An induction on the index set reduces every relation to an
invariant affine connection or a first-order solution
(Theorem~\ref{thm:jets}(a)). In the resonant $\delta$-direction a change of
derivation removes the first-order solution, and the higher jets form a
formal tower whose second-order term is a projective connection
(Theorem~\ref{thm:jets}(b)).
\item \emph{Chain polynomials and flags of differentials.} The readings of a
law at shifted arguments satisfy polynomial fibers whose critical points have
explicit infinite orbits. A right-factor lemma for these chain polynomials
shows that two of them are dependent over a base only when they are linked
readings of one law (Lemma~\ref{lem:pairG}). Across laws without a common
substitution, each slot contributes a flag of Kähler differentials, and the
substitution adapted to one block moves every flag of every other block in an
infinite orbit (Section~\ref{sec:blocksdiff}).
\item \emph{Pole orders without descent.} For non-triangular towers a relation
of transcendence degree $1$ gives plane curves of bounded degree carried into
each other by the transport. Divisibility of ideals replaces Galois descent,
and the pole orders at a place at infinity grow geometrically
(Lemma~\ref{p7:lem:H}). This works for $p=z^k+z^d$ as well as for $z^d$.
\end{enumerate}

\subsection{Organization and notation}\label{sec:introorg}

Section~\ref{p7:sec:7.1} fixes the framework, proves that $\mathcal Z$ is a
base and compares independence over $\C$, over a field of coefficients and
over $\mathcal Z$. Section~\ref{p7:sec:7.2} studies one fiber over a base,
and Section~\ref{sec:pairs} pairs of fibers. Section~\ref{p7:sec:7.3} proves
Theorem~\ref{thm:towers} and gives tools for affine towers and block
transports. Section~\ref{p7:sec:7.4} proves Theorem~\ref{thm:jets}.
Section~\ref{sec:laws} proves Theorem~\ref{thm:laws}.
Sections~\ref{p7:sec:7.5} and~\ref{sec:blocks} prove
Theorem~\ref{thm:families}, parts (a)--(d) and (e)--(g) respectively.
Section~\ref{p11:sec:open} lists open problems.

We write $\delta=z\,d/dz$. For $g\ne0$ in $\mathfrak P$, $\ord g$ is its
least exponent and $\lc(g)$ its coefficient. The letter $\tau$ always denotes
$\sigma$ or $\sigma^{-1}$, except in Section~\ref{sec:laws}, where it is the
inverse of the substitution $z\mapsto z^D$ for a suitable power $D$.
\section{The framework}\label{p7:sec:7.1}

This section fixes the difference fields in which the criterion is
formulated. It proves that $\mathcal Z$ is a base, compares independence over
$\C$, over a field of coefficients and over $\mathcal Z$, introduces the map
$\nu$ attached to a fiber, and disposes of two degenerate fibers whose
solutions are never transcendental.

Throughout Sections~\ref{p7:sec:7.1}--\ref{p7:sec:7.4} we fix $d\ge2$. Letters
such as $n$, $e$, $E_k$, $\lambda$ and $\rho$ are defined locally in each
statement and proof.

\begin{definition}\label{p7:def:1.1}
The field $\mathfrak P=\bigcup_{n\ge1}\C((z^{1/n}))$ of Puiseux series is
algebraically closed, and it contains
$\mathcal Z=\bigcup_{n\ge1}\C(z^{1/n})$. The rule $\sigma(z^{1/n})=z^{d/n}$
defines an automorphism $\sigma$ of $\mathfrak P$, the substitution
$g(z)\mapsto g(z^d)$. The letter $\tau$ denotes $\sigma$ or
$\sigma^{-1}$. We write $\delta=z\,d/dz$. For $g\neq0$ in $\mathfrak P$,
$\ord g\in\Q$ is the least exponent of $g$ and $\lc(g)$ its coefficient. Then
$\ord(\tau g)=d^{\pm1}\ord g$ and $\lc(\tau g)=\lc(g)$. For a rational
function $r$ with coefficients in $\mathfrak P$, $r^\tau$ is $r$ with $\tau$
applied to the coefficients. A backward equation $f=\varphi(\sigma f)$ is the
equation $\tau f=\psi(f)$ for $\tau=\sigma^{-1}$ and $\psi=\varphi^\tau$, and
a forward equation $\sigma f=\psi(f)$ is the case $\tau=\sigma$. So every
equation below is written $\tau f=\psi(f)$.
\end{definition}

Two elementary facts on orders and leading coefficients are used throughout.

\begin{lemma}\label{p7:lem:C}
Let $g\in\mathfrak P$, $\lambda\in\C^\times$ and $N\ge1$ with
$g=\lambda\,\tau^Ng$. Then $g\in\C$, and $g=0$ unless $\lambda=1$.
\end{lemma}

\begin{proof}
Let $g\neq0$. The identity $\ord g=d^{\pm N}\ord g$ gives $\ord g=0$, and
$\lc(g)=\lambda\lc(g)$ gives $\lambda=1$. Then $g-\lc(g)$ satisfies the same
identity. It has nonzero order unless it is $0$. So $g=\lc(g)\in\C$.
\end{proof}

\begin{lemma}\label{p7:lem:Hlc}
If $A,y\in\mathfrak P^\times$ and $\tau y=A\,y$, then $\lc(A)=1$.
\end{lemma}

\begin{proof}
Compare leading coefficients: $\lc(y)=\lc(\tau y)=\lc(A)\lc(y)$.
\end{proof}

The next notions are those of difference algebra \cite{Levin08}.

\begin{definition}\label{p7:def:1.2}
A \emph{$\tau$-field} is a subfield $E\subset\mathfrak P$ with $\tau
E\subset E$. It is \emph{inversive} if $\tau E=E$. For a $\tau$-field $E$,
$E^{\mathrm{inv}}=\bigcup_k\tau^{-k}E$ is its \emph{inversive closure}.
\end{definition}

\begin{lemma}\label{p7:lem:1.2}\leavevmode
\begin{enumerate}
\item[(a)] Let $E$ be inversive and let $E'\supset E$ be a finite extension
with $\tau E'\subset E'$. Then $\tau E'=E'$.
\item[(b)] The algebraic closure $\bar E$ of an inversive field $E$ in
$\mathfrak P$ is inversive.
\item[(c)] For a $\tau$-field $E$, $E^{\mathrm{inv}}$ is the least inversive
field containing $E$.
\item[(d)] The finite $\tau$-stable extensions of an inversive field are the
same for $\tau=\sigma$ and for $\tau=\sigma^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\tau E'$ contains $\tau E=E$ and has the same degree over $\tau E=E$ as
$E'$ has over $E$. So $\tau E'=E'$. (b) $\tau$ is an automorphism of
$\mathfrak P$, so $\tau\bar E$ is the algebraic closure of $\tau E=E$. (c) The
union is a field because $\tau^{-k}E\subset\tau^{-k-1}E$, it is inversive,
and every inversive field containing $E$ contains each $\tau^{-k}E$. (d) By
(a), a finite extension stable under $\sigma$ satisfies $\sigma E'=E'$, so it
is stable under $\sigma^{-1}$, and conversely.
\end{proof}

\begin{definition}\label{p7:def:base}
An inversive $\tau$-field $\Lambda$ is \emph{$\tau$-closed} if it has no
finite extension $\Lambda'\neq\Lambda$ in $\mathfrak P$ with
$\tau\Lambda'\subset\Lambda'$. A \emph{base} is a $\tau$-closed inversive
field containing $\mathcal Z$.
\end{definition}

By Lemma~\ref{p7:lem:1.2}(d) the notion of a base is the same for
$\tau=\sigma$ and for $\tau=\sigma^{-1}$.

\begin{lemma}[$\tau$-closure]\label{p7:lem:1.4}
Let $\Lambda$ be inversive. The union $\Lambda^{\mathrm{cl}}$ of all finite
extensions $\Lambda'\subset\mathfrak P$ of $\Lambda$ with
$\tau\Lambda'\subset\Lambda'$ is an inversive $\tau$-closed field, algebraic
over $\Lambda$. The union of an increasing chain of $\tau$-closed fields is
$\tau$-closed.
\end{lemma}

\begin{proof}
The compositum of two finite $\tau$-stable extensions is one. So
$\Lambda^{\mathrm{cl}}$ is a field, and it is inversive by
Lemma~\ref{p7:lem:1.2}(a). Let $M=\Lambda^{\mathrm{cl}}(\theta)$ be finite
over $\Lambda^{\mathrm{cl}}$ with $\tau M\subset M$. Since
$\tau\theta\in\bigcup\Lambda'(\theta)$, one can choose a finite $\tau$-stable
$\Lambda_1\subset\Lambda^{\mathrm{cl}}$ that contains the coefficients of the
minimal polynomial of $\theta$ over $\Lambda^{\mathrm{cl}}$ and satisfies
$\tau\theta\in\Lambda_1(\theta)$. Then $\Lambda_1(\theta)$ is finite over
$\Lambda$ and $\tau$-stable. So $\theta\in\Lambda^{\mathrm{cl}}$. The second
statement is proved in the same way.
\end{proof}

\begin{proposition}\label{p7:prop:1.5}
The field $\mathcal Z=\bigcup_n\C(z^{1/n})$ is a base.
\end{proposition}

\begin{proof}
Clearly $\tau\mathcal Z=\mathcal Z$. Let $L'=\mathcal Z(\theta)$ be a finite
extension of degree $N$ with $\sigma L'=L'$ (Lemma~\ref{p7:lem:1.2}). Put
$F_n=\C(s_n)$ with $s_n=z^{1/n}$. Choose $n$ such that the minimal polynomial
of $\theta$ over $\mathcal Z$ has coefficients in $F_n$, and a multiple $m$
of $n$ with $\sigma\theta\in K_m:=F_m(\theta)$. Then $[K_m:F_m]=N$ for all
multiples $m$ of $n$. Let $B_m\subset\C^\times$ be the set of branch points
of $K_m/F_m$ in the coordinate $s_m$, other than $0$ and $\infty$. Since
$K_m=K_nF_m$, and $F_m/F_n$ (with $s_n=s_m^{m/n}$) is unramified over
$\C^\times$,
\[
B_m=\{b: b^{m/n}\in B_n\}.
\]
The isomorphism $\sigma\colon K_n\to\sigma K_n=\C(s_n^d)(\sigma\theta)$
carries $s_n$ to $w=s_n^d$. So $\sigma K_n/\C(w)$ has branch set $B_n$ in the
coordinate $w$. The element $\sigma\theta$ has degree $N$ over $\mathcal Z$,
because $\sigma$ is an automorphism of $L'$ preserving $\mathcal Z$. Hence
it has degree $N$ over $F_m$. So $\sigma K_n\cdot F_m\subset K_m$ are both of
degree $N$ over $F_m$, and they are equal. Since $w=s_m^{dm/n}$, this gives
\[
B_m=\{b: b^{dm/n}\in B_n\}.
\]
Let $\beta\in B_n$. Every $b$ with $b^{dm/n}=\beta$ lies in $B_m$. So every
$d$-th root $b^{m/n}$ of $\beta$ lies in $B_n$. Then $B_n$ contains all
$d^k$-th roots of $\beta$ for all $k$, an infinite set. So $B_n=\emptyset$.
Thus $K_n/\C(s_n)$ is unramified outside $\{0,\infty\}$, so
$K_n=\C(s_n^{1/N'})$ for some $N'$, and $\theta\in\mathcal Z$.
\end{proof}

The theorems on functions are stated over $\mathcal Z$ or over $\C$, together
with $z$. The next two lemmas compare these statements with each other and
with statements over a smaller field of coefficients.

\begin{lemma}[independence over $\C$ and over $\mathcal Z$]\label{p7:rem:3.2}
Let $f_1,\dots,f_n\in\mathfrak P$. Then $z,f_1,\dots,f_n$ are algebraically
independent over $\C$ if and only if $f_1,\dots,f_n$ are algebraically
independent over $\mathcal Z$. Moreover, if $L\subset\C((z))$ is a field and
$g\in\C((z))\cap L(z^{1/n})$, then $g\in L$. So, for series in $\C((z))$,
membership in $\mathcal Z(f_1,\dots,f_n)$ is membership in
$\C(z,f_1,\dots,f_n)$.
\end{lemma}

\begin{proof}
The field $\mathcal Z$ is algebraic over $\C(z)$, so the transcendence degree
of $\mathcal Z(f_1,\dots,f_n)$ over $\mathcal Z$ equals that of
$\C(z,f_1,\dots,f_n)$ over $\C(z)$. For the second statement, the
automorphism $z^{1/n}\mapsto e^{2\pi i/n}z^{1/n}$ of $\C((z^{1/n}))$ fixes $L$
and $g$, and it generates $\Gal(L(z^{1/n})/L)$. Apply the second statement
with $L=\C(z,f_1,\dots,f_n)$ for the last one.
\end{proof}

\begin{lemma}[coefficients]\label{lem:coefficients}
Let $K_0\subset\C$ be a field and $f_1,\dots,f_n\in K_0[[z]]$. Then
$z,f_1,\dots,f_n$ are algebraically independent over $\C$ if and only if they
are algebraically independent over $K_0$.
\end{lemma}

\begin{proof}
A relation over $K_0$ is a relation over $\C$. Conversely, let $F\ne0$ be a
polynomial over $\C$ of total degree at most $N$ with $F(z,f_1,\dots,f_n)=0$.
Its coefficients $c_\alpha$, indexed by the finitely many monomials of degree
at most $N$, solve the linear system
\[
\sum_\alpha a_{\alpha,m}\,c_\alpha=0\qquad(m\ge0),
\]
where $a_{\alpha,m}\in K_0$ is the coefficient of $z^m$ in the monomial
$\alpha$ evaluated at $(z,f_1,\dots,f_n)$. The solution space of this system
over a field $E\supset K_0$ is the kernel of finitely many of its rows, chosen
over $K_0$ of maximal rank. A finite system with coefficients in $K_0$ has the
same rank over $K_0$ and over $\C$. So a nonzero solution over $\C$ gives a
nonzero solution over $K_0$.
\end{proof}

Lemma~\ref{lem:coefficients} concerns the functions. It says nothing about
fields of coefficients of the equations in the results over a base. All
functions of Theorem~\ref{thm:families} have integer coefficients, so their
independence over $\C$ is their independence over $\Q$, and over every field
of characteristic~$0$ into which the coefficients are mapped.

\begin{definition}[fibers and the map $\nu$]\label{p7:def:1.6}
Let $\Lambda$ be inversive, $K=\bar\Lambda$ (so $\tau K=K$), and
$\psi\in\Lambda(Y)$ of degree $t\ge1$. An equation $\tau f=\psi(f)$ is called
a \emph{fiber} over $\Lambda$. Put
\[
\nu=\tau^{-1}\circ\psi\colon\PP^1(K)\to\PP^1(K),\qquad e(p)=e_\psi(p)
\ \text{(the ramification index of $\psi$ at $p$)}.
\]
Every point has $t$ preimages under $\nu$ counted with $e$, and
$\ord_p(r^\tau\circ\psi)=e(p)\cdot\ord_{\nu(p)}(r)$ for $r\in K(Y)$. If
$f\in\mathfrak P$ is transcendental over $\Lambda$ with $\tau f=\psi(f)$, the
endomorphism $\tau$ of $K(f)=K(Y)$ is $r\mapsto r^\tau\circ\psi$. A finite
set $P$ is \emph{$\nu$-invariant} if $\nu(P)=P$, that is, if
$\psi(P)=\tau(P)$. $\Crit\psi$ is the set of $p$ with $e(p)>1$.

\emph{Types of a Möbius fiber.} Let $\psi\in\PGL_2(\Lambda)$, so that $\nu$
is a bijection. The fiber is of type (G0) if it has no finite invariant set.
It is \emph{affine} if it has exactly one invariant point in total. It is of
type (M) if it has a two-point invariant set.

\emph{Unicritical fibers.} Let $\psi=a+bY^t$ with $t\ge2$. Then
$\Crit\psi=\{0,\infty\}$, $\nu(\infty)=\infty$, $\nu(0)=c_1:=\tau^{-1}(a)$,
$\nu^{-1}(\infty)=\{\infty\}$, $\nu^{-1}(c_1)=\{0\}$, and every other point
has $t$ distinct preimages. The fiber is a \emph{power fiber} if $a=0$, and a
\emph{Chebyshev fiber} if $t=2$ and $b\,c_1^2=-2a$ with $a\neq0$. In backward
form $f=\alpha+\beta(\sigma f)^t$ (so $\tau=\sigma^{-1}$, $\alpha=\sigma a$,
$\beta=\sigma b$) one has $c_1=\alpha$, and the two conditions read
$\alpha=0$ and $\beta\,\sigma(\alpha)^2=-2\alpha$. The sequence
$c_{k+1}=\nu(c_k)$ is the Picard iteration $c_{k+1}=\alpha+\beta\,\sigma(c_k)^t$
started at $c_0=0$.

\emph{The class $\mathcal C$.} It consists of the Möbius fibers ($t=1$) and
the unicritical fibers. A fiber $f\notin\Lambda$ of $\mathcal C$ over a base
is of \emph{type} (P) if it is a power fiber, and it is \emph{generic} if it
is neither of type (M) nor of type (P).
\end{definition}

From now on until the end of Section~\ref{p7:sec:7.4}, $K$ denotes an
algebraic closure $\bar\Lambda$ of the field $\Lambda$ under consideration.

\begin{lemma}[Chebyshev and constant fibers have no transcendental
solutions]\label{p7:lem:1.7}
Let $\Lambda\supset\mathcal Z$ be inversive.
\begin{enumerate}
\item[(a)] If $\psi=a+bY^2$ is a Chebyshev fiber, $f\in\mathfrak P$ and $\tau
f=\psi(f)$, then $f\in\Lambda$.
\item[(b)] If $\tau=\sigma^{-1}$, $a',b'\in\C$ with $a'b'\neq0$, $t\ge2$,
$g\in\mathfrak P$ and $\tau g=a'+b'g^t$, then $g\in\C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $g=f/c_1$ satisfies $\tau g=(a+bc_1^2g^2)/\tau(c_1)=1-2g^2$.
Choose $w\in\mathfrak P$ with $w+w^{-1}=-2g$. Then
$\tau w+(\tau w)^{-1}=-2+4g^2=w^2+w^{-2}$, so $\tau w=w^2$ or $\tau
w=w^{-2}$. Write $w=\gamma z^q(1+u)$ with $\ord u>0$ or $u=0$. If $\tau
w=w^2$, then $\gamma=\gamma^2$ and $q\,d^{\pm1}=2q$, and $1+\tau u=(1+u)^2$
forces $u=0$ by comparing orders. So $w=z^q\in\mathcal Z$. If $\tau
w=w^{-2}$, then $q\,d^{\pm1}=-2q$ gives $q=0$, and again $u=0$, so $w\in\C$.
Hence $g\in\mathcal Z$ and $f=c_1g\in\Lambda$.

(b) Let $q=\ord g$. If $q<0$, then $q/d=tq$, which is impossible. If $q>0$,
then $\ord(\tau g)>0=\ord(a'+b'g^t)$, which is impossible. Let $q=0$. Write
$g=g_0+u$ with $g_0=a'+b'g_0^t$. If $u\neq0$, then $\tau
u=b'((g_0+u)^t-g_0^t)$ has order at least $\ord u$, while
$\ord(\tau u)=\ord(u)/d<\ord u$. This is impossible. So $g=g_0\in\C$.
\end{proof}

For $\tau=\sigma$ and $t=d$, part (b) is false. The inverse Böttcher function
of $a'+b'Y^d$ is a nonconstant solution with a pole at $0$
(Theorem~\ref{p7:thm:4.10}).
\section{One fiber over a base}\label{p7:sec:7.2}

This section studies one fiber $\tau f=\psi(f)$ over a base $\Lambda$. It
decides when $f$ is algebraic over $\Lambda$, and when adjoining $f$ gives a
base again. The first statement, Proposition~\ref{p7:prop:2.1}, is immediate
from the definition of a base. The rest rests on one construction. A proper finite $\tau$-stable extension of
$\Lambda\langle f\rangle$ descends to a function field of one variable over
$\bar\Lambda$ with an endomorphism lifting $\tau$, and the ramification of
this cover is constrained by Abhyankar's lemma. For Möbius and unicritical
fibers the constraint leaves only the types (M) and (P).

\subsection{Descent, and the class \texorpdfstring{$\mathcal C$}{C}}\label{sec:descent}

\begin{proposition}\label{p7:prop:2.1}
Let $\Lambda$ be a base, $\psi\in\Lambda(Y)$ nonconstant, and
$f\in\mathfrak P$ with $\tau f=\psi(f)$. Then $f$ is algebraic over $\Lambda$
if and only if $f\in\Lambda$.
\end{proposition}

\begin{proof}
If $f$ is algebraic, then $\Lambda(f)$ is a finite extension of $\Lambda$, and
$\tau\Lambda(f)=\Lambda(\psi(f))\subset\Lambda(f)$. So $\Lambda(f)=\Lambda$.
\end{proof}

Over a field that is not $\tau$-closed the same statement holds with
$\Lambda^{\mathrm{cl}}$ in place of $\Lambda$. For the field $\C(z)$, which
is not inversive for $\tau=\sigma^{-1}$, this is $\C(z^{1/n})$ in an informal
sense: the equation $f=z(\sigma f)^t$ has the solutions
$\gamma z^{-1/(dt-1)}$ with $\gamma^{t-1}=1$.

\begin{definition}[the square of a finite extension]\label{p7:def:2.2}\label{p7:sec:2.2}
Let $\Lambda$ be a base and $f\notin\Lambda$, so that $f$ is transcendental
over $\Lambda$, with $\tau f=\psi(f)$ and $t=\deg\psi$. Put $f_k=\tau^{-k}f$
and $E_k=\Lambda(f_k)$. Since $f_k=\psi^{\tau^{-k-1}}(f_{k+1})$, one has
$E_k\subset E_{k+1}$ with degree $t$, and $\tau E_{k+1}=E_k$. The field
$\Lambda\langle f\rangle:=\bigcup_kE_k$ is inversive.
\end{definition}

\begin{lemma}[descent]\label{p7:lem:2.2}
Let $M\neq\Lambda\langle f\rangle$ be a finite extension of
$\Lambda\langle f\rangle$ in $\mathfrak P$ with $\tau M\subset M$, and let
$N=[M:\Lambda\langle f\rangle]$. Then there is a field $M'\supset
E_0=\Lambda(f)$ with $\tau M'\subset M'$, $[M':E_0]=N\ge2$ and
$[M'E_1:E_1]=N$, in which $\Lambda$ is algebraically closed, and
$M=(M')^{\mathrm{inv}}$.
\end{lemma}

\begin{proof}
Write $M=\Lambda\langle f\rangle(\theta)$. Let $k_0$ be such that the minimal
polynomial of $\theta$ has coefficients in $E_{k_0}$, and put
$M_k=E_k(\theta)$ for $k\ge k_0$. Then $[M_k:E_k]=N$ and $M=\bigcup M_k$. The
map $\tau^{-1}$ is an automorphism of $M$ (Lemma~\ref{p7:lem:1.2}) preserving
$\Lambda\langle f\rangle$. So $\tau^{-1}\theta$ has degree $N$ over
$\Lambda\langle f\rangle$. Choose $j\ge k_0$ with $\tau^{-1}\theta\in M_j$.
Then $E_j(\tau^{-1}\theta)=M_j$, and
$\tau^{-1}M_j=E_{j+1}(\tau^{-1}\theta)=E_{j+1}M_j=M_{j+1}$. So $\tau
M_j\subset M_j$. The field $M':=\tau^j(M_j)$ contains $\tau^jE_j=E_0$, is
$\tau$-stable, and has degree $N$ over $E_0$. Moreover
$M'E_1=\tau^j(M_jE_{j+1})=\tau^j(M_{j+1})$ has degree $N$ over $E_1$. The
algebraic closure of $\Lambda$ in $M'$ is finite over $\Lambda$, because $M'$
is finitely generated, and it is $\tau$-stable. Hence it equals $\Lambda$.
\end{proof}

\emph{The function field $\mathfrak X$.} Let $K=\bar\Lambda$. The field
$\Lambda$ is algebraically closed in $M'$ and in $M'E_1=\tau^{-1}M'$. So
$\mathfrak X:=K\otimes_\Lambda M'$ is a function field of one variable over
$K$, of degree $N$ over $K(f)=K(Y)$. The map $\tau$ extends to a field
embedding $\tilde\tau\colon\mathfrak X\to\mathfrak X$ which is $\tau$ on $K$
and restricts to $r\mapsto r^\tau\circ\psi$ on $K(Y)$. For the degrees,
$[\mathfrak X:\tilde\tau\mathfrak X]\cdot N=[\mathfrak X:\tilde\tau
K(Y)]=N\cdot t$, so $[\mathfrak X:\tilde\tau\mathfrak X]=t$. Moreover
$\mathfrak X=\tilde\tau\mathfrak X\cdot K(Y)$, and $\tilde\tau\mathfrak X$
and $K(Y)$ are linearly disjoint over $\tilde\tau K(Y)=K(\psi(Y))$. Indeed,
after applying $\tilde\tau^{-1}$ and extending the constants, this is the
equality $[M'E_1:E_1]=N$.

For a place $x$ of $\mathfrak X$, let $\pi(x)\in\PP^1(K)$ be the place of
$K(Y)$ below it and $e_\pi(x)$ its ramification index. Let $x^\sharp$ be the
place of $\mathfrak X$ defined by the normalized valuation
$v_x\circ\tilde\tau$. Then $\pi(x^\sharp)=\nu(\pi(x))$.

\begin{lemma}[Abhyankar's lemma]\label{p7:lem:Ab}
Let $x$ be a place of $\mathfrak X$, $p=\pi(x)$ and $y=x^\sharp$. Then
$e_\pi(x)=e_\pi(y)/\gcd(e_\pi(y),e(p))$. For every place $y$ and every $p$
with $\nu(p)=\pi(y)$ there is a place $x$ with $x^\sharp=y$ and $\pi(x)=p$.
\end{lemma}

\begin{proof}
The field $K$ is algebraically closed of characteristic $0$. The completion
of $\mathfrak X$ at $x$ is the compositum of the completions $K((u))$,
$u^{e_\pi(y)}=w$, and $K((v))$, $v^{e(p)}=w$, of $\tilde\tau\mathfrak X$ and
$K(Y)$ over that of $K(\psi(Y))$. The first statement is Abhyankar's lemma
\cite[Theorem~3.9.1]{Stichtenoth09} for this compositum. The existence statement follows
from the linear disjointness of $\tilde\tau\mathfrak X$ and $K(Y)$ over
$K(\psi(Y))$.
\end{proof}

Let $B\subset\PP^1(K)$ be the branch set of $\pi$, that is, the set of $q$
above which some $e_\pi(x)>1$. It is finite and stable under
$\Gal(K/\Lambda)$, because $M'$ is defined over $\Lambda$. Moreover $|B|\ge2$
because $N\ge2$: by the Riemann--Hurwitz formula a cover of $\PP^1$ branched
over at most one point is trivial.

\begin{proposition}[general rational fiber]\label{p7:prop:2.3}
In the situation above, put $\CV:=\nu(\Crit\psi)$.
\begin{enumerate}
\item[(i)] If $q\in B$ and $q\notin\CV$, then $\nu^{-1}(q)\subset B$.
\item[(ii)] If $p\in B$ and $p\notin\Crit\psi$, then $\nu(p)\in B$.
\item[(iii)] If $t\ge2$, then $|B|\le2t$. If $t=1$, then $B$ is
$\nu$-invariant.
\end{enumerate}
Hence, if no finite Galois-stable set $B\subset\PP^1(K)$ with $2\le|B|\le
\max(2,2t)$ satisfies (i) and (ii), then $\Lambda\langle f\rangle$ is a base.
For $t=1$ the bound $|B|\le2$ comes from Lemma~\ref{p7:lem:2.4}(a), which uses
$f\notin\Lambda$.
\end{proposition}

\begin{proof}
(i) Take $y$ above $q$ with $e_\pi(y)>1$, and $p\in\nu^{-1}(q)$. Then
$e(p)=1$. By Lemma~\ref{p7:lem:Ab} there is $x$ above $p$ with $x^\sharp=y$
and $e_\pi(x)=e_\pi(y)>1$. (ii) Take $x$ above $p$ with $e_\pi(x)>1$, and
$y=x^\sharp$. Since $e(p)=1$, Lemma~\ref{p7:lem:Ab} gives
$e_\pi(y)=e_\pi(x)>1$, and $\pi(y)=\nu(p)$. (iii) For $q\notin\CV$ the set
$\nu^{-1}(q)$ has $t$ points. By (i), $|B|\ge t\cdot|B\setminus\CV|$. So
$(t-1)|B|\le t\cdot|B\cap\CV|\le t\cdot(2t-2)$. For $t=1$ one has
$\CV=\emptyset$, and (i), (ii) say that $\nu(B)=B$. For the last statement:
$\Lambda\langle f\rangle$ is inversive and contains $\mathcal Z$, and a
proper finite $\tau$-stable extension would give a set $B$ as above by
Lemma~\ref{p7:lem:2.2}.
\end{proof}

\begin{lemma}[Möbius fibers]\label{p7:lem:2.4}
Let $\Lambda$ be a base, $\psi\in\PGL_2(\Lambda)$, $f\notin\Lambda$ and $\tau
f=\psi(f)$.
\begin{enumerate}
\item[(a)] Every finite $\nu$-invariant set lies in $\PP^1(\Lambda)$, and the
union of all of them has at most two points.
\item[(b)] If $P=\{p_1,p_2\}$ is invariant and $m\in\PGL_2(\Lambda)$ maps
$p_1,p_2$ to $0,\infty$, then $y=m(f)$ satisfies $\tau y=A\,y^\varepsilon$
with $A\in\Lambda^\times$ and $\varepsilon=\pm1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $P$ be a finite invariant set. Then $\Lambda(P)$ is finite over
$\Lambda$, and $\tau(P)=\psi(P)\subset\PP^1(\Lambda(P))$. So $\tau\Lambda(P)
\subset\Lambda(P)$, and $P\subset\PP^1(\Lambda)$ because $\Lambda$ is a base.
Suppose that three points $p_1,p_2,p_3$ lie in finite invariant sets. Then a
power $\nu^k$ fixes them: $\Psi_k(p_i)=\tau^k(p_i)$ with
$\Psi_k=\psi^{\tau^{k-1}}\circ\dots\circ\psi$. Take $m\in\PGL_2(\Lambda)$ with
$m(p_i)=0,1,\infty$. The Möbius map $m^{\tau^k}\circ\Psi_k\circ m^{-1}$ fixes
$0,1,\infty$, so it is the identity, and $g=m(f)$ satisfies $\tau^kg=g$. By
Lemma~\ref{p7:lem:C}, $g\in\C$, so $f\in\Lambda$. This is excluded. (b) The
map $m^\tau\circ\psi\circ m^{-1}$ preserves $\{0,\infty\}$.
\end{proof}

\begin{theorem}[the class $\mathcal C$]\label{p7:thm:2.5}
Let $\Lambda$ be a base, $f\notin\Lambda$ and $\tau f=\psi(f)$, with $\psi$
Möbius or unicritical.
\begin{enumerate}
\item[(a)] $\Lambda\langle f\rangle$ is a base unless $f$ is of type (M)
(Möbius, with a two-point invariant set) or of type (P) (unicritical with
$a=0$).
\item[(b)] In case (M) let $y=m(f)$ with $\tau y=A\,y^\varepsilon$. In case
(P) let $y=f$, so that $\tau y=b\,y^t$, and put $\varepsilon:=t$ and $A:=b$.
Then every finite $\tau$-stable extension of $\Lambda\langle f\rangle$ in
$\mathfrak P$ is contained in $\Lambda\langle f\rangle(w)$ for some
$w\in\mathfrak P$ with $w^N=c\,y$, $N\ge1$ and $c\in\Lambda^\times$. For such
$w$, $\tau w=e\,w^\varepsilon$ with $e\in\Lambda$ and
$e^N=\tau(c)\,A\,c^{-\varepsilon}$. So $\Lambda\langle f\rangle^{\mathrm{cl}}$
is the union of these fields.
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose that $\Lambda\langle f\rangle$ is not a base, and take $M'$,
$\mathfrak X$ and $B$ as above.

\emph{Möbius.} By Proposition~\ref{p7:prop:2.3}, $B$ is invariant and
$|B|\ge2$. By Lemma~\ref{p7:lem:2.4}, $|B|=2$ and $f$ is of type (M).

\emph{Unicritical.} Here $\CV=\{c_1,\infty\}$. Let
$B_f=B\setminus\{\infty\}$. It is nonempty because $|B|\ge2$. Let $q\in
B_f$ with $q\neq c_1$. By Proposition~\ref{p7:prop:2.3}(i),
$\nu^{-1}(q)\subset B_f$, and it consists of $t$ distinct finite points. So
$|B_f|\ge t\cdot(|B_f|-[c_1\in B_f])$. Hence $c_1\in B_f$ and $|B_f|\le
t/(t-1)$.

Let $|B_f|=1$, so that $B_f=\{c_1\}$. If $c_1\neq0$, then
$c_1\notin\Crit\psi$, and by Proposition~\ref{p7:prop:2.3}(ii),
$\nu(c_1)\in B_f$. So $\nu(c_1)=c_1=\nu(0)$, hence $\psi(c_1)=\psi(0)$ and
$c_1=0$. In both cases $c_1=0$, so $a=0$: type (P).

Let $|B_f|=2$. Then $t=2$ and $B_f=\{c_1,c'\}$, and
$\nu^{-1}(c')=B_f$. So $\psi(c')=\psi(c_1)$, hence $c'=-c_1\neq0$, and
$\nu(c_1)=c'=-c_1$. This reads $a+bc_1^2=-\tau(c_1)=-a$. So the fiber is a
Chebyshev fiber, and then $f\in\Lambda$ by Lemma~\ref{p7:lem:1.7}(a). This
is excluded, and (a) is proved.

(b) In both cases $B=\{0,\infty\}$ in the coordinate $y$. The cyclic cover is
the only cover of degree $N$ branched over two points. So
$\mathfrak X=K(y)(y^{1/N})$. Let $w_0\in\mathfrak X$ with $w_0^N=y$. The
group $\Gal(K/\Lambda)$ acts on $\mathfrak X=K\otimes M'$ through $K$, with
invariants $M'$. For $g$ in this group, $g(w_0)=\zeta_g\,w_0$ with
$\zeta_g^N=1$, and $g\mapsto\zeta_g$ is a homomorphism to
$\mu_N\subset\Lambda$. By Kummer theory \cite[Proposition~3.7.3]{Stichtenoth09} there is
$c_0\in K^\times$ with $g(c_0)=\zeta_g^{-1}c_0$ for all $g$. Then
$w=c_0w_0\in M'$, $w^N=c\,y$ with $c=c_0^N\in\Lambda^\times$, and
$M'=\Lambda(w)$, which has degree $N$ over $\Lambda(y)$. Further,
$(\tau w)^N=\tau(c)\,A\,y^\varepsilon=\tau(c)\,A\,c^{-\varepsilon}\cdot
w^{\varepsilon N}$. So $e=\tau w/w^\varepsilon\in M'$ is algebraic over
$\Lambda$, and $e\in\Lambda$. By Lemma~\ref{p7:lem:2.2}, every finite
$\tau$-stable extension $M$ of $\Lambda\langle f\rangle$ is
$(M')^{\mathrm{inv}}\subset\Lambda\langle f\rangle(w)$.
\end{proof}

\begin{remark}\label{p7:rem:2.5}
(1) \emph{Affine fibers are not exceptional} for $\tau$-closedness: a cover of
$\PP^1$ is not branched over one point only. (2) For a unicritical fiber the
condition ``the critical point has a finite $\nu$-orbit inside a branch set''
reduces to the two cases $a=0$ and Chebyshev. There is no further exceptional
unicritical fiber, in any degree. (3) For a general rational fiber of degree
$t\ge2$ the branch sets $B$ are classified by signature in
Proposition~\ref{p7:prop:2.8}, which refines
Proposition~\ref{p7:prop:2.3}. (4) Part (b) of Theorem~\ref{p7:thm:2.5} gives
the shape of the extensions in types (M) and (P) but not their existence.
Existence is settled by Theorem~\ref{p7:thm:2.10}: the extensions are radical
of order prime to $t$, and one exists if and only if
$b\,\tau(c)\,c^{\mp t}$ is an $\ell$-th power in $\Lambda$ for some $c$ and
some prime $\ell\nmid t$.
\end{remark}

\subsection{General rational fibers: signatures and radical extensions}\label{p7:sec:7.2a}

For a fiber of degree $t\ge2$ outside the class $\mathcal C$, the branch set
of Proposition~\ref{p7:prop:2.3} carries more structure than its size. The
covers that occur are Galois, of genus $0$ or $1$, and their ramification
function satisfies the compatibility condition $(\star)$ below with the
fiber. This subsection classifies these functions by signature and decides
the power and multiplicative fibers completely.

Throughout this subsection $\Lambda$ is a base, $K=\bar\Lambda$,
$f\in\mathfrak P\setminus\Lambda$, $\tau f=\psi(f)$ with
$\psi\in\Lambda(Y)$, and $t=\deg\psi$. The objects $f_k$, $E_k$,
$\Lambda\langle f\rangle$, $\nu$, $e(p)$, $\mathfrak X$, $\tilde\tau$ and
Lemma~\ref{p7:lem:Ab} are as in Section~\ref{sec:descent}. Three groups of
standard facts are used. The first consists of the Riemann--Hurwitz formula
\cite[Theorem~3.4.13]{Stichtenoth09} and its consequence that $\PP^1$ has
no unramified covers, Abhyankar's lemma \cite[Theorem~3.9.1]{Stichtenoth09}
and Kummer theory \cite[Proposition~3.7.3]{Stichtenoth09}. The second is
Klein's classification of the finite subgroups of $\PGL_2$, with the
signatures of their quotients \cite{Beardon83}. The third consists
of the automorphisms of elliptic curves \cite[Section~III.10]{SilvermanAEC},
their isogenies \cite[Chapter~III]{SilvermanAEC}, and the formal logarithm
of an elliptic curve in characteristic $0$
\cite[Section~IV.5]{SilvermanAEC}.

\needspace{8\baselineskip}
\begin{definition}\label{p7:def:admissible}
Let $t\ge2$. A function $n\colon\PP^1(K)\to\Z_{\ge1}$ with finite support
$B=\{q:n(q)>1\}$ satisfies $(\star)$ if
\begin{equation}\label{p7:eq:star}
n(\nu(p))=n(p)\cdot\gcd\bigl(n(\nu(p)),e(p)\bigr)\qquad\text{for every }
p\in\PP^1(K).\tag{$\star$}
\end{equation}
Its \emph{signature} is the multiset of the values $n(q)>1$. An
\emph{admissible function} for $\psi$ is such an $n$ satisfying
\eqref{p7:eq:star} whose signature is one of the nine
\[
(N,N)\ (N\ge2),\quad (2,2,N)\ (N\ge2),\quad (2,3,3),\quad (2,3,4),\quad
(2,3,5)\qquad\text{(genus $0$)},
\]
\[
(2,2,2,2),\quad (3,3,3),\quad (2,4,4),\quad (2,3,6)\qquad\text{(genus $1$)}.
\]
It is \emph{$\Lambda$-rational} if it is invariant under $\Gal(K/\Lambda)$.
The fiber $\psi$ is \emph{geometrically special} over $\Lambda$ if it has a
$\Lambda$-rational admissible function. The signature $(N,N)$ is called
\emph{cyclic}, $(2,2,N)$ \emph{dihedral}, $(2,3,3)$, $(2,3,4)$ and $(2,3,5)$
\emph{polyhedral}, and the four of genus $1$ \emph{Lattès}. The \emph{lift}
$\tilde\Psi$ of an admissible function of genus $0$ is defined in
Proposition~\ref{p7:prop:2.8}(e).
\end{definition}

\needspace{12\baselineskip}
\begin{proposition}[signature classification]\label{p7:prop:2.8}
Let $\Lambda$ be a base, $f\in\mathfrak P\setminus\Lambda$, $\tau
f=\psi(f)$, and $t=\deg\psi\ge2$.
\begin{enumerate}
\item[(a)] Necessity. If $\Lambda\langle f\rangle$ is not a base,
there is a field $M'$ with $E_0=\Lambda(f)\subset M'\subset\mathfrak P$ such
that $M'/E_0$ is finite Galois of degree $\ge2$, $\tau M'\subset M'$,
$[M'E_1:E_1]=[M':E_0]$, $\Lambda$ is algebraically closed in $M'$, and
$M'\not\subset\Lambda\langle f\rangle$. Every finite $\tau$-stable extension
of $\Lambda\langle f\rangle$ in $\mathfrak P$ is contained in
$M'\cdot\Lambda\langle f\rangle$ for such an $M'$. For every such $M'$, with
$G=\Gal(M'/E_0)$ and $\mathfrak X=K\otimes_\Lambda M'$, the following hold.
The genus of $\mathfrak X$ is $0$ or $1$. All places of $\mathfrak X$ above
$q\in\PP^1(K)$ have the same ramification index $n(q)$, and $n$ is a
$\Lambda$-rational admissible function. If the genus is $0$, then $G$ is
cyclic of order $N$, dihedral of order $2N$, $A_4$, $S_4$ or $A_5$ for the
signatures $(N,N)$, $(2,2,N)$, $(2,3,3)$, $(2,3,4)$, $(2,3,5)$. If the genus
is $1$, then $n(\nu(p))=n(p)\,e(p)$ for all $p$.
\item[(b)] Support. Let $n$ have finite support $B$ and satisfy
\eqref{p7:eq:star}. Then $n(p)\mid n(\nu(p))\mid n(p)\,e(p)$,
$\nu(B)\subset B$, $\nu^{-1}(q)\subset B$ for every $q\in B$ that is not a
critical value, and $|B|\le2t$. Every $q\in B$ is of the form $\nu^k(v)$ with
$k\ge0$ and $v\in\CV=\nu(\Crit\psi)$ a critical value whose forward
$\nu$-orbit is finite. So ``$\psi$ is geometrically special'' is a finite
condition on the critical values with finite orbit. The values of $n$ are at
most $6$, or $N\le2t$ for the signatures $(N,N)$ and $(2,2,N)$ unless (e)
applies.
\item[(c)] Converse over $K$. Let $n$ be an admissible function. Then
$K(f)$ has a finite Galois extension $M_K\subset\mathfrak P$, $M_K\neq
K(f)$, with $\tau M_K\subset M_K$ and ramification $n$ over $K(f)=K(Y)$. For a
signature of genus $0$, $M_K$ is the only Galois extension of $K(f)$ in
$\mathfrak P$ with ramification $n$. For genus $1$ one may take the cyclic
one, of degree $m=\max n$, and it is the only cyclic extension of degree $m$
with ramification $n$.
\item[(d)] The criterion. $\Lambda\langle f\rangle$ is a base unless
\begin{enumerate}
\item[(i)] $\psi$ has a $\Lambda$-rational admissible function $n$,
and
\item[(ii)] there is a field $M'$ with $\Lambda(f)\subset
M'\subset\mathfrak P$, Galois over $\Lambda(f)$, with ramification $n$ over
$K$, in which $\Lambda$ is algebraically closed, with $\tau M'\subset M'$ and
$M'\not\subset\Lambda\langle f\rangle$.
\end{enumerate}
If (i) and (ii) hold, then $\Lambda\langle f\rangle$ is not a base, and
$\Lambda\langle f\rangle^{\mathrm{cl}}$ is the union of the fields
$M'\cdot\Lambda\langle f\rangle$. For a signature of genus $0$,
$K\cdot M'=M_K$, and (ii) says that $M_K$ has a $\tau$-stable
$\Lambda$-form not contained in $\Lambda\langle f\rangle$.
\item[(e)] Large $N$. Let $n$ be admissible of genus $0$, let
$M_K=K(w)$ be as in (c), let $\pi\in K(w)$ with $Y=\pi(w)$ be the quotient map
by $G$, and put $\tilde\Psi:=\tau w\in K(w)$. Since $\tau M_K\subset M_K$,
one has $\tau(R(w))=R^\tau(\tilde\Psi(w))$ for $R\in K(w)$,
$\pi^\tau\circ\tilde\Psi=\psi\circ\pi$, and $\deg\tilde\Psi=[M_K:\tau
M_K]=t$. If the signature is $(N,N)$ with $N>t$, then $\psi=c\,Y^{\pm t}$ in a
coordinate over $K$ in which $B=\{0,\infty\}$. If the signature is $(2,2,N)$
with $N>2t$, then $\tilde\Psi=b\,w^{\pm t}$ in a coordinate $w$ in which $G$
is generated by $w\mapsto\zeta w$ and $w\mapsto c/w$ (a monomial
dihedral structure). Unless $\psi=c\,Y^{\pm t}$ in a coordinate over $K$ or
$\psi$ has an admissible function of genus $1$, the field
$\Lambda\langle f\rangle^{\mathrm{cl}}$ is a finite extension of
$\Lambda\langle f\rangle$ of degree at most $\max(4t,60)$.
\item[(f)] Cyclic type. Let $n$ be a $\Lambda$-rational admissible
function of signature $(N,N)$ with $B=\{q,q'\}$. Then
$B\subset\PP^1(\Lambda)$. Let $m\in\PGL_2(\Lambda)$ with $m(q)=0$,
$m(q')=\infty$, and $y=m(f)$. Then $\tau y=\tilde\psi(y)$ with
$\tilde\psi=m^\tau\circ\psi\circ m^{-1}=c\,Y^a\,h(Y)^N$, where
$c\in\Lambda^\times$, $h\in\Lambda(Y)$, $a\in\Z$ and $\gcd(a,N)=1$. The
fields $M'$ of (d)(ii) for this $n$ are the fields $\Lambda(w)$ with
$w\in\mathfrak P$, $w^N=c_0\,y$ and $c_0\in\Lambda^\times$ such that
\begin{equation}\label{p7:eq:2.8f}
c\,\tau(c_0)\,c_0^{-a}=e^N\quad\text{for some }e\in\Lambda,
\end{equation}
and $w\notin\Lambda\langle f\rangle$. Then $\tau w=\zeta\,e\,w^a\,
h(w^N/c_0)$ with $\zeta^N=1$. If $\gcd(N,t)=1$, the condition
$w\notin\Lambda\langle f\rangle$ holds automatically.
\item[(g)] Monomial dihedral structures have only $\Lambda$-rational
solutions. Suppose that there are a coordinate $w$ on $\PP^1$ over $K$, the
group $G$ generated by $w\mapsto\zeta w$ ($\zeta$ a primitive $N$-th root of
unity, $N\ge1$) and $w\mapsto c/w$ ($c\in K^\times$), the quotient map
$\pi\in K(w)$ by $G$, and $\tilde\Psi=b\,w^{\varepsilon t}$ ($b\in K^\times$,
$\varepsilon=\pm1$) with $\pi^\tau\circ\tilde\Psi=\psi\circ\pi$. Then every
solution $g\in\mathfrak P$ of $\tau g=\psi(g)$ lies in $\Lambda$. In
particular, by (c) and (e), the fiber of $f\notin\Lambda$ has no admissible
function of signature $(2,2,N)$ with $N>2t$.
\item[(h)] Isotrivial Lattès structures have only $\Lambda$-rational
solutions. Suppose that there are an elliptic curve $E$ defined over
$\C$, a finite group $G$ of automorphisms of the curve $E$ over $K$
containing an element $\neq1$ with a fixed point, the quotient
$\pi\colon E\to\PP^1$ by $G$, and a morphism $\tilde\Psi\colon E\to E$ over
$K$ with $\pi^\tau\circ\tilde\Psi=\psi\circ\pi$. Then every solution
$g\in\mathfrak P$ of $\tau g=\psi(g)$ lies in $\Lambda$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) \emph{Galois reduction.} Let $M\neq\Lambda\langle f\rangle$ be a finite
extension of $\Lambda\langle f\rangle$ in $\mathfrak P$ with $\tau M\subset
M$, and let $\hat M\subset\mathfrak P$ be its Galois closure over
$\Lambda\langle f\rangle$. The map $\tau$ is an automorphism of $\mathfrak P$
with $\tau\Lambda\langle f\rangle=\Lambda\langle f\rangle$ and $\tau M=M$
(Lemma~\ref{p7:lem:1.2}). If $g$ is an embedding of $M$ into $\mathfrak P$
over $\Lambda\langle f\rangle$, so is $\tau\circ g\circ\tau^{-1}$. So $\tau$
permutes the conjugates of $M$, $\tau\hat M=\hat M$, and $\hat M$ is a finite
$\tau$-stable extension. Replace $M$ by $\hat M$. Then
$M=\Lambda\langle f\rangle(\theta)$ is Galois of degree $N$. In the proof of
Lemma~\ref{p7:lem:2.2}, with $M_k=E_k(\theta)$ for $k\ge k_0$ and $j\ge k_0$
such that $\tau^{-1}\theta\in M_j$, one has $\tau^{-1}M_{j'}=M_{j'+1}$ and
$\tau M_{j'}\subset M_{j'}$ for every $j'\ge j$. Indeed, the choice of $j$ is
used only through $\tau^{-1}\theta\in M_{j'}$. Take $j'\ge j$ so large that
all conjugates of $\theta$ over $\Lambda\langle f\rangle$ lie in $M_{j'}$.
The minimal polynomial of $\theta$ over $E_{j'}$ is that over
$\Lambda\langle f\rangle$, since both have degree $N$. So $M_{j'}/E_{j'}$ is
Galois, and $M':=\tau^{j'}M_{j'}$ is Galois over $\tau^{j'}E_{j'}=E_0$. It
has the properties of Lemma~\ref{p7:lem:2.2}: $\tau M'\subset M'$,
$[M':E_0]=[M'E_1:E_1]=N$, and $\Lambda$ is algebraically closed in $M'$.
Moreover $\tau^{-k}M'=\tau^{j'}(M_{j'+k})=M'\cdot E_k$. So
$M'\cdot\Lambda\langle f\rangle=\bigcup_k\tau^{-k}M'=M$ contains the
given extension $M$, and $M'\not\subset\Lambda\langle f\rangle$.

\emph{The cover.} Since $\Lambda$ is algebraically closed in $M'$, the ring
$\mathfrak X=K\otimes_\Lambda M'$ is a field, Galois over $K(Y)$ with group
$G$. So the places above one point have the same index $n(q)$. The group
$\Gal(K/\Lambda)$ acts on $\mathfrak X$ through $K$, compatibly with its
action on $\PP^1(K)$. So $n$ is $\Lambda$-rational. Its support $B$ has
$|B|\ge2$ (Section~\ref{sec:descent}).

\emph{Genus.} The map $\tilde\tau\colon\mathfrak X\to\mathfrak X$ is an
embedding with $[\mathfrak X:\tilde\tau\mathfrak X]=t$
(Section~\ref{sec:descent}). It is an isomorphism of $\mathfrak X$ onto
$\tilde\tau\mathfrak X$ carrying the constant field $K$ onto $K$. So
$\tilde\tau\mathfrak X$ has the genus $g$ of $\mathfrak X$. The
Riemann--Hurwitz formula for $\mathfrak X/\tilde\tau\mathfrak X$ gives
$2g-2=t\,(2g-2)+R$ with $R\ge0$. So $(t-1)(2g-2)\le0$ and $g\le1$. If $g=1$,
then $R=0$, and $\mathfrak X/\tilde\tau\mathfrak X$ is unramified.

\emph{The condition $(\star)$.} For a place $x$ of $\mathfrak X$ above $p$,
the place $y=x^\sharp$ lies above $\nu(p)$, and Lemma~\ref{p7:lem:Ab} reads
$n(p)=n(\nu(p))/\gcd(n(\nu(p)),e(p))$.

\emph{Signature.} The Riemann--Hurwitz formula for the Galois extension
$\mathfrak X/K(Y)$ gives
\[
2g-2=|G|\cdot\Bigl(\sum_q\bigl(1-1/n(q)\bigr)-2\Bigr).
\]
Let $g=0$. Then $\sum(1-1/n)=2-2/|G|<2$, so $|B|\le3$. For $|B|=2$ one has
$|G|/n_1+|G|/n_2=2$ with integers $|G|/n_i\ge1$. So $n_1=n_2=|G|$, and $G$
equals an inertia group, which is cyclic. For $|B|=3$ one has
$1/n_1+1/n_2+1/n_3>1$. This gives the triples $(2,2,N)$, $(2,3,3)$,
$(2,3,4)$, $(2,3,5)$, with $|G|=2N$, $12$, $24$, $60$. Then $G$ is a finite
subgroup of $\Aut(\PP^1)$ with these orbit data, hence dihedral, $A_4$,
$S_4$ or $A_5$. Let $g=1$. Then $\sum(1-1/n)=2$ with terms in $[1/2,1)$.
This gives the four signatures $(2,2,2,2)$, $(3,3,3)$, $(2,4,4)$, $(2,3,6)$.
Signatures with $\sum(1-1/n)>2$ would give $g\ge2$. Finally, let $x$ be a
place above $p$ and $y=x^\sharp$ above $\nu(p)$. The ramification index of
$x$ over the place of $K(\psi(Y))=\tilde\tau K(Y)$ below it is
$n(p)\,e(p)=e(x|y)\,n(\nu(p))$, where $e(x|y)$ is the index of $x$ in
$\mathfrak X/\tilde\tau\mathfrak X$. For $g=1$, $e(x|y)=1$.

(b) The divisibilities $n(p)\mid n(\nu(p))\mid n(p)\,e(p)$ are read off
\eqref{p7:eq:star}, and they give $\nu(B)\subset B$. Let $q\in B$ with
$q\notin\CV$. Each $p\in\nu^{-1}(q)$ has $e(p)=1$, so $n(p)=n(q)>1$. Hence
$\nu^{-1}(q)\subset B$, and it consists of $t$ distinct points. So $|B|\ge
t\cdot|B\setminus\CV|$, and $(t-1)|B|\le t\cdot|B\cap\CV|\le t(2t-2)$,
because $\psi$ has at most $2t-2$ critical points. Let
$\mathrm{PC}=\bigcup_{k\ge0}\nu^k(\CV)$. Then $\nu(\mathrm{PC})\subset
\mathrm{PC}$. If $q\in B\setminus\mathrm{PC}$, the $t$ points of
$\nu^{-1}(q)$ lie in $B$ and not in $\mathrm{PC}$. By induction
$\nu^{-k}(q)$ consists of $t^k$ distinct points of $B$ for all $k$, which is
impossible. So $B\subset\mathrm{PC}$, and the forward orbit of each point of
$B$ stays in the finite set $B$.

(c) \emph{Step 1: existence and uniqueness of the cover.} Fix an algebraic
closure of $K(Y)$. Let the genus be $0$. The quotient of $\PP^1$ by a cyclic,
dihedral or polyhedral group has the given signature. Its two or three branch
points can be placed at the points of $B$, with the prescribed indices, by a
Möbius map. So there is a Galois extension $\mathfrak X\supset K(Y)$ of genus
$0$ with ramification $n$. Let $C\supset K(Y)$ be finite Galois with
ramification exactly $n$. By Abhyankar's lemma $C\mathfrak X/\mathfrak X$ is
unramified, so $C\subset\mathfrak X$, since $\PP^1$ has no unramified covers.
The Riemann--Hurwitz formula for $C$ gives $2g_C-2=-2\,[C:K(Y)]/[\mathfrak
X:K(Y)]\ge-2$. So $[C:K(Y)]=[\mathfrak X:K(Y)]$ and $C=\mathfrak X$. Let the
genus be $1$. A cyclic extension of degree $m=\max n$ is $K(Y)(\theta)$ with
$\theta^m=R$. It has ramification $n$ if and only if $\ord_qR\bmod m$ has
additive order $n(q)$ in $\Z/m$ at every $q$ (and $\sum_q\ord_qR=0$). The
possible exponent vectors are $(1,1,1,1)$ modulo $2$, $(1,1,1)$ and
$(2,2,2)$ modulo $3$, $(2,1,1)$ and $(2,3,3)$ modulo $4$, and $(3,2,1)$ and
$(3,4,5)$ modulo $6$. In each case
the two vectors differ by a unit of $\Z/m$ and give the same field. The
function $R$ is determined by the vector up to $m$-th powers. So the cyclic
extension exists and is unique, and it has genus $1$. In both cases call the
extension $\mathfrak X$ and its group $G$.

\emph{Step 2: the lift.} Let $\iota\colon K(Y)\to K(\psi(Y))$,
$r\mapsto r^\tau\circ\psi$. It is an isomorphism, $\tau$ on $K$, carrying the
place $Y=q$ to the place $\psi(Y)=\tau(q)$. Extend $\iota$ to an isomorphism
of $\mathfrak X$ onto an extension $\mathfrak X_1$ of $K(\psi(Y))$. Then
$\mathfrak X_1$ is Galois over $K(\psi(Y))$ with ramification index $n(q)$
above $\psi(Y)=\tau(q)$. Let $C=\mathfrak X_1\cdot K(Y)$. Then $C/K(Y)$ is
Galois, with group a subgroup of $G$. Above a point $p$, $C$ is the
compositum of $\mathfrak X_1$, of index $n(\tau^{-1}\psi(p))=n(\nu(p))$ over
the place $\psi(Y)=\psi(p)$, and of $K(Y)$, of index $e(p)$. By Abhyankar's
lemma its index over $K(Y)$ is $n(\nu(p))/\gcd(n(\nu(p)),e(p))=n(p)$, by
\eqref{p7:eq:star}. So $C$ has ramification exactly $n$. For genus $0$,
$C=\mathfrak X$ by Step 1. For genus $1$, $\Gal(C/K(Y))$ is a subgroup of
$\Z/m$ containing an inertia group of order $m$. So it is $\Z/m$, and
$C=\mathfrak X$ by Step 1. Hence $\mathfrak X_1\subset\mathfrak X$: $\iota$
extends to an embedding $\tilde\tau\colon\mathfrak X\to\mathfrak X$ with
$[\mathfrak X:\tilde\tau\mathfrak X]=t$.

\emph{Step 3: inside $\mathfrak P$.} The function $f$ is transcendental over
$K$. Let $M_K$ be the image of an embedding of $\mathfrak X$ in $\mathfrak P$
over $K(Y)=K(f)$. It is Galois over $K(f)$, different from $K(f)$, with
ramification $n$. On $K(f)$, $\tau$ is $\iota$. So $\tau M_K$ is an
extension of $K(\psi(f))$ obtained from $M_K$ by transport along $\iota$, and
$\tau M_K\cdot K(f)$ is Galois over $K(f)$ with ramification $n$ (Step 2),
cyclic of degree $m$ in genus $1$. By the uniqueness in Step 1, $\tau
M_K\cdot K(f)=M_K$.

(d) If $\Lambda\langle f\rangle$ is not a base, (a) gives (i) and (ii).
Conversely, let $M'$ be as in (ii). Then $M'\cdot\Lambda\langle f\rangle$ is
finite over $\Lambda\langle f\rangle$, $\tau$-stable and different from
$\Lambda\langle f\rangle$. Since $\Lambda\langle f\rangle$ is inversive and
contains $\mathcal Z$, it is not a base. Each $M'\cdot\Lambda\langle
f\rangle$ lies in $\Lambda\langle f\rangle^{\mathrm{cl}}$, and by (a) every
finite $\tau$-stable extension lies in one of them. For genus $0$,
$K\cdot M'=M_K$ by the uniqueness in (c).

(e) Let $g\in G$, a Möbius map in $w$ with $\pi\circ g=\pi$. Then
$\pi^\tau\circ\tilde\Psi\circ g=\psi\circ\pi\circ g=\pi^\tau\circ\tilde\Psi$.
The solutions $T\in K(w)$ of $\pi^\tau(T)=\pi^\tau(\tilde\Psi)$ are the maps
$\gamma\circ\tilde\Psi$ with $\gamma\in G^\tau$, the group of $\pi^\tau$. So
$\tilde\Psi\circ g=\theta(g)\circ\tilde\Psi$ with a homomorphism $\theta\colon
G\to G^\tau$. Let $g\colon w\mapsto\zeta w$, with $\zeta$ a primitive $N$-th
root of unity, in a coordinate in which $G$ consists of the rotations
$w\mapsto\zeta^iw$ (cyclic case) or is generated by them and $w\mapsto c/w$
(dihedral case). In the cyclic case $\pi=w^N$ after a Möbius change of $Y$
over $K$ with $B=\{0,\infty\}$. The group $G^\tau$ has the same form with
$\tau(c)$. If $\theta(g)$ is a rotation $w\mapsto\zeta'w$, possibly the
identity, then $\tilde\Psi(\zeta w)=\zeta'\tilde\Psi(w)$, so
$\tilde\Psi=w^kH(w^N)$ with a rational $H$. Then either $\tilde\Psi$ is a
monomial $b\,w^{\pm t}$, or $\tilde\Psi$ has a zero or a pole $w_0\notin
\{0,\infty\}$. In the second case it also has the $N$ zeros or poles
$\zeta^iw_0$, so $t\ge N$.

\emph{Cyclic case, $N>t$.} Then $\theta(g)$ is a rotation and
$\tilde\Psi=b\,w^{\pm t}$. The identity
$\pi^\tau\circ\tilde\Psi=\psi\circ\pi$ reads $\psi(w^N)=b^N\,w^{\pm tN}$. So
$\psi=b^N\,Y^{\pm t}$.

\emph{Dihedral case, $N>2t\ge4$.} Suppose that $\theta(g)$ is a reflection.
Then $\theta(g^2)=1$, so $\tilde\Psi(\zeta^2w)=\tilde\Psi(w)$, and
$\tilde\Psi$ is a rational function of $w^{N'}$, where $N'\ge N/2$ is the
order of $\zeta^2$. So $t\ge N/2$, which is excluded. Hence $\theta(g)$ is a
rotation and, as $N>t$, $\tilde\Psi=b\,w^{\pm t}$.

\emph{The last statement.} By (a), every finite $\tau$-stable extension of
$\Lambda\langle f\rangle$ lies in some $M'\cdot\Lambda\langle f\rangle$, of
degree at most $|G|$ over $\Lambda\langle f\rangle$. Under the hypothesis the
admissible function of $M'$ has genus $0$. If it is cyclic, then $N\le t$,
since otherwise $\psi$ is a power map, and $|G|\le t$. If it is dihedral,
then $N\le2t$, since otherwise its lift is monomial and $f\in\Lambda$ by (g),
and $|G|\le4t$. Otherwise $|G|\le60$. The finite $\tau$-stable extensions
form a directed family of fields of degree at most $\max(4t,60)$ over
$\Lambda\langle f\rangle$. So their union has degree at most $\max(4t,60)$.
This argument uses (g). The proof of (g) below uses only the first part of
(e), so there is no circularity.

(f) By (b), $\nu(B)\subset B$. The set $B$ is Galois-stable. For
$g\in\Gal(K/\Lambda)$ one has $\nu(g\cdot p)=(\tau^{-1}g\tau)\cdot\nu(p)$,
because $\psi$ has coefficients in $\Lambda$. So $\nu(B)$ is Galois-stable.
If $\nu(B)=B$, then $\tau(B)=\psi(B)\subset\PP^1(\Lambda(B))$. So
$\Lambda(B)$ is a finite $\tau$-stable extension of $\Lambda$, and
$B\subset\PP^1(\Lambda)$. If $\nu(B)$ is one point, this point is
$\Lambda$-rational and belongs to $B$, so both points of $B$ are
$\Lambda$-rational. In the coordinate $y$ the function $n\circ m^{-1}$ is
admissible for $\tilde\psi$, with support $\{0,\infty\}$, and
$\tilde\psi(\{0,\infty\})\subset\{0,\infty\}$. By \eqref{p7:eq:star}, a
point $p\in\{0,\infty\}$ has $\gcd(N,e(p))=1$, and a point
$p\notin\{0,\infty\}$ with $\tilde\psi(p)\in\{0,\infty\}$ has $N\mid e(p)$.
So $a:=\ord_0\tilde\psi=\pm e(0)$ is prime to $N$, and
$\ord_p\tilde\psi\equiv0\bmod N$ for every $p\in K^\times$. Put
$h=\prod_{p\in K^\times}(Y-p)^{\ord_p\tilde\psi/N}$. The exponents are
Galois-invariant, so $h\in\Lambda(Y)$, and $\tilde\psi=c\,Y^a\,h^N$ with
$c\in\Lambda^\times$.

Let $M'$ be as in (d)(ii) for $n$. Then $K\cdot M'$ is Galois over $K(y)$
with ramification $N$ at $0$ and $\infty$. By (c) it is $\mathfrak
X=K(y)(w_0)$ with $w_0^N=y$. The group $\Gal(K/\Lambda)$ acts on $\mathfrak
X=K\otimes_\Lambda M'$ through $K$, with invariants $M'$. For $g$ in this
group, $g(w_0)=\zeta_g\,w_0$ with $\zeta_g^N=1$, and $g\mapsto\zeta_g$ is a
homomorphism to $\mu_N\subset\Lambda$. By Kummer theory there is $c_1\in
K^\times$ with $g(c_1)=\zeta_g^{-1}c_1$. Then $w=c_1w_0\in M'$, $w^N=c_0\,y$
with $c_0=c_1^N\in\Lambda^\times$, and $M'=\Lambda(w)$, of degree $N$ over
$\Lambda(y)$. Now
\[
(\tau w)^N=\tau(c_0)\,c\,y^a\,h(y)^N=\tau(c_0)\,c\,c_0^{-a}\,
\bigl(w^a\,h(y)\bigr)^N.
\]
So $e:=\tau w/(w^a\,h(y))\in M'$ has $e^N\in\Lambda$. It is algebraic over
$\Lambda$, so $e\in\Lambda$, and \eqref{p7:eq:2.8f} holds. Conversely, let
$c_0$ and $e$ satisfy \eqref{p7:eq:2.8f}, and choose $w\in\mathfrak P$ with
$w^N=c_0\,y$. Then $(\tau w)^N=(e\,w^a\,h(y))^N$, so $\tau w=\zeta\,e\,w^a\,
h(w^N/c_0)\in\Lambda(w)$. The field $\Lambda(w)$ is $\tau$-stable, Galois
over $\Lambda(y)$ with ramification $n$ over $K$, and $\Lambda$ is
algebraically closed in it. It is a field as in (d)(ii) if and only if
$w\notin\Lambda\langle f\rangle$. If $w\in\Lambda(f_k)$, then
$N=[\Lambda(y,w):\Lambda(y)]$ divides $[\Lambda(f_k):\Lambda(f)]=t^k$. This
is impossible for $N\ge2$ prime to $t$.

(g) Choose $u\in\PP^1(\mathfrak P)$ with $\pi(u)=g$. If $u\in\{0,\infty\}$,
then $g\in\PP^1(K)$ is algebraic over $\Lambda$, so $g\in\Lambda$
(Proposition~\ref{p7:prop:2.1}). Otherwise
$\pi^\tau(\tau u)=\tau g=\psi(\pi(u))=\pi^\tau(\tilde\Psi(u))$. So $\tau
u=\gamma(\tilde\Psi(u))$ with $\gamma\in G^\tau$, the group generated by
$w\mapsto\zeta w$ and $w\mapsto\tau(c)/w$. Hence $\tau u=b'\,u^{\varepsilon't}$
with $b'\in K^\times$ and $\varepsilon'=\pm1$. Since
$\pi^\tau\circ\tilde\Psi\circ(c/w)=\pi^\tau\circ\tilde\Psi$, there is
$\gamma'\in G^\tau$ with $\tilde\Psi(c/w)=\gamma'(\tilde\Psi(w))$. The left
side is $b\,c^{\varepsilon t}\,w^{-\varepsilon t}$. A rotation $\gamma'$
would give a multiple of $w^{\varepsilon t}$ on the right. So $\gamma'$ is a
reflection, and $b\,c^{\varepsilon t}\,w^{-\varepsilon
t}=\zeta'\,\tau(c)/(b\,w^{\varepsilon t})$. That is,
$b^2\,c^{\varepsilon t}=\zeta'\,\tau(c)$ with a root of unity $\zeta'$. Then
also $b'^2\,c^{\varepsilon't}=\zeta''\,\tau(c)$ with a root of unity
$\zeta''$. Indeed, if $\gamma$ is a rotation, then $b'=\zeta^ib$ and
$\varepsilon'=\varepsilon$. If $\gamma$ is a reflection, then
$b'=\zeta^i\,\tau(c)/b$ and $\varepsilon'=-\varepsilon$, and
$b'^2c^{-\varepsilon t}=\zeta^{2i}\tau(c)^2/(b^2c^{\varepsilon t})$. So
$r:=u^2/c$ satisfies
\[
\tau r=b'^2\,u^{2\varepsilon't}/\tau(c)=\zeta''\,r^{\varepsilon't}.
\]
Write $r=\gamma_0z^q(1+x)$ with $x=0$ or $\ord x>0$. Then
$1+\tau x=(1+x)^{\varepsilon't}$. For $x\neq0$ the right side minus $1$ has
order $\ord x$, while $\ord(\tau x)=d^{\pm1}\ord x$. So $x=0$, $r\in\mathcal
Z$, $u^2=c\,r\in K$, $u\in K$, $g=\pi(u)\in\PP^1(K)$, and $g\in\Lambda$ by
Proposition~\ref{p7:prop:2.1}. The last statement holds because an admissible
function of signature $(2,2,N)$ with $N>2t$ has a monomial lift by (c) and
(e).

(h) Every automorphism of the curve $E$ is $Q\mapsto\eta Q+c$, with $\eta$ a
root of unity (an automorphism fixing the origin) and $c\in E(K)$. It has a
fixed point if $\eta\neq1$, and none if $\eta=1$ and $c\neq0$. The linear
parts of the elements of $G$ form a cyclic group $\neq1$. Let $\gamma_0\in G$
have linear part a generator $\zeta$, and let $O_1\in E(K)$ be a fixed point
of $\gamma_0$. The translations in $G$ form a finite group $T_G$ of torsion
points. So $T_G\subset E(\C)$, because $E$ is defined over $\C$, and
\[
G=\{Q\mapsto\zeta^i(Q-O_1)+O_1+s: s\in T_G\}.
\]
The group $G^\tau$ is the same with $\tau O_1$. Write
$\tilde\Psi=\alpha+P$ with $\alpha$ an endomorphism of $E$ and $P\in E(K)$.
Since $E$ is constant, $\alpha$ is defined over $\C$, and $\alpha\neq0$. From
$\pi^\tau\circ\tilde\Psi\circ\gamma_0=\pi^\tau\circ\tilde\Psi$ there is
$\gamma'\in G^\tau$ with $\tilde\Psi\circ\gamma_0=\gamma'\circ\tilde\Psi$:
\[
\alpha\bigl(\zeta(Q-O_1)+O_1\bigr)+P=\zeta'\bigl(\alpha Q+P-\tau O_1\bigr)
+\tau O_1+s'\qquad\text{for all }Q.
\]
Comparing linear parts gives $\alpha\zeta=\zeta'\alpha$, so $\zeta'=\zeta$.
At $Q=O_1$ one gets $(1-\zeta)\,T_0=s'$ for $T_0:=\alpha O_1+P-\tau O_1$. So
$T_0$ is a torsion point, and $T_0\in E(\C)$. Choose $u\in E(\mathfrak P)$
with $\pi(u)=g$. As in (g), $\tau u=\gamma(\tilde\Psi(u))$ with $\gamma\in
G^\tau$:
\[
\tau u-\tau O_1=\zeta^i(\alpha u+P-\tau O_1)+s=\zeta^i\alpha(u-O_1)
+\zeta^iT_0+s.
\]
So $u':=u-O_1$ satisfies $\tau u'=\alpha'u'+P'$ with $\alpha'=\zeta^i\alpha
\neq0$ and $P'\in E(\C)$. Here $\tau$ acts on $E(\mathfrak P)$ through the
coordinates and commutes with the group law, since $E$ is constant. Now
$E(\mathfrak P)=E(\C)\oplus E_1(\mathfrak P)$, where $E_1$ is the kernel of
the reduction map, that is, the set of points whose local parameter at the
origin has positive order. The subgroup $E_1$ is stable under $\tau$ and
$\End(E)$. The formal logarithm is an isomorphism $L\colon E_1(\mathfrak
P)\to(\{x\in\mathfrak P:\ord x>0\},+)$ commuting with $\tau$, because its
coefficients are in $\C$. Moreover $L(\alpha'Q)=\alpha'_{\C}\,L(Q)$ with
$\alpha'_{\C}\in\C^\times$. Write $u'=u'_0+u'_1$. The $E_1$-components give
$\tau u'_1=\alpha'u'_1$. So $x=L(u'_1)$ satisfies $\tau x=\alpha'_{\C}\,x$,
and $\ord(\tau x)=d^{\pm1}\ord x$ forces $x=0$. So $u'\in E(\C)$, $u\in
E(K)$, $g=\pi(u)\in\PP^1(K)$, and $g\in\Lambda$ by
Proposition~\ref{p7:prop:2.1}.
\end{proof}

\begin{remark}[what is not excluded]\label{p7:rem:2.8}
Dihedral structures with $N\le2t$, polyhedral structures, and structures of
genus $1$ on a curve not isomorphic to a constant curve are \emph{not
excluded} by Proposition~\ref{p7:prop:2.8}(a)--(h). No instance with a
solution $f\notin\Lambda$ is known for any of them, and for them only parts
(a)--(d) are proved (Problem~\ref{p11:prob:4}). The cyclic class is
strictly larger than the power maps (Example~\ref{p7:ex:2.9}). Part (g)
contains Lemma~\ref{p7:lem:1.7}(a), the case $t=2$.
\end{remark}

\begin{example}[a cyclic structure that is not a power map:
$\psi=Y(A+Y)^2$, $w=\sqrt f$]\label{p7:ex:2.9}
Let $\tau=\sigma^{-1}$ and $\Lambda=\mathcal Z$. Let $u\in\C[[z]]$ be the
solution of $u=\sigma u+z^{3d-1}(\sigma u)^3$ with $u(0)=1$, and put $w=z\,u$
and $f=w^2$. Then $w=z^{1-d}\,\sigma w+(\sigma w)^3$ and $f=\sigma f\cdot
(z^{1-d}+\sigma f)^2$. So $\tau w=A\,w+w^3$ and $\tau f=\psi(f)$ with
$\psi=Y(A+Y)^2$, $A=z^{(1-d)/d}$ and $t=3$.

(i) \emph{$w$ and $f$ are transcendental over $\mathcal Z$.} Suppose that
$u\in\C(z)$. A pole of $\sigma u$ of order $k$ at a point $s\neq0$ gives a
pole of order $3k$ of $u$ at $s$. Hence $\sigma u$ has poles of order $3k$ at
the $d$-th roots of $s$, and so infinitely many poles. So $u$ is a Laurent
polynomial, hence a polynomial, of degree $D=3dD+3d-1$, which is impossible.
So $u\notin\C(z)$, and $w\notin\mathcal Z$ (Lemma~\ref{p7:rem:3.2}). Hence
$w$ and $f=w^2$ are transcendental over $\mathcal Z$
(Proposition~\ref{p7:prop:2.1} for the fiber $A\,Y+Y^3$).

(ii) \emph{$\Lambda\langle f\rangle$ is not a base.} The functions
$w_k:=\tau^{-k}w$ satisfy $w_k=\varphi_k(w_{k+1})$ with
$\varphi_k=z^{d^k(1-d)}\,Y+Y^3$, which is odd. So the automorphisms
$w_k\mapsto-w_k$ of $\Lambda(w_k)$ over $\Lambda$ are compatible. They
define an automorphism of $\bigcup_k\Lambda(w_k)$ that fixes every
$f_k=w_k^2$, hence fixes $\Lambda\langle f\rangle$, and moves $w$. So
$w\notin\Lambda\langle f\rangle$, and $\Lambda\langle f\rangle(w)$ is a
finite $\tau$-stable extension of degree $2$.

(iii) \emph{$\psi$ is not a power map.} One has $\psi'=(A+Y)(A+3Y)$. So
$\psi$ has the three critical points $-A$, $-A/3$, $\infty$, and it is not
$c\,Y^{\pm3}$ in any coordinate. Its admissible function is $n(0)=n(\infty)
=2$ and $n=1$ elsewhere. Indeed \eqref{p7:eq:star} holds at $0$ (where
$\nu(0)=0$ and $e=1$), at $\infty$ (where $\nu(\infty)=\infty$ and $e=3$), at
$-A$ (where $\nu(-A)=0$, $e=2$, and $2=1\cdot\gcd(2,2)$), and trivially
elsewhere. This is the cyclic type of Proposition~\ref{p7:prop:2.8}(f) with
$N=2$, $a=1$, $h=A+Y$ and $c=c_0=e=1$.
\end{example}

For power and multiplicative fibers the classification can be made complete.

\begin{theorem}[power and multiplicative fibers]\label{p7:thm:2.10}
Let $\Lambda$ be a base, $y\in\mathfrak P\setminus\Lambda$, $\tau
y=b\,y^{\varepsilon t}$ with $b\in\Lambda^\times$, $\varepsilon=\pm1$ and
$t\ge1$. (For $t=1$ this is type (M) of Theorem~\ref{p7:thm:2.5} in the
coordinate $y=m(f)$, where $\Lambda\langle f\rangle=\Lambda(y)$. For $t\ge2$
and $\varepsilon=1$ it is type (P) with $y=f$. For $t\ge2$ and
$\varepsilon=-1$ it is the fiber $b/Y^t$.)
\begin{enumerate}
\item[(a)] Every finite $\tau$-stable extension of $\Lambda\langle y\rangle$
in $\mathfrak P$ is $\Lambda\langle y\rangle(w)$ with $w^N=c\,y$,
$c\in\Lambda^\times$, $\gcd(N,t)=1$, $\tau w=e\,w^{\varepsilon t}$,
$e\in\Lambda$ and $e^N=\tau(c)\,b\,c^{-\varepsilon t}$. Its degree is $N$.
\item[(b)] $\Lambda\langle y\rangle$ is not a base if and only if there
are a prime $\ell\nmid t$ and $c\in\Lambda^\times$ with
$b\,\tau(c)\,c^{-\varepsilon t}\in(\Lambda^\times)^\ell$. Equivalently,
$c\,y=w^\ell$ with $\tau w=e\,w^{\varepsilon t}$ and $e\in\Lambda$. Up to the
gauge $y\mapsto c\,y$, the coefficient $b$ is an $\ell$-th power.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: the radical form.} Let $M\neq\Lambda\langle y\rangle$ be a
finite $\tau$-stable extension. For $t=1$, by Theorem~\ref{p7:thm:2.5}(b),
$M\subset\Lambda\langle y\rangle(w)$ with $w^N=c\,y$, $c\in\Lambda^\times$,
$\tau w=e\,w^\varepsilon$, $e\in\Lambda$ and $e^N=\tau(c)\,b\,
c^{-\varepsilon}$. Let $t\ge2$. By Proposition~\ref{p7:prop:2.8}(a),
$M\subset M'\cdot\Lambda\langle y\rangle$ with $M'$ Galois and an admissible
function $n$ with support $B$. Here $\nu(\{0,\infty\})\subset\{0,\infty\}$
and $\CV\subset\{0,\infty\}$. A point $q\in B':=B\setminus\{0,\infty\}$ is
not a critical value. So its $t$ preimages are distinct, lie in $B$
(Proposition~\ref{p7:prop:2.8}(b)), and do not lie in $\{0,\infty\}$. Hence
$|B'|\ge t\cdot|B'|$, $B'=\emptyset$, $B=\{0,\infty\}$, and $n$ has signature
$(N,N)$. By Proposition~\ref{p7:prop:2.8}(f), with $m=\mathrm{id}$, $h=1$ and
$a=\varepsilon t$, one has $\gcd(N,t)=1$ and $M'=\Lambda(w)$ with $w^N=c\,y$,
$\tau w=e\,w^{\varepsilon t}$ (the root of unity is put into $e$) and
$e^N=\tau(c)\,b\,c^{-\varepsilon t}$. So in all cases $M\subset\Lambda\langle
y\rangle(w)$ with $\gcd(N,t)=1$.

\emph{Step 2: the degree.} Let $\gcd(N,t)=1$ and $w^N=c\,y$. Put
$y_k=\tau^{-k}y$. Then $y=b_k\,y_k^{(\varepsilon t)^k}$ with
$b_k\in\Lambda^\times$. Suppose that $w^j\in\Lambda(y_k)$ for some $k$ and
some $0<j<N$. Then $(w^j)^N=c^jb_k^j\,y_k^{j(\varepsilon t)^k}$ is an $N$-th
power in $\Lambda(y_k)$. So $N\mid jt^k$, hence $N\mid j$, which is
impossible. As $\mu_N\subset\Lambda$, it follows that
$[\Lambda\langle y\rangle(w):\Lambda\langle y\rangle]=N$ and that
$\Lambda\langle y\rangle(w)/\Lambda\langle y\rangle$ is cyclic.

\emph{Step 3.} The field $M$ of Step 1 is an intermediate field of the cyclic
extension $\Lambda\langle y\rangle(w)/\Lambda\langle y\rangle$. So
$M=\Lambda\langle y\rangle(w^{N/N_1})$ for a divisor $N_1$ of $N$. The
element $w_1=w^{N/N_1}$ satisfies $w_1^{N_1}=c\,y$ and $\tau
w_1=e_1\,w_1^{\varepsilon t}$ with $e_1=e^{N/N_1}$, $e_1^{N_1}=\tau(c)\,b\,
c^{-\varepsilon t}$, and $\gcd(N_1,t)=1$. This is (a).

(b) Suppose that $\Lambda\langle y\rangle$ is not a base. Take a proper
extension as in (a), with $N\ge2$, and a prime $\ell\mid N$. Then $\ell\nmid
t$ and $(e^{N/\ell})^\ell=\tau(c)\,b\,c^{-\varepsilon t}$. Conversely, let
$\ell$, $c$ and $e\in\Lambda$ satisfy $e^\ell=\tau(c)\,b\,c^{-\varepsilon
t}$. Choose $w\in\mathfrak P$ with $w^\ell=c\,y$. Then $(\tau
w)^\ell=\tau(c)\,b\,y^{\varepsilon t}=(e\,w^{\varepsilon t})^\ell$, so $\tau
w=\zeta\,e\,w^{\varepsilon t}$. Hence $\Lambda\langle y\rangle(w)$ is
$\tau$-stable, and it has degree $\ell$ by Step 2.
\end{proof}

So in types (M) and (P) the only new radicals have order prime to $t$, and
one exists exactly when the coefficient is, up to gauge, a perfect $\ell$-th
power. Radicals of order dividing a power of $t$ are never new. In
Example~\ref{p7:ex:2.12}(1), $\Lambda\langle f\rangle$ contains $\sigma f$,
which is a $t$-th root of $f/(1-z)$.

Over $\Lambda=\mathcal Z$ the condition of Theorem~\ref{p7:thm:2.10}(b) can be
written with divisors on $\C^\times$.

\begin{proposition}[the condition over $\mathcal Z$]\label{p7:prop:2.11}
For $c\in\mathcal Z^\times$, write $c=R(z^{1/n})$ with $R\in\C(s)$, and define
$m_c\colon\C\to\Z$ by $m_c(u)=\ord_{s=\exp(u/n)}R(s)$. Then $m_c$ does not
depend on $n$. It is periodic with period $2\pi i\,n$, and its support is a
finite union of classes modulo $2\pi i\,n\Z$. Every such function is $m_c$
for some $c$. Moreover $m_{cc'}=m_c+m_{c'}$, $m_{\sigma c}(u)=m_c(d\,u)$,
$m_{\sigma^{-1}c}(u)=m_c(u/d)$, and $c\in(\mathcal Z^\times)^\ell$ if and only
if $m_c\equiv0\bmod\ell$. Let $\Lambda=\mathcal Z$ and let $\ell\nmid t$ be a
prime. The condition of Theorem~\ref{p7:thm:2.10}(b) holds if and only if the
function
\[
S_b(u)=\begin{cases}\sum_{i\ge0}(\varepsilon t)^{-(i+1)}\,m_b(u/d^i)\bmod\ell
& (\tau=\sigma^{-1}),\\[2pt]
-\sum_{i\ge1}(\varepsilon t)^{i-1}\,m_b(u/d^i)\bmod\ell & (\tau=\sigma),
\end{cases}\qquad u\neq0,
\]
(the sums are finite) coincides on $\C\setminus\{0\}$ with a function
$m\colon\C\to\Z/\ell$ that is periodic modulo $2\pi i\,n$ for some $n$, has
support in finitely many classes, and satisfies
$(\varepsilon t-1)\,m(0)\equiv m_b(0)\bmod\ell$.
\end{proposition}

\begin{proof}
\emph{Independence of $n$.} One has $R(z^{1/n})=R_1(z^{1/(nk)})$ with
$R_1(s)=R(s^k)$, and $s\mapsto s^k$ is unramified on $\C^\times$. The zeros
and poles of $R$ in $\C^\times$ are finitely many points, and each is a class
of $u$ modulo $2\pi i\,n$. Conversely
$c=\prod_j(z^{1/n}-s_j)^{m_j}$ realizes a given function. Next,
$\sigma c=R(z^{d/n})=R(s^d)$ at $s=z^{1/n}$, of order $m_c(du)$ at
$s=\exp(u/n)$. Write $c=\gamma\,z^{k/n}\prod_j(z^{1/n}-s_j)^{m_j}$. Constants
and powers of $z$ are $\ell$-th powers in $\mathcal Z$. So $c$ is an $\ell$-th
power if and only if all $m_j$ are divisible by $\ell$. The condition of
Theorem~\ref{p7:thm:2.10}(b) is therefore $m_{\tau c}+m_b\equiv\varepsilon
t\,m_c\bmod\ell$ for some $c$. For $\tau=\sigma^{-1}$ this reads
$m_c(u/d)+m_b(u)\equiv\varepsilon t\,m_c(u)$, and for $\tau=\sigma$ it reads
$m_c(du)+m_b(u)\equiv\varepsilon t\,m_c(u)$. For $u\neq0$ the points $u/d^i$
are distinct and tend to $0$. So only finitely many of them lie in the
discrete supports of $m_c$ and $m_b$. For $\tau=\sigma^{-1}$, solve the
relation for $m_c(u)$, which is possible because $\varepsilon t$ is
invertible modulo $\ell$. For $\tau=\sigma$, apply the relation at $u/d$.
Iterating gives $m_c\equiv S_b$ on $\C\setminus\{0\}$. At $u=0$ the relation
reads $(\varepsilon t-1)\,m_c(0)\equiv m_b(0)$. Conversely, $S_b$ satisfies
the relation at every $u\neq0$ (shift the index of summation). So a function
$m$ as stated satisfies it everywhere. Lift $m$ to a $\Z$-valued periodic
function with support in finitely many classes to get $c$.
\end{proof}

\begin{example}[both ways]\label{p7:ex:2.12}
Let $\Lambda=\mathcal Z$.

(1) \emph{$f=(1-z)(\sigma f)^t$, $f(0)=1$, $t\ge2$: $\Lambda\langle
f\rangle$ is a base.} Here $f=\prod_k(1-z^{d^k})^{t^k}\notin\mathcal Z$. A
rational solution $R$ would have $(1-t)\ord_1R=1$, and order
$t^k\ord_1R\neq0$ at the primitive $d^k$-th roots of unity. Here
$\tau=\sigma^{-1}$, $b=1-z^{1/d}$, $\varepsilon=1$ and $m_b(u)=[u\in2\pi
i\,d\Z]$. For $u=2\pi i\,r$ with $r\in\Z\setminus\{0\}$, let $v=v_d(r)$ be
the exponent of $d$ in $r$. Then $S_b(u)=t^{-1}+\dots+t^{-v}$. A function $m$
periodic modulo $2\pi i\,n$ would have $m(2\pi i\,n)=m(2\pi i\,nd)$. But
$S_b(2\pi i\,nd)-S_b(2\pi i\,n)=t^{-(v_d(n)+1)}\not\equiv0\bmod\ell$. So for no
prime $\ell\nmid t$ is there a $c$.

(2) \emph{$f(z)=(1-z)\,f(z^d)$: $\mathcal Z(f)$ is a base.} This is type (M),
with $f=\prod_k(1-z^{d^k})\notin\mathcal Z$, $\tau=\sigma$,
$b=(1-z)^{-1}$ and $\varepsilon t=1$. At $u=0$ the condition reads $0\equiv
m_b(0)=-1\bmod\ell$, which is impossible for every $\ell$. (Also $S_b(2\pi
i\,r)=v_d(r)$, which is not periodic.)

(3) \emph{$f=(1-z)^3(\sigma f)^2$, $f(0)=1$: $\Lambda\langle f\rangle$ is not
a base.} Here $f=w^3$ with $w=(1-z)(\sigma w)^2=\prod_k(1-z^{d^k})^{2^k}$,
and $f\notin\mathcal Z$, since a rational solution would have order
$-3\cdot2^k$ at the primitive $d^k$-th roots of unity. With
$\tau=\sigma^{-1}$, $b=(1-z^{1/d})^3$, $\ell=3\nmid2$ and $c=1$, the field
$\Lambda\langle f\rangle(w)$ is a $\tau$-stable extension of degree $3$.

(4) \emph{$f=(1-z)^2\,\sigma f$, $f(0)=1$: $\mathcal Z(f)$ is not a base.} Here
$f\notin\mathcal Z$, the fiber is of type (M), $\tau=\sigma^{-1}$,
$b=(1-z^{1/d})^2$, $\ell=2$ and $c=1$. The new square root is
$\prod_k(1-z^{d^k})$.
\end{example}
\section{Pairs of fibers}\label{sec:pairs}

Two fibers over a base are dependent only if one of them is, up to a shift,
a rational function of the other. This section makes the rational function
explicit. For the class $\mathcal C$ it is a Möbius map or a multiplication
by an element of the base. For fibers of degree at least $2$ that are not
geometrically special it is a right compositional factor of a twisted iterate.

\subsection{The class \texorpdfstring{$\mathcal C$}{C}}\label{sec:pairsC}

\begin{definition}[pairs]\label{p7:def:2.6}\label{p7:sec:2.6}
Let $\Lambda$ be a base, $f,g\notin\Lambda$, $\tau f=\psi(f)$ and $\tau
g=\chi(g)$ with $\psi,\chi\in\Lambda(Y)$.
\end{definition}

\begin{lemma}\label{p7:lem:2.6}
If $\Lambda\langle f\rangle$ is a base, then $f$ and $g$ are algebraically
dependent over $\Lambda$ if and only if $\tau^kg=\rho(f)$ for some $k\ge0$ and
some nonconstant $\rho\in\Lambda(Y)$. In that case
$\rho^\tau\circ\psi=\chi^{\tau^k}\circ\rho$ and $\deg\psi=\deg\chi$.
\end{lemma}

\begin{proof}
If $f$ and $g$ are dependent, then $g$ is algebraic over
$\Lambda\langle f\rangle$. Hence $g\in\Lambda\langle f\rangle$ by
Proposition~\ref{p7:prop:2.1}. So $g=\rho_0(f_k)$ for some $k$ and
$\tau^kg=\rho_0^{\tau^k}(f)$. Apply $\tau$: $\rho^\tau(\psi(f))=
\chi^{\tau^k}(\rho(f))$, and $f$ is transcendental. For the degrees,
$\deg\rho\cdot\deg\psi=\deg\chi\cdot\deg\rho$.
\end{proof}

\begin{theorem}\label{p7:thm:2.7}
Let $\psi,\chi$ be in the class $\mathcal C$ and $f,g\notin\Lambda$.
\begin{enumerate}
\item[(a)] $f$ Möbius of type (G0) or affine, $g$ Möbius. Then $f$ and
$g$ are dependent if and only if $g=\rho(f)$ with $\rho\in\PGL_2(\Lambda)$
and $\rho^\tau\circ\psi=\chi\circ\rho$.
\item[(b)] $f$, $g$ unicritical, with $a\neq0$ and $a'\neq0$. Then $f$
and $g$ are dependent if and only if they have the same degree $t$ and
$\tau^kg=c\,f$ for some $k\in\Z$ and $c\in\Lambda^\times$.
\item[(c)] A Möbius fiber and a unicritical fiber are independent. So are a
generic unicritical fiber and a power fiber, and a Möbius fiber of type (G0)
or affine and a fiber of type (M).
\item[(d)] $f$, $g$ of type (M), with multiplicative coordinates
$y=m(f)$ and $y'=m'(g)$: they are dependent if and only if $y'^N=c\,y^n$ for
some $N\ge1$, $n\neq0$ and $c\in\Lambda^\times$. $f$, $g$ power fibers:
they are independent if their degrees differ. If the degrees agree, they are
dependent if and only if $(\tau^kg)^N=c\,f^n$
for some $k\in\Z$, $N\ge1$, $n\neq0$ and $c\in\Lambda^\times$.
\item[(e)] Let $f_1,\dots,f_n\notin\Lambda$ be unicritical fibers over
$\Lambda$ with $a_i\neq0$. They are algebraically independent over $\Lambda$
if and only if no two of them are related as in (b).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Theorem~\ref{p7:thm:2.5}, $\Lambda(f)$ is a base. By
Lemma~\ref{p7:lem:2.6}, with $k=0$ since $\Lambda\langle f\rangle=\Lambda(f)$,
$g=\rho(f)$ and $\rho^\tau=\chi\circ\rho\circ\psi^{-1}$. The set $\Crit\rho$
satisfies $\tau(\Crit\rho)=\Crit(\rho^\tau)=\psi(\Crit\rho)$, so it is
$\nu$-invariant. If $\deg\rho\ge2$, it has at least two points, and $f$ is of
type (M) by Lemma~\ref{p7:lem:2.4}. So $\deg\rho=1$.

(c) Suppose that the two fibers are dependent. \emph{Möbius against
unicritical.} If one of the two is generic, apply Lemma~\ref{p7:lem:2.6} with
that one as $f$: the degrees $1$ and $t\ge2$ differ. Let $f$ be a power fiber
and $g$ of type (M). The field $\Lambda\langle f\rangle^{\mathrm{cl}}$ is a
base (Lemma~\ref{p7:lem:1.4}), so $g\in\Lambda\langle f\rangle^{\mathrm{cl}}$
by Proposition~\ref{p7:prop:2.1}. Hence $g\in\Lambda(\tau^{-k}w)$ for some $k$
and some $w$ as in Theorem~\ref{p7:thm:2.5}(b), since $\tau^{-k}f$ and $w$
are rational in $\tau^{-k}w$. So $\tau^kg=\rho(w)$ with $\tau w=e\,w^t$, and
$\rho^\tau\circ(eY^t)=\chi^{\tau^k}\circ\rho$. The two sides have degrees
$t\deg\rho$ and $\deg\rho$, a contradiction. \emph{A generic unicritical $f$
and a power fiber $g$.} If the degrees differ, Lemma~\ref{p7:lem:2.6}
applies. Let the degrees agree. Then $\tau^kg=\rho(f)$ and
$\rho^\tau\circ\psi=(b''Y^t)\circ\rho$. The set
$T:=\rho^{-1}(\{0,\infty\})$ satisfies $\nu^{-1}(T)=T$, and $|T|\ge2$. A
finite set with $\nu^{-1}(T)=T$ consists of points with a single preimage.
So $T\subset\{c_1,\infty\}$. Then $0\in\nu^{-1}(c_1)\subset T$ gives
$c_1=0$, a contradiction. \emph{A Möbius $f$ of type (G0) or affine, and $g$
of type (M).} By (a), $g=\rho(f)$ with $\rho$ Möbius, and $\rho^{-1}$ carries
the two-point invariant set of $g$ to one of $f$.

(d) \emph{Type (M).} Let $f$ and $g$ be dependent. Then $g\in
\Lambda(f)^{\mathrm{cl}}$, so $g=\rho(w)$ with $w^N=c\,y$ and $\tau
w=e\,w^\varepsilon$ (Theorem~\ref{p7:thm:2.5}(b)). As in (a), $\Crit\rho$ is
invariant for the fiber of $w$. Hence $\Crit\rho\subset\{0,\infty\}$
(Lemma~\ref{p7:lem:2.4} applied to $w$). So $\rho=m_2\circ(w^n)$ with $n\neq0$.
With $m_3\in\PGL_2(\Lambda)$ moving $\rho(0)$, $\rho(\infty)$ to $0,\infty$,
one gets $m_3(g)=c'w^n$ with $c'\in\Lambda^\times$. The two-point invariant
set of $g$ is $\{\rho(0),\rho(\infty)\}$ (Lemma~\ref{p7:lem:2.4}). So $m_3(g)$
is $y'$ up to a constant factor and inversion, and $y'^N=c''y^{\pm n}$.
\emph{Power fibers.} Let $t$ and $t'$ be the degrees of $f$ and $g$. Here
$\tau^kg=\rho(w)$ and $\rho^\tau\circ(eY^t)=(b''Y^{t'})\circ\rho$. The degrees
of the two sides are $t\deg\rho$ and $t'\deg\rho$, so $t=t'$. So power fibers
of different degrees are independent. The set $\rho^{-1}(\{0,\infty\})$ is totally invariant
under $Y\mapsto eY^t$, hence contained in $\{0,\infty\}$. So $\rho=c'Y^n$.
Conversely, the relations are algebraic relations.

(b) The ``if'' part is clear. Let $f$ and $g$ be dependent. By
Theorem~\ref{p7:thm:2.5}, $\Lambda\langle f\rangle$ and
$\Lambda\langle g\rangle$ are bases. By Lemma~\ref{p7:lem:2.6} the degrees
agree, and there are $k\in\Z$ and $\rho\in\Lambda(Y)$ with $\tau^kg=\rho(f)$.
Among all such pairs $(k,\rho)$ choose one with $n=\deg\rho$ minimal. Replace
$g$ by $\tau^kg$. This is again a unicritical fiber over $\Lambda$ with
nonzero constant term, with map $\chi=a'+b'Y^t$. Now $g=\rho(f)$ and
$\rho^\tau\circ\psi=\chi\circ\rho$.

\emph{Step 1: $\rho$ is a polynomial.} Let $S=\rho^{-1}(\infty)$. Then
$S=(\chi\circ\rho)^{-1}(\infty)=\psi^{-1}(\tau S)$. Since $|\tau S|=|S|$,
every point of $\tau S$ has one $\psi$-preimage. So $\tau S\subset\{a,\infty\}$
and $S\subset\{0,\infty\}$. If $0\in S$, then $a=\psi(0)\in\tau
S\subset\{0,\infty\}$, which is excluded. So $S=\{\infty\}$.

\emph{Step 2: ramification.} For $p\in K$,
$e_\rho(p)\,e_\chi(\rho(p))=e_\psi(p)\,e_{\rho^\tau}(\psi(p))$. Let $R$ be the
set of roots of $\rho$. For $p\in R$ with $p\neq0$ this gives
$e_{\rho^\tau}(\psi(p))=t\,e_\rho(p)$, and $\rho^\tau(\psi(p))=\chi(0)=a'$.

\emph{Step 3: $\rho(0)=0$.} Suppose that $0\notin R$. Then
\[
n=\sum_{p\in R}e_\rho(p)=\sum_{q\in\psi(R)}\ \sum_{p\in R,\ \psi(p)=q}
\frac{e_{\rho^\tau}(q)}{t}\le\sum_{q\in\psi(R)}e_{\rho^\tau}(q)\le n.
\]
The last inequality holds because $\psi(R)$ lies in the fiber of $\rho^\tau$
over $a'$. So $\rho^\tau-a'=\gamma\prod_q(Y-q)^{e(q)}$ with all $e(q)$
divisible by $t$. Hence $\rho^\tau=a'+b'(\rho_1^\tau)^t$ and
$\rho=\chi^{\tau^{-1}}\circ\rho_1$ with a polynomial $\rho_1=\gamma_1m_1$,
$m_1$ monic. Since $m_1^t\in\Lambda[Y]$ is monic, $m_1\in\Lambda[Y]$: its
Galois conjugates are monic $t$-th roots of the same polynomial. From
$\chi^{\tau^{-1}}(\tau^{-1}g)=g=\chi^{\tau^{-1}}(\rho_1(f))$ one gets
$\tau^{-1}g=\zeta\rho_1(f)$ with $\zeta^t=1$. Then $\gamma_1\in\Lambda\langle
f\rangle$ is algebraic over $\Lambda$, so $\gamma_1\in\Lambda$. Indeed
$\Lambda$ is algebraically closed in each rational function field
$\Lambda(\tau^{-k}f)$, hence in their union. So
$\tau^{-1}g=(\zeta\rho_1)(f)$ with $\deg\rho_1=n/t<n$, against minimality.

\emph{Step 4: the shape.} So $0\in R$. Put $\mu:=e_\rho(0)$. Step 2 at $p=0$
reads $\mu t=t\,e_{\rho^\tau}(a)$, so $\mu=e_{\rho^\tau}(a)$, and
$\rho^\tau(a)=a'$. As in Step 3,
\[
n-\mu=\sum_{p\in R\setminus0}e_\rho(p)\le\sum_{q\in\psi(R\setminus0)}
e_{\rho^\tau}(q)\le n-\mu,
\]
with equality. Let $h=\prod_q(Y-q)^{e(q)/t}$ over $q\neq a$, let $m=\deg h$,
and let $s$ be the number of distinct roots of $h$. Then
\[
\rho=\gamma\,Y^\mu\,h(\psi(Y)),\qquad
\rho^\tau=a'+\gamma'\,(Y-a)^\mu\,h(Y)^t,\qquad n=\mu+tm.
\]
If $t\mid\mu$, then $\rho$ is a polynomial in $Y^t$, so $\rho=\rho_3\circ\psi$
and $\tau^{-1}g=\rho_3^{\tau^{-1}}(f)$, of smaller degree. This is excluded.
So $t\nmid\mu$.

\emph{Step 5: counting.} The polynomial $P:=\rho^\tau=\tau(\gamma)\,Y^\mu\,
h^\tau(\tau a+\tau b\,Y^t)$ satisfies $P(\zeta Y)=\zeta^\mu P(Y)$ for
$\zeta^t=1$. In the fiber $P=a'$ the ramification is $(\mu-1)+(tm-s)$. The
fibers over the values $\zeta^{i\mu}a'$ are images of this one under
$Y\mapsto\zeta^iY$. There are $t_1=t/\gcd(t,\mu)\ge2$ of them, because
$a'\neq0$. The total finite ramification of $P$ is $n-1$. So
$t_1(tm-s+\mu-1)\le tm+\mu-1$, hence
\[
(t_1-1)(tm+\mu-1)\le t_1s\le t_1m.
\]
If $m=0$, then $\mu=1$, $n=1$ and $\rho=\gamma Y$. So $g=\gamma f$, which is
the claim. If $m\ge1$, then $tm+\mu-1\le2m$. This forces $t=2$, $\mu=1$,
$t_1=2$ and $s=m$. Then all finite critical values of $P=\rho^\tau$ are $a'$
and $-a'$, and both are attained. So the critical values of $\rho$ are $\pm
e$ with $e=\tau^{-1}a'$. Compare the finite critical values of the two sides
of $\rho^\tau\circ\psi=\chi\circ\rho$. On the left they are
$\{a',-a'\}\cup\{\rho^\tau(a)\}=\{a',-a'\}$. On the right they are
$\{a'\}\cup\{\chi(\pm e)\}=\{a',a'+b'e^2\}$. So $a'+b'e^2=-a'$. Then $\chi$
is a Chebyshev fiber, and $g\in\Lambda$ by Lemma~\ref{p7:lem:1.7}(a). This
is a contradiction.

(e) Induction on $n$. Let $f_1,\dots,f_{n-1}$ be independent and $f_n$
algebraic over $\Lambda(f_1,\dots,f_{n-1})$. The field
$M:=\Lambda\langle f_1\rangle\cdots\langle f_{n-2}\rangle$ is a base, by
Theorem~\ref{p7:thm:2.5} applied repeatedly: each $f_i$ is transcendental
over the previous field and has $a_i\neq0$. Moreover $f_{n-1}\notin M$, and
$f_{n-1}$, $f_n$ are dependent over $M$. If $f_n\in M$, then
$f_1,\dots,f_{n-2},f_n$ are dependent, and the induction hypothesis applies.
Otherwise (b) over $M$ gives $\tau^kf_n=c\,f_{n-1}$ with $c\in M^\times$ and
$\tau(c)\,a_{n-1}=\tau^k(a_n)$. So $\tau c\in\Lambda$, hence $c\in\Lambda$,
and $f_{n-1}$, $f_n$ are related over $\Lambda$.
\end{proof}

\subsection{Rational fibers of degree at least \texorpdfstring{$2$}{2}}\label{sec:pairsrat}

We turn to pairs of fibers of degree at least $2$ outside the class
$\mathcal C$.

\begin{definition}[twisted iterates]\label{p7:def:2.13}
For $\chi\in\Lambda(Y)$ and $j\ge0$ put
$\chi^{(j)}=\chi^{\tau^{j-1}}\circ\dots\circ\chi^\tau\circ\chi$, so that
$\tau^jg=\chi^{(j)}(g)$ when $\tau g=\chi(g)$.
\end{definition}

\begin{theorem}[pairs]\label{p7:thm:2.13}
Let $\Lambda$ be a base, $f,g\in\mathfrak P\setminus\Lambda$, $\tau
f=\psi(f)$ and $\tau g=\chi(g)$ with $\deg\psi,\deg\chi\ge2$. Assume
that $\Lambda\langle f\rangle$ and $\Lambda\langle g\rangle$ are bases. By
Proposition~\ref{p7:prop:2.8}(d) this holds when $\psi$ and $\chi$ are not
geometrically special.
\begin{enumerate}
\item[(a)] $f$ and $g$ are algebraically dependent over $\Lambda$ if and only
if $\Lambda\langle f\rangle=\Lambda\langle g\rangle$. Then
$\deg\psi=\deg\chi$.
\item[(b)] Let $f$ and $g$ be dependent. Replace $g$ by $\tau^{-m}g$ (and
$\chi$ by $\chi^{\tau^{-m}}$) with $m$ such that $f\in\Lambda(\tau^{-m}g)$.
Then $f=\beta(g)$ with $\beta\in\Lambda(Y)$. Put $H_j=\Lambda(f)\cdot
\Lambda(\tau^jg)$. This is a decreasing chain of fields between $\Lambda(f)$
and $\Lambda(g)$, stationary from some $J$ on. Then one of the following
holds.
\begin{enumerate}
\item[(b1)] $H_J=\Lambda(f)$. Then $\tau^Jg=\alpha(f)$ with
$\alpha\in\Lambda(Y)$, $\alpha\circ\beta=\chi^{(J)}$ and
$\beta^{\tau^J}\circ\alpha=\psi^{(J)}$.
\item[(b2)] $[H_J:\Lambda(f)]\ge2$. Then $\psi$ is geometrically special: the
Galois closure $\hat H$ of $H_J$ over $\Lambda(f)$ has the properties of $M'$
in Proposition~\ref{p7:prop:2.8}(a), except that it lies in
$\Lambda\langle f\rangle$, and its ramification function is a
$\Lambda$-rational admissible function for $\psi$.
\end{enumerate}
\item[(c)] Consequently, if $\psi$ is not geometrically special, then $f$
and $g$ are dependent if and only if, after a shift of $g$,
$\Lambda(\tau^Jg)\subset\Lambda(f)\subset\Lambda(g)$ for some $J\ge0$. That
is, $f=\beta(g)$ with $\beta$ a right compositional factor of the twisted
iterate $\chi^{(J)}$. Suppose in addition that, for all $j$, the only fields
between $\Lambda(\tau^jg)$ and $\Lambda(g)$ are the $\Lambda(\tau^ig)$ with
$0\le i\le j$, that is, the twisted iterates of $\chi$ have only the trivial
decompositions. Then $f$ and $g$ are dependent if and only if
$f=\mu(\tau^kg)$ for some $k\in\Z$ and $\mu\in\PGL_2(\Lambda)$. In that case
$\mu^\tau\circ\chi^{\tau^k}=\psi\circ\mu$.
\end{enumerate}
No bound on $J$ in terms of $t$ is known (Problem~\ref{p11:prob:5}).
\end{theorem}

\begin{proof}
(a) Let $f$ and $g$ be dependent. Then $g$ is algebraic over the base
$\Lambda\langle f\rangle$, and $\chi\in\Lambda(Y)$. So $g\in\Lambda\langle
f\rangle$ by Proposition~\ref{p7:prop:2.1}, and $\Lambda\langle g\rangle
\subset\Lambda\langle f\rangle$ because $\Lambda\langle f\rangle$ is
inversive. The other inclusion holds by symmetry. Conversely, if
$g\in\Lambda\langle f\rangle$, then $g$ is algebraic over $\Lambda(f)$. The
degrees agree by Lemma~\ref{p7:lem:2.6}.

(b) One has $f\in\Lambda\langle g\rangle=\bigcup_m\Lambda(\tau^{-m}g)$. Let
$E_k=\Lambda(\tau^{-k}f)$ and $G_k=\Lambda(\tau^{-k}g)$. Then
$H_j=E_0\cdot G_{-j}\supset H_{j+1}$, all between $E_0$ and $G_0$, and
$[G_0:E_0]$ is finite. Let $H=H_J=H_{J+1}$. Then $\tau H=E_{-1}\cdot
G_{-J-1}$, so $E_0\cdot\tau H=H_{J+1}=H$. Put $N:=[H:E_0]$. Then
$N=[\tau H\cdot E_0:E_0]\le[\tau H:E_{-1}]=N$. So $\tau H$ and $E_0$ are
linearly disjoint over $E_{-1}$, and $\tau H\subset H$. Let $N=1$. Then
$G_{-J}\subset E_0$, that is, $\tau^Jg=\alpha(f)$. The two identities follow
from $\tau^Jg=\alpha(\beta(g))$ and $\tau^Jf=\beta^{\tau^J}(\tau^Jg)=
\beta^{\tau^J}(\alpha(f))$, since $g$ and $f$ are transcendental. Let
$N\ge2$, and let $\hat H$ be the Galois closure of $H$ over $E_0$ in
$\mathfrak P$. Then $\tau\hat H$ is the Galois closure of $\tau H$ over
$E_{-1}$, and $\hat H\subset\tau\hat H\cdot E_0$, because the right side is
Galois over $E_0$ and contains $\tau H\cdot E_0=H$. Moreover $[\tau\hat
H\cdot E_0:E_0]\le[\tau\hat H:E_{-1}]=[\hat H:E_0]$. So $\hat H=\tau\hat
H\cdot E_0$ and $\tau\hat H\subset\hat H$. Applying $\tau^{-1}$ gives
$[\hat H\cdot E_1:E_1]=[\hat H:E_0]$. The algebraic closure of $\Lambda$ in
$\hat H$ is finite over $\Lambda$ and $\tau$-stable, so it is $\Lambda$.
These are the properties of $M'$ used in Section~\ref{sec:descent} and in the
proof of Proposition~\ref{p7:prop:2.8}(a) for the genus, for
\eqref{p7:eq:star} and for the signature. The property $M'\not\subset
\Lambda\langle f\rangle$ is not used there. So the ramification function of
$K\cdot\hat H$ over $K(f)$ is a $\Lambda$-rational admissible function for
$\psi$. Finally, $\hat H\cdot\Lambda\langle f\rangle$ is a finite
$\tau$-stable extension of the base $\Lambda\langle f\rangle$, so $\hat
H\subset\Lambda\langle f\rangle$.

(c) The first statement is (b), and the converse is trivial. In the second,
$\Lambda(f)=\Lambda(\tau^ig)$ for some $i$, so $f$ is a Möbius transform over
$\Lambda$ of $\tau^ig$. Apply $\tau$ to $f=\mu(\tau^kg)$ to get the last
identity.
\end{proof}

The hypothesis on decompositions in Theorem~\ref{p7:thm:2.13}(c) cannot be
dropped.

\begin{example}[dependence without a Möbius relation: $f=z+(\sigma f)^4$,
$g=f^2$]\label{p7:ex:2.14}
Let $\psi=\alpha\circ\beta$ with $\deg\alpha,\deg\beta\ge2$, let
$\chi=\beta^\tau\circ\alpha$, let $\tau f=\psi(f)$ with $f\notin\Lambda$, and
let $g=\beta(f)$. Then $\tau g=\beta^\tau(\alpha(\beta(f)))=\chi(g)$, and
$\Lambda(\tau f)\subsetneq\Lambda(g)\subsetneq\Lambda(f)$, since $\tau
f=\alpha(g)$. For $k\ge0$, $\Lambda(\tau^kg)\subsetneq\Lambda(\tau^kf)
\subset\Lambda(f)$. For $k<0$, $\Lambda(\tau^kg)\supsetneq\Lambda(\tau^{k+1}f)
\supset\Lambda(f)$. So $f$ is not a Möbius transform over $\Lambda$ of any
$\tau^kg$. In the same way $g$ is not one of any $\tau^kf$. Yet $f$ and $g$
are dependent.

An instance: $\tau=\sigma^{-1}$, $\Lambda=\mathcal Z$, and
$f=z+(\sigma f)^4\in z\C[[z]]$, which is transcendental over $\mathcal Z$ by
Lemma~\ref{lem:dyn}(d) of Section~\ref{sec:laws}, with $(d,t)=(d,4)$ and the argument $z$. Here $\psi=z^{1/d}+Y^4$, $\beta=Y^2$,
$\alpha=z^{1/d}+Y^2$, $g=f^2$, and $\tau g=\chi(g)$ with
$\chi=(z^{1/d}+Y^2)^2$. The fiber $\psi$ is unicritical with $a\neq0$. So
$\Lambda\langle f\rangle$ is a base (Theorem~\ref{p7:thm:2.5}). Since
$f=\alpha^{\tau^{-1}}(\tau^{-1}g)\in\Lambda\langle g\rangle$, one has
$\Lambda\langle g\rangle=\Lambda\langle f\rangle$, which is a base. The fiber
$\psi$ is not geometrically special. Indeed, an admissible function has
$|B|\ge2$ and satisfies Proposition~\ref{p7:prop:2.3}(i), (ii) by
\eqref{p7:eq:star}, and the proof of Theorem~\ref{p7:thm:2.5} then gives
$a=0$ or the Chebyshev case with $t=2$. This is case (b1) with $J=1$:
$\chi^{(1)}=\beta^\tau\circ\alpha$ has the nontrivial right factor
$\alpha$. So outside the class $\mathcal C$ (Theorem~\ref{p7:thm:2.7}),
dependence of two fibers does not force $g=\mu(\tau^kf)$.
\end{example}
\section{Towers and blocks}\label{p7:sec:7.3}

This section proves Theorem~\ref{p7:thm:B} and gives the tools that make
its test finite in the cases treated in Sections~\ref{p7:sec:7.5}
and~\ref{sec:blocks}. The proof of the theorem is an induction over the
tower, using Section~\ref{p7:sec:7.2} at each step. The tools are a valuation test for
unicritical steps, a degree bound for Möbius steps over a fiber of degree at
least $2$, and two statements on affine equations.

\begin{proof}[Proof of Theorem~\ref{p7:thm:B}]
(a) The field $\Lambda_{i-1}$ is a base containing $E_{i-1}$ and algebraic
over it. This holds by induction, since $\Lambda\langle f\rangle$ is
algebraic over $\Lambda(f)$ and $\tau$-closures are algebraic
(Lemma~\ref{p7:lem:1.4}). The functions $f_1,\dots,f_n$ are independent over
$\Lambda_0$ if and only if each $f_i$ is transcendental over $E_{i-1}$. This
holds if and only if $f_i$ is transcendental over $\Lambda_{i-1}$, that is,
by Proposition~\ref{p7:prop:2.1}, if and only if $f_i\notin\Lambda_{i-1}$.
Here $\psi_i\in E_{i-1}(Y)\subset\Lambda_{i-1}(Y)$.

(b) Apply over the base $\Lambda_{i-1}$ Theorem~\ref{p7:thm:2.5} (degree $1$
and unicritical steps), Proposition~\ref{p7:prop:2.8}(a), (d), (e) (degree
$\ge2$) and Theorem~\ref{p7:thm:2.10} (types (M) and (P)).

(c) By the hypothesis $\Lambda_j=\Lambda_{j-1}\langle f_j\rangle$ for $j<i$,
one has $\Lambda_{i-1}=\Lambda_0\langle f_1\rangle\cdots\langle
f_{i-1}\rangle=\bigcup_k\tau^{-k}E_{i-1}$. Here $E_{i-1}$ is a $\tau$-field,
because $\tau f_j=\psi_j(f_j)\in E_j$ for rational $\psi_j$ of any degree. Let
$\psi_i\in\PGL_2(E_{i-1})$, and let $y\in\tau^{-k}E_{i-1}$ with $k\ge1$ solve
$\tau y=\psi_i(y)$. Then $\tau y\in\tau^{-(k-1)}E_{i-1}$ and
$y=\psi_i^{-1}(\tau y)\in\tau^{-(k-1)}E_{i-1}$. Descend to $k=0$. If all
earlier fibers are Möbius, then $\tau E_{i-1}=E_{i-1}$.
\end{proof}

\begin{lemma}[valuation test]\label{p7:lem:3.3}
Let $E$ be a $\tau$-field, $v$ a valuation of $E$ with $v\circ\tau=v$, and
$a,b\in E$ with $v(b)=0$, $v(a)<0$, $t\ge2$ and $t\nmid v(a)$. Then $\tau
y=a+b\,y^t$ has no solution in $E$.
\end{lemma}

\begin{proof}
If $v(y)\ge0$, then $v(a)=v(\tau y-by^t)\ge0$. If $v(y)<0$, then
$v(by^t)=t\,v(y)<v(y)=v(\tau y)$, so $v(a)=t\,v(y)$. Both contradict the
hypotheses.
\end{proof}

\begin{lemma}[degree bound over a fiber of degree $\ge2$]\label{p7:lem:3.4}
Let $E=\Lambda(g)$ with $g$ transcendental and $\tau g=\chi(g)$,
$\deg\chi=t_\chi\ge2$. Let $\psi=(A\,Y+B)/(C\,Y+E_0)$ with $A,B,C,E_0\in
\Lambda[g]$ of degree at most $D$. If $y=\rho(g)\in\Lambda(g)$ satisfies
$\tau y=\psi(y)$, then $(t_\chi-1)\deg\rho\le D$.
\end{lemma}

\begin{proof}
The function $\tau y=\rho^\tau(\chi(g))$ has degree $t_\chi\deg\rho$ in $g$.
For $\rho=N/Q$, the function $\psi(\rho(g))=(A\,N+B\,Q)/(C\,N+E_0\,Q)$ has
degree at most $\deg\rho+D$.
\end{proof}

So a Möbius fiber over a tower whose last
fiber has degree $\ge2$ is tested by a rational function of bounded degree
in that fiber. Over a Möbius last fiber one uses poles:
Propositions~\ref{p7:prop:3.6} and~\ref{p7:prop:3.7} and
Section~\ref{p7:sec:7.4}.

\begin{definition}[affine towers]\label{p7:def:3.5}
Let $\Lambda$ be a $\tau$-field. An \emph{affine tower} is a family
$x_1,\dots,x_m\in\mathfrak P$ with $\tau x_k=A_k\,x_k+B_k$, where
$A_k\in\Lambda^\times$ and $B_k\in\Lambda[x_1,\dots,x_{k-1}]$. Put
$E_k=\Lambda(x_1,\dots,x_k)$. The statement (S$_k$) is: there is no
$s\in\Lambda[x_1,\dots,x_{k-1}]$ with $\tau s=A_k\,s+B_k$.
\end{definition}

\begin{proposition}[affine tower lemma]\label{p7:prop:3.6}\leavevmode
\begin{enumerate}
\item[(a)] If (S$_1$), \dots, (S$_m$) hold, then $x_1,\dots,x_m$ are
algebraically independent over $\Lambda$. Moreover, every $s\in E_m$
satisfying an equation $\tau s=A\,s+B$ with $A\in\Lambda^\times$ and
$B\in\Lambda[x_1,\dots,x_m]$ is a polynomial, $s\in\Lambda[x_1,\dots,x_m]$,
with $\deg_{x_m}s\le\deg_{x_m}B+1$.
\item[(b)] Assume (S$_1$), \dots, (S$_m$), and let $y\in\mathfrak P$ satisfy
$\tau y=A\,y+B$ as in (a). If $y$ is algebraic over $E_m$, there is a
polynomial $s$ as in (a), and then $\tau(y-s)=A\,(y-s)$.
\item[(c)] Conversely, in the situation of (b) suppose that a polynomial
$s\in\Lambda[x_1,\dots,x_m]$ with $\tau s=A\,s+B$ exists, and put $h=y-s$,
so that $\tau h=A\,h$. Then $y$ is algebraic over $E_m$ if and only if $h$
is algebraic over $\Lambda$, if and only if $h^e\in\Lambda$ for some
$e\ge1$. When $\Lambda$ is a base, this holds if and only if $h\in\Lambda$.
\end{enumerate}
\end{proposition}

\begin{proof}
Induction on $m$. The case $m=0$ is empty.

\emph{Independence.} Suppose that $x_m$ is algebraic over $E_{m-1}$, with
minimal polynomial $R=Y^e+r_1Y^{e-1}+\cdots$. Then $R^\tau(A_mY+B_m)$
vanishes at $x_m$ and has degree $e$, so it equals $A_m^eR$. The
coefficients of $Y^{e-1}$ give $\tau(-r_1/e)=A_m(-r_1/e)+B_m$. By (a) for
$m-1$, $-r_1/e$ is a polynomial, against (S$_m$).

\emph{Polynomiality.} The map $\tau$ maps $\Lambda[x_1,\dots,x_m]$ to itself
and preserves coprimality and the degree in $x_m$. Write $s=P/Q$ in lowest
terms over $E_{m-1}[x_m]$, with $Q$ monic of degree $q$ in $x_m$. Then $\tau
P/\tau Q=(AP+BQ)/Q$ gives $\tau Q=A_m^q\,Q$. Suppose that $q\ge1$, and write
$Q=x_m^q+\delta_1x_m^{q-1}+\cdots$. The coefficients of $x_m^{q-1}$ give
$\tau(-\delta_1/q)=A_m(-\delta_1/q)+B_m$, against (S$_m$) and (a) for $m-1$.
So $s=\sum_{k\le p}s_kx_m^k$ with $s_k\in E_{m-1}$. The coefficient of
$x_m^p$ gives $\tau(s_p)\,A_m^p=A\,s_p+B_{(p)}$, where $B_{(p)}$ is the
coefficient of $x_m^p$ in $B$, a polynomial in $x_1,\dots,x_{m-1}$. By (a)
for $m-1$, $s_p$ is a polynomial. The coefficient of $x_m^{p-1}$ gives
\[
\tau(s_{p-1})\,A_m^{p-1}=A\,s_{p-1}+B_{(p-1)}-p\,A_m^{p-1}B_m\,\tau(s_p).
\]
This is again an affine equation with polynomial inhomogeneity. Continuing in
this way, all $s_k$ are polynomials. Suppose that $p\ge\deg_{x_m}B+2$. Then
$B_{(p)}=B_{(p-1)}=0$, and $u=-s_{p-1}/(p\,s_p)$ satisfies $\tau
u=A_mu+B_m$ (divide the second identity by the first). This contradicts
(S$_m$).

(b) The minimal polynomial argument applied to $y$ gives $s\in E_m$. Then
apply (a).

(c) Let $h\neq0$ be algebraic over $E_m$, with minimal polynomial of degree
$e$ and constant term $r_0\neq0$. Then $\tau r_0=A^e\,r_0$. By (a), $r_0$
and $1/r_0$ are polynomials in $x_1,\dots,x_m$, so $r_0\in\Lambda^\times$.
Then $\tau(h^e/r_0)=h^e/r_0$, so $h^e/r_0\in\C$ by Lemma~\ref{p7:lem:C},
and $h^e\in\Lambda$. Conversely, if $h^e\in\Lambda$, then $y=s+h$ is
algebraic over $E_m$. If $\Lambda$ is a base and $h$ is algebraic over
$\Lambda$, then $h\in\Lambda$ by Proposition~\ref{p7:prop:2.1}, applied to
the fiber $A\,Y$.
\end{proof}

Without a nonresonance condition, $h\neq0$ in (c) can be transcendental.
Examples are $\Lambda=\mathcal Z$, $m=0$, $\tau=\sigma$, $A=(1-z)^{-1}$,
$B=0$, $s=0$ and $y=h=\prod_k(1-z^{d^k})$ (Example~\ref{p7:ex:2.12}(2)), and
the inverse Böttcher functions of Theorem~\ref{p7:thm:4.10}(b).

\begin{proposition}[decoupled affine fibers]\label{p7:prop:3.7}
Let $\Lambda$ be a $\tau$-field and $L_1,\dots,L_m\in\mathfrak P$ with $\tau
L_k=\mu_kL_k+c_k$, $\mu_k\in\C^\times$ and $c_k\in\Lambda$. They are
algebraically dependent over $\Lambda$ if and only if there are
$\mu\in\C^\times$, a nonzero $(\gamma_k)\in\C^m$ with $\gamma_k=0$ for
$\mu_k\neq\mu$, and $h\in\Lambda$, with $\sum\gamma_kc_k=\tau h-\mu h$. Then
$\sum\gamma_kL_k-h\in\C$, and it is $0$ if $\mu\neq1$.
\end{proposition}

\begin{proof}
\emph{``If''.} The element $w=\sum\gamma_kL_k-h$ satisfies $\tau w=\mu w$.
Apply Lemma~\ref{p7:lem:C}.

\emph{``Only if''.} Take $m$ minimal. Then $L_1,\dots,L_{m-1}$ are
independent and, as in Proposition~\ref{p7:prop:3.6}, there is $s\in
E=\Lambda(L_1,\dots,L_{m-1})$ with $\tau s=\mu_ms+c_m$. On
$\Lambda[L_1,\dots,L_{m-1}]$ the map $\tau$ preserves the total degree, and
$\partial_k\circ\tau=\mu_k\cdot\tau\circ\partial_k$ with
$\partial_k=\partial/\partial L_k$.

\emph{Claim: if $D\in\Lambda[L_\bullet]$ is nonzero and $\tau D=u\,D$ with
$u\in\C^\times$, then $D\in\C$.} Let $q=\deg D$. The $q$-th derivatives of
$D$ lie in $\Lambda$ and satisfy $\tau x=u'x$ with $u'\in\C^\times$. So they
are constants (Lemma~\ref{p7:lem:C}). Suppose that $q\ge1$. For a suitable
$(q-1)$-th derivative one gets $\ell=\sum\gamma_kL_k+h$ with constants
$\gamma_k$ not all zero and $h\in\Lambda$. The identity $\tau\ell=u'\ell$
gives $\gamma_k(\mu_k-u')=0$ and $\sum\gamma_kc_k=u'h-\tau h$. By ``if'' this
is a relation among $L_1,\dots,L_{m-1}$, which is excluded. So $q=0$, and
$\tau D=uD$ gives $D\in\C$.

Now write $s=P/Q$ in lowest terms, with one coefficient of a monomial of top
degree of $Q$ equal to $1$. Then $\tau Q=uQ$ with $u\in\C^\times$, a product
of the $\mu_k$. So $Q\in\C$. If the polynomial $s$ has degree $q\ge2$, its
$(q-1)$-th derivatives satisfy homogeneous equations $\tau\ell=u'\ell$, and
the same argument gives a contradiction. So $s=\sum_{k<m}\gamma_kL_k+h$, and
$\tau s=\mu_ms+c_m$ reads $\gamma_k(\mu_k-\mu_m)=0$ and
$c_m-\sum\gamma_kc_k=\tau h-\mu_mh$.
\end{proof}

For a block of fibers that is not triangular the criterion takes a geometric
form.

\begin{theorem}[block transports]\label{p7:thm:3.8}
Let $\Lambda$ be a base, $\Psi=(\Psi_1,\dots,\Psi_m)\in\Lambda(Y_1,\dots,
Y_m)^m$, and $w\in\mathfrak P^m$ with $\Psi$ defined at $w$ and $\tau
w=\Psi(w)$. Let $V\subset\mathbb A^m$ be the Zariski closure of $w$ over
$\Lambda$. Then $V$ is geometrically irreducible, and $\Psi(V)$ is dense in
$V^\tau$, the variety with $\tau$ applied to its equations. So
$w_1,\dots,w_m$ are algebraically dependent over $\Lambda$ if and only if $w$
lies on a proper geometrically irreducible subvariety $V\subset\mathbb A^m$
defined over $\Lambda$ with $\Psi(V)$ dense in $V^\tau$. For $m=2$ and a
polynomial automorphism $\Psi$, this holds if and only if $w\in\Lambda^2$, or
there is an absolutely irreducible $P\in\Lambda[Y_1,Y_2]$ with $P(w)=0$ and
$P^\tau\circ\Psi=\gamma P$ for some $\gamma\in\Lambda^\times$.
\end{theorem}

\begin{proof}
Let $\Lambda_1$ be the algebraic closure of $\Lambda$ in $\Lambda(w)$. It is
finite over $\Lambda$. Moreover $\tau\Lambda_1\subset\Lambda(\tau
w)\subset\Lambda(w)$ is algebraic over $\Lambda$. So $\tau\Lambda_1\subset
\Lambda_1$, and $\Lambda_1=\Lambda$. A variety whose function field
$\Lambda(w)$ contains no algebraic extension of $\Lambda$ is geometrically
irreducible, in characteristic $0$. The point $\tau w$ is a generic point of
$V^\tau$ over $\tau\Lambda=\Lambda$, and it lies in $\Psi(V)$. For $m=2$, $V$
is a point, a curve or $\mathbb A^2$. For a curve with equation $P$, the
polynomial $P^\tau\circ\Psi$ is irreducible, because $\Psi$ is an
automorphism, and it vanishes on $V$.
\end{proof}

\begin{remark}[implicit correspondences]\label{p7:rem:3.9}
If $\tau w$ is only algebraic over $\Lambda(w)$, the closure $V$ of $w$ over
$\bar\Lambda$ is irreducible and carries the correspondence. But $V$ need not
be defined over $\Lambda$, and the algebraic closure of $\Lambda$ in
$\Lambda(w,\tau w,\tau^2w,\dots)$ can be an infinite extension. Two examples
over $\Lambda=\mathcal Z$ show this. The function $f=\sqrt{1-z}$ satisfies
the correspondence $f(z^d)^2=1-z^d$, with Jacobian $2f(z^d)\neq0$. It is
algebraic over $\mathcal Z$ and not in $\mathcal Z$, so even
Proposition~\ref{p7:prop:2.1} fails. For $(\tau w)^2=(1-z)\,w^2$ the field
$\Lambda(w,\tau w,\dots)$ contains $\sqrt{1-z^{d^{\mp k}}}$ for all $k$. So
for such correspondences the criterion is ``$w$ lies on a proper subvariety
over $\bar\Lambda$ carried into its $\tau$-transform by the
correspondence''. This is a restatement. The content of
Theorem~\ref{p7:thm:3.8} is the descent to $\Lambda$ and to one variety, and
it needs one direction of the correspondence to be rational.
\end{remark}
\section{Jets}\label{p7:sec:7.4}

The families of Theorems~\ref{thm:laws} and~\ref{thm:families} contain
derivatives of one function in $z$ and in a parameter. This section proves
Theorem~\ref{thm:jets}. The jets of a solution satisfy a triangular system of
affine equations over the fiber, with the derivative $\psi'$ as the
multiplier. Independence fails only if a polynomial in lower jets solves one
of these equations. An induction on the index set reduces every such
solution to an invariant affine connection or to a first-order solution.

\begin{definition}[jets]\label{p7:def:4.1}\label{p7:sec:4.1}
For a finite down-closed set $I\subset\N^2$ with $0=(0,0)\in I$, put
$\mathcal J_I=\C[\varepsilon,c]/(\varepsilon^ac^i:(a,i)\notin I)$. A jet with
coefficients in a $\Q$-algebra $R$ is
$g=\sum_{j\in I}g_j\,\varepsilon^{a_j}c^{i_j}/(a_j!\,i_j!)$, and $[g]_j=g_j$.
Products are given by $[gh]_j=\sum_{k+l=j}C(j;k,l)\,g_kh_l$ with
$C(j;k,l)=\binom{a_j}{a_k}\binom{i_j}{i_k}$. Let $\Theta$ be the automorphism
$\varepsilon\mapsto\kappa\varepsilon$ of $\mathcal J_I$, so that
$[\Theta g]_j=\kappa^{a_j}g_j=:\lambda_jg_j$, where $\kappa=d$ for
$\tau=\sigma^{-1}$ and $\kappa=1/d$ for $\tau=\sigma$. The basic indices are
$l=(1,0)$ and $l=(0,1)$.

Let $\Lambda\subset\mathfrak P$ be inversive and $\psi\in\Lambda(Y)$. A
\emph{jet lift} of $\psi$ is a compatible family
$\psi^\natural\in(\mathcal J_I\otimes\Lambda)(Y)$ with
$[\psi^\natural]_0=\psi$. For basic $l$ put $\psi_l:=[\psi^\natural]_l\in
\Lambda(Y)$, the coefficientwise first-order jet. A \emph{jet solution} is a
compatible family $F=\sum X_j\,\varepsilon^ac^i/(a!\,i!)\in\mathcal
J_I\otimes\mathfrak P$ with
\begin{equation}\label{p7:eq:4.1}
\tau F=\Theta\bigl(\psi^\natural(F)\bigr),\quad\text{that is,}\quad \tau
X_j=\lambda_j\cdot[\psi^\natural(F)]_j,\qquad X_0=f.
\end{equation}
\end{definition}

Let $f_c(z)$ be a family with $\tau f_c=\psi_c(f_c)$. Let $F$ be the jet of
$f_c(ze^\varepsilon)$ and $\psi^\natural$ the jet of $\psi_c$ at
$ze^\varepsilon$. They form a jet solution with
$X_{(a,i)}=\delta^a\partial_c^if_c|_{c=0}$. Indeed, the jet of $\tau h$ is
$\Theta^{-1}$ applied to $\tau$ of the jet of $h$:
$(\sigma^{-1}h)(ze^\varepsilon)=h(z^{1/d}e^{\varepsilon/d})$ and
$(\sigma h)(ze^\varepsilon)=h(z^de^{d\varepsilon})$. By Taylor's formula in
the nilpotent variables,
\begin{equation}\label{p7:eq:4.2}
[\psi^\natural(F)]_j=\psi'(X_0)\,X_j+A_j,\qquad A_j\in\Lambda(X_0)[X_k:0<k<j],
\end{equation}
with $A_l=\psi_l(X_0)$ for basic $l$, and
\begin{equation}\label{p7:eq:4.3}
\frac{\partial[\psi^\natural(F)]_j}{\partial X_i}=C(j;i,j-i)\cdot
[(\psi^\natural)'(F)]_{j-i}\quad(i\le j),\qquad
[(\psi^\natural)'(F)]_l=\psi''(X_0)\,X_l+\psi_l'(X_0).
\end{equation}

\begin{lemma}[tensors from connections]\label{p7:lem:4.2}
Let $r\in\Lambda(Y)^\times$, $\lambda\in\C^\times$ and $n\neq0$ with
$r^\tau\circ\psi=\lambda\,(\psi')^n\,r$. Then $\rho=r'/(n\,r)$ satisfies
$(\rho^\tau\circ\psi)\cdot\psi'=\rho+\psi''/\psi'$. So (Conn) implies the
following.
\begin{itemize}
\item[(R$_0$)] If $r\in\Lambda(Y)^\times$ and $r^\tau\circ\psi=
\lambda(\psi')^nr$ with $\lambda\in\C^\times$ and $n\in\Z$, then $n=0$.
\end{itemize}
\end{lemma}

\begin{proof}
Take the logarithmic derivative in $Y$ of both sides.
\end{proof}

\subsection{The general fiber}\label{sec:jetsgeneral}

We now prove Theorem~\ref{thm:jets}(a). The proof below uses, for an index
set $I$, only the basic directions $l\le j$ with $j-l\in I$. This is why
(FO$_{(0,1)}$) is not needed for $I\subset\N\times\{0\}$, and
(FO$_{(1,0)}$) is not needed for $I\subset\{0\}\times\N$.

\begin{proof}[Proof of Theorem~\ref{thm:jets}\textup{(a)}]
It suffices to treat finite down-closed sets $I$. For such $I$ put
$E_I=\Lambda(X_j:j\in I)$. It is a $\tau$-field by \eqref{p7:eq:4.1}
and~\eqref{p7:eq:4.2}. Consider the following statements.
\begin{itemize}
\item[(Ind$_I$)] The $X_j$, $j\in I$, are algebraically independent over
$\Lambda$.
\item[(R$_I$)] If $r\in E_I^\times$, $\lambda\in\C^\times$, $n\in\Z$ and
$\tau r=\lambda\,\psi'(f)^n\,r$, then $n=0$, $\lambda=1$ and $r\in\C$.
\item[(S$_{I,j}$)] For $j\notin I$ with $I\cup\{j\}$ down-closed: there is no
$s\in E_I$ with $\tau s=\lambda_j(\psi'(f)\,s+A_j)$.
\item[(G$_{I,l}$)] For basic $l\in I$: there is no $g\in E_I$ with $\tau
g=\lambda_l\,(g+\kappa_0X_l+\eta_l)$, where $\kappa_0=\psi''(f)/\psi'(f)$
and $\eta_l=\psi_l'(f)/\psi'(f)$.
\end{itemize}
The proof is by induction on $|I|$. When (Ind$_I$) is known, $E_I$ is a
rational function field in the $X_j$.

\emph{From S to Ind.} Let (Ind$_{I_0}$) and (S$_{I_0,i}$) hold and
$I=I_0\cup\{i\}$. Then $X_i$ is transcendental over $E_{I_0}$, by the minimal
polynomial argument in the proof of Proposition~\ref{p7:prop:3.6} with
$A_m=\lambda_i\psi'(f)$ and $B_m=\lambda_iA_i\in E_{I_0}$.

\emph{Denominators (D).} Let $i\neq0$ be maximal in $I$, $I_0=I\setminus\{i\}$,
and assume (S$_{I_0,i}$). If $s\in E_I$ satisfies $\tau s=B\,s+A$ with
$B\in E_{I_0}^\times$ and $A\in E_{I_0}[X_i]$, then $s\in E_{I_0}[X_i]$. For
$s=\sum_{k\le p}s_kX_i^k$, $\tau s$ has degree $p$ in $X_i$ with leading
coefficient $\tau(s_p)(\lambda_i\psi')^p$. The proof is that of
Proposition~\ref{p7:prop:3.6}, since $\tau X_i=\lambda_i\psi'X_i+\lambda_iA_i$
with $A_i\in E_{I_0}$.

\emph{Leading terms (L).} In the situation of (D), suppose moreover that
$\tau r=\lambda\psi'^n\,r$ for $r=\sum_{k\le p}r_kX_i^k$ with $p\ge1$,
$r_p\neq0$ and $\tau r_p\cdot(\lambda_i\psi')^p=\lambda\psi'^n\,r_p$. Then
$u=-r_{p-1}/(p\,r_p)$ satisfies $\tau u=\lambda_i(\psi'u+A_i)$, against
(S$_{I_0,i}$). To see this, compare the coefficients of $X_i^{p-1}$ and
divide.

\emph{The case $|I|=1$.} (Ind) is a hypothesis. For (R): $n=0$ by (R$_0$)
(Lemma~\ref{p7:lem:4.2}, with $r\in\Lambda(f)=\Lambda(Y)$). Then $\tau
r=\lambda r$, and Lemma~\ref{p7:lem:C} applies. The statement
(S$_{\{0\},l}$) for basic $l$ is (FO$_l$). The statement (G) is empty.

\emph{The case $|I|\ge2$,} with all statements known for smaller sets.

(Ind$_I$): take $i$ maximal and $I_0=I\setminus\{i\}$, and apply ``From S to
Ind''.

(R$_I$): by (D) with $A=0$, $r$ is a polynomial in $X_i$ of degree $p$. Then
$\tau r_p=\lambda\lambda_i^{-p}\psi'^{n-p}r_p$, so $n=p$ and $r_p\in\C^\times$
by (R$_{I_0}$). If $p\ge1$, (L) gives a contradiction. So $p=0$, $r\in
E_{I_0}$, and (R$_{I_0}$) applies.

(G$_{I,l}$): \emph{Let $I=\{0,l\}$.} By (D), $g$ is a polynomial in $X_l$ of
degree $p$. If $p\ge2$, the identity $\tau g_p(\lambda_l\psi')^p=\lambda_lg_p$
contradicts (R$_{\{0\}}$). So $g=g_1X_l+g_0$, and the coefficients of $X_l$
give $\tau(g_1)\cdot\psi'=g_1+\kappa_0$ with $g_1\in\Lambda(f)$. This is
excluded by (Conn). \emph{Let $I\neq\{0,l\}$.} Take a maximal $i\neq l$. The
inhomogeneous term lies in $E_{I_0}$. If $\deg_{X_i}g=p\ge1$, the identity
$\tau g_p(\lambda_i\psi')^p=\lambda_lg_p$ contradicts (R$_{I_0}$). So $g\in
E_{I_0}$, against (G$_{I_0,l}$).

(S$_{I,j}$): let $s\in E_I$ with $\tau s=\lambda_j(\psi's+A_j)$.

\emph{Case 1: a maximal element $i$ of $I$ is not $<j$.} Then $A_j\in
E_{I_0}$, since it involves only $X_k$ with $k<j$. By (D), $s$ is a
polynomial in $X_i$ of degree $p$. If $p\ge1$, then $\tau
s_p=(\lambda_j/\lambda_i^p)\psi'^{1-p}s_p$, so $p=1$, $s_1\in\C^\times$ and
$\lambda_j=\lambda_i$ by (R$_{I_0}$). Then $a_i=a_j$, so $i$ and $j$ are
comparable. But $i<j$ is excluded, and $j<i$ would give $j\in I$. So $p=0$,
$s\in E_{I_0}$, against (S$_{I_0,j}$).

\emph{Case 2: $I=\{k:k<j\}$ with $|j|\ge2$.} Choose a basic $l\le j$ such
that $i=j-l$ is maximal in $I$, and put $I_0=I\setminus\{i\}$.

(2a) Let $i\neq l$. By \eqref{p7:eq:4.3}, $A_j$ has degree one in $X_i$, with
coefficient $c_l\,\psi'(f)\,(\kappa_0X_l+\eta_l)$, where $c_l=C(j;i,l)$. By
(D), $s$ is a polynomial in $X_i$. Degree $p\ge2$ is excluded by
(R$_{I_0}$). The coefficients of $X_i$ give $\tau(s_1)\lambda_i\psi'=
\lambda_j\psi's_1+\lambda_jc_l\psi'(\kappa_0X_l+\eta_l)$. So $g=s_1/c_l\in
E_{I_0}$ contradicts (G$_{I_0,l}$), because $\lambda_j/\lambda_i=\lambda_l$.

(2b) Let $i=l$, so that $j=2l$ and $I=\{0,l\}$. By \eqref{p7:eq:4.3}, with
$C(2l;l,l)=2$, $A_j$ has degree $2$ in $X_l$ with leading coefficient
$\psi'\kappa_0$. By (D) and (R$_{\{0\}}$), $s$ has degree at most $2$. The
coefficients of $X_l^2$ give $\tau(s_2)(\lambda_l\psi')^2=\lambda_{2l}\psi'
s_2+\lambda_{2l}\psi'\kappa_0$, that is, $\tau(s_2)\psi'=s_2+\kappa_0$ with
$s_2\in\Lambda(f)$. This is excluded by (Conn).
\end{proof}

\subsection{The class \texorpdfstring{$\mathcal C$}{C} and special fibers}\label{sec:jetsC}

The proof uses of the fiber only \eqref{p7:eq:4.2}, \eqref{p7:eq:4.3},
(Conn) and (FO$_l$). So it holds for every rational $\psi$. For the class
$\mathcal C$ the conditions (Conn) and (FO$_l$) can be decided.

\begin{proposition}[(Conn) and (FO) in the class $\mathcal C$]\label{p7:prop:4.4}
Let $\Lambda\supset\mathcal Z$ be inversive, $K=\bar\Lambda$, and
$f\in\mathfrak P$ transcendental over $\Lambda$ with $\tau f=\psi(f)$.
\begin{enumerate}
\item[(a)] If $\psi=a+bY^t$ with $t\ge2$ and $a\neq0$, then (Conn) holds.
\item[(b)] If $\psi$ is Möbius without finite $\nu$-invariant set in
$\PP^1(K)$, then (Conn) holds.
\item[(c)] Let $\psi=a+bY^t$ with $t\ge2$ and $a\neq0$, with jet lift
$\psi^\natural=\mathbf a+\mathbf bY^t$, and put $a_l=[\mathbf a]_l$,
$b_l=[\mathbf b]_l$. Every $s\in\Lambda(Y)$ with
$s^\tau\circ\psi=\lambda_l(\psi's+a_l+b_lY^t)$ is $s=\ell\,Y$ with
$\ell\in\Lambda$, $\tau(\ell)\,a=\lambda_la_l$ and
$\tau(\ell)\,b=\lambda_l(t\,b\,\ell+b_l)$. So (FO$_l$) fails if and only if
$\ell:=(a_l/a-b_l/b)/t$ satisfies $\tau(\ell)\,a=\lambda_l\,a_l$.
\item[(d)] Let $\psi$ be Möbius as in (b), with a jet lift
$\psi^\natural\in\PGL_2(\mathcal J_I\otimes\Lambda)$. Then $\psi_l=\xi\circ\psi$
for a quadratic vector field $\xi$, and $(\psi_l/\psi')\partial_Y$ is regular
on $\PP^1$. Every $s$ as in (FO$_l$) is a polynomial of degree at most $2$
in $Y$.
\end{enumerate}
\end{proposition}

\begin{proof}
Orders are taken at points of $\PP^1(K)$, and
$\ord_p(r^\tau\circ\psi)=e(p)\cdot\ord_{\nu(p)}(r)$.

(a) Let $r^\tau(\psi)\cdot\psi'=r+(t-1)/Y$, and let $\Pi$ be the set of
finite poles of $r$. For finite $p\neq0$, $\psi'(p)\neq0$, so $p\in\Pi$ if
and only if $\nu(p)\in\Pi$. At $p=0$ the left side has order
$t\,\ord_{c_1}(r)+t-1$. For $q\in\Pi$ with $q\neq c_1$, the $t$ points of
$\nu^{-1}(q)$ are finite, nonzero and lie in $\Pi':=\Pi\setminus\{0\}$. So
$|\Pi'|\ge t\cdot|\Pi\setminus\{c_1\}|$. Suppose that $c_1\notin\Pi$. Then
$|\Pi'|\ge t|\Pi|$, so $\Pi=\emptyset$. Then the left side is regular at $0$
and the right side has the pole $(t-1)/Y$, a contradiction. Suppose that
$c_1\in\Pi$ and $0\in\Pi$. Then $|\Pi'|\ge t|\Pi'|$, so $\Pi=\{0\}=\{c_1\}$
and $a=0$, a contradiction. Suppose that $c_1\in\Pi$ and $0\notin\Pi$. Then
$|\Pi|\ge t(|\Pi|-1)$. If $|\Pi|=1$, then $\Pi=\{c_1\}$ with $c_1\neq0$, so
$\nu(c_1)\in\Pi$, $\nu(c_1)=\nu(0)$, and $c_1=0$, a contradiction. If
$|\Pi|=2$, then $t=2$ and $\Pi=\{c_1,c'\}=\nu^{-1}(c')$. This is the
Chebyshev case, excluded by Lemma~\ref{p7:lem:1.7}(a) because
$f\notin\Lambda$.

(b) Let $\omega=r\,dY$, so that $\psi^*(\omega^\tau)=\omega+d\log\psi'$. For
$p\in\PP^1(K)$ put $\varrho(p)=\Res_p\omega+2\cdot[p=\infty]$. Residues are
invariant under the automorphism $\psi$. The form $d\log\psi'$ has residue
$-2$ at $p_\infty=\psi^{-1}(\infty)$ and $+2$ at $\infty$, if
$p_\infty\neq\infty$. If $\psi$ is affine, $\infty$ is invariant, and this is
excluded. So $\tau(\varrho(\nu(p)))=\varrho(p)$ for all $p$: check the cases
$p\notin\{p_\infty,\infty\}$, $p=p_\infty$ and $p=\infty$. Moreover
$\sum_p\varrho(p)=2$. So the support of $\varrho$ is a finite nonempty
$\nu$-invariant set, a contradiction.

(c) Let $\Pi$ be the set of finite poles of $s$. For finite $p\neq0$,
$p\in\Pi$ if and only if $\nu(p)\in\Pi$. At $p=0$: if $c_1\in\Pi$ with pole
order $k_1$, the left side has a pole of order $t\,k_1$ at $0$, so $\psi's$
has one, and $0\in\Pi$. As in (a): if $c_1\notin\Pi$, then $\Pi=\emptyset$.
If $c_1\in\Pi$, then $0\in\Pi$, $|\Pi'|\ge t|\Pi'|$, $\Pi=\{0\}=\{c_1\}$ and
$a=0$, which is excluded. So $s$ is a polynomial, of degree $D$. Compare
degrees in $Y$: $t\,D$ on the left, at most $\max(t-1+D,t)$ on the right. So
$D\ge2$ is impossible. Let $s=s_0+s_1Y$. The coefficient of $Y^{t-1}$ gives
$s_0=0$, since $t\ge2$. The coefficients of $1$ and $Y^t$ give the two
equations. Eliminating $\tau(\ell)$ gives $t\,\ell=a_l/a-b_l/b$.

(d) Put $\theta=s\,\partial_Y$. The equation reads
$\psi^*(\theta^\tau)=\lambda_l(\theta+(\psi_l/\psi')\partial_Y)$. Here
$(\psi_l/\psi')\partial_Y$ is a regular vector field on $\PP^1$: it is the
pull-back of the infinitesimal Möbius map $\mathbf M_l\mathbf M^{-1}$. So the
set of poles of $\theta$ on $\PP^1$ is $\nu$-invariant, hence empty. So $s$
is a polynomial of degree at most $2$.
\end{proof}

\begin{proposition}[converse]\label{p7:prop:4.5}
In the situation of Theorem~\ref{thm:jets}(a) assume (Conn), and let
$s\in\Lambda(Y)$ solve the equation of (FO$_l$). Then $y:=X_l-s(f)$
satisfies $\tau y=\lambda_l\psi'(f)\,y$, and $y$ is $0$ or transcendental
over $\Lambda(f)$. If $\lambda_l\cdot\lc(\psi'(f))\neq1$, then $y=0$, that
is, $X_l=s(f)$. For a unicritical fiber with the Taylor jet lift ($a_l=\delta
a$, $b_l=\delta b$), $\tau=\sigma^{-1}$ and $l=(1,0)$, one has $y=0$ without
any condition: $\delta f=\ell\,f$.
\end{proposition}

\begin{proof}
The equation for $y$ follows by subtraction. Suppose that $y\neq0$ is
algebraic over $\Lambda(f)$, with minimal polynomial $R=Y^e+\dots+r_0$. Then
$R^\tau(\lambda_l\psi'Y)=(\lambda_l\psi')^eR$, and $\tau r_0=(\lambda_l
\psi')^er_0$, against (R$_0$). The second statement is Lemma~\ref{p7:lem:Hlc}.
For the last statement, Proposition~\ref{p7:prop:4.4}(c) gives
$\tau(\ell)=d\,a_l/a$ with $a_l=\delta a$. This element has no terms of
negative exponent and a rational constant term. So the same holds for
$\ell$, and $h:=z^{\ell_0}\exp(\sum_{q>0}\ell_qz^q/q)\in\mathfrak P$ satisfies
$\delta h=\ell h$. For $g=f/h$ one has $\tau g=a'+b'g^t$ with $a'=a/\tau h$
and $b'=b\,h^t/\tau h$. Moreover $\delta a'/a'=\delta a/a-\tau(\ell)/d=0$ and
$\delta b'/b'=\delta b/b+t\ell-\tau(\ell)/d=0$. So $a',b'\in\C$, $g\in\C$ by
Lemma~\ref{p7:lem:1.7}(b), and $\delta f=\ell f$.
\end{proof}

\needspace{8\baselineskip}
\begin{proposition}[special fibers]\label{p7:prop:4.6}
Let $\Lambda\supset\mathcal Z$ be inversive and $f\in\mathfrak P$
transcendental over $\Lambda$.
\begin{enumerate}
\item[(a)] Affine fiber $\psi=AY+B$, with jet lift $\mathbf AY+\mathbf
B$. Then (Conn) fails, with $r=0$. The jets satisfy
\[
\tau X_j=\lambda_j\Bigl(A\,X_j+\sum_{0<k\le j}C(j;k,j-k)\,A_kX_{j-k}+B_j
\Bigr).
\]
With any linear order extending the componentwise order they form an affine
tower over $\Lambda$, and Proposition~\ref{p7:prop:3.6} applies. They are
independent if no (S$_j$) has a polynomial solution. A polynomial solution
$s$ of (S$_j$) gives $X_j=s+y$ with $\tau y=\lambda_jA\,y$, and $y=0$ if
$\lambda_j\cdot\lc(A)\neq1$.
\item[(b)] Multiplicative or power fiber $\tau f=b\,f^t$ ($t\ge1$),
with jet lift $\mathbf bY^t$. Then (Conn) fails, with $r=1/Y$. Let
$\mathbf L=\log(F/f)$, a jet without constant term, and $L_j=[\mathbf L]_j$.
Then $\Lambda(X_j:j\in I)=\Lambda(f,L_j:j\in I\setminus\{0\})$, and
\[
\tau L_j=\lambda_j\bigl(t\,L_j+[\log(\mathbf b/b)]_j\bigr).
\]
These are decoupled affine fibers over $\Lambda$. The function $f$ is
transcendental over $\Lambda(L_j:j\neq0)$. So the jets $X_j$ ($j\in I$) are
independent over $\Lambda$ if and only if the $L_j$ ($j\in I\setminus\{0\}$)
are. This is decided by Proposition~\ref{p7:prop:3.7}: a relation exists if
and only if for some $a\ge0$ a nontrivial $\C$-combination $\sum_i\gamma_i
\lambda_{(a,i)}[\log(\mathbf b/b)]_{(a,i)}$ equals $\tau h-t\kappa^ah$ with
$h\in\Lambda$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) This is \eqref{p7:eq:4.1} with $\psi^\natural$ linear.

(b) Write $F=f\exp(\mathbf L)$. Then $\tau F=\Theta(\mathbf b)\,\Theta(F)^t=
\Theta(\mathbf b)\,f^t\exp(t\Theta\mathbf L)$ and $\tau f=bf^t$. Take
logarithms. The $X_j$ are polynomials in $f$ and the $L_k$ with
$X_j=f\cdot(L_j+\cdots)$, and conversely. Let $M=\Lambda(L_j)$. It is an
inversive $\tau$-field on which $\tau$ acts by an affine substitution over
$\tau|_\Lambda$. Suppose that $f$ is algebraic over $M$ of degree $e$. Then
$\tau M(f)=M(f^t)$ has degree $e$ over $M$. So $M(f^t)=M(f)$, and $\tau$
commutes with the norm: $n:=\Norm_{M(f)/M}(f)$ satisfies $\tau n=b^en^t$.
Replace the $L_j$ by a maximal independent subfamily. The others are of the
form $\sum\gamma_kL_k+h$ by Proposition~\ref{p7:prop:3.7}, so $M$ is
unchanged. Then $M$ is a rational function field, and $\tau$ is a bijective
semilinear affine substitution of $\Lambda[L_\bullet]$. So $\tau$ permutes
the prime divisors $\pi$. Write $n=P/Q$ in lowest terms, each with one
top-degree coefficient equal to $1$. Let $t\ge2$. Then
$v_\pi(n)=v_{\tau\pi}(\tau n)=t\,v_{\tau\pi}(n)$, and $\tau$ permutes the
finite support of the divisor of $n$. Going round a cycle gives
$v_\pi(n)=t^kv_\pi(n)=0$, so $n\in\Lambda^\times$. Let $t=1$. Then $\tau
P=uP$ and $\tau Q=u'Q$ with $u,u'\in\C^\times$ (the top-degree
coefficients), so $P,Q\in\C$ by the claim in the proof of
Proposition~\ref{p7:prop:3.7}, and $n\in\Lambda^\times$. Now $g=f^e/n\in
\mathfrak P$ satisfies $\tau g=g^t$. Writing $g=\gamma z^q(1+u)$ and
comparing orders gives $u=0$. So $g\in\mathcal Z\subset\Lambda$ and
$f^e\in\Lambda$: $f$ is algebraic over $\Lambda$, a contradiction.
\end{proof}

In case (b) the invariant connection itself produces no algebraic relation
between $f$ and its first derivative: $X_l=L_l\,f$, with $L_l$ a new affine
fiber over $\Lambda$. What changes is the structure. The jets are an affine
tower over $\Lambda$ times $f$, and relations can occur at any order,
governed by a linear condition.

\subsection{Resonance in the $\delta$-direction}\label{p7:sec:7.4a}

Proposition~\ref{p7:prop:4.5} turns a first-order solution $s$ into the
relation $X_l=s(f)$ only under nonresonance. In the $\delta$-direction the
resonant case occurs for natural functions, the inverse Böttcher functions
among them. This subsection shows that resonance still leaves $f$, $\delta
f$, $\delta^2f$ independent. The idea is to remove $s$ by a change of
derivation, and to write the higher $\delta$-jets as a formal tower over the
field $\Lambda(f)$. In this tower the second-order quantity is a projective
connection, and all jets are independent unless the fiber carries an
invariant projective structure.

\emph{Setting.} Let $\Lambda\subset\mathfrak P$ be an inversive $\tau$-field
containing $\mathcal Z$ with \emph{$\delta\Lambda\subset\Lambda$}. Let
$\psi\in\Lambda(Y)$ with $\deg\psi\ge1$, and let $f\in\mathfrak P$ be
transcendental over $\Lambda$ with $\tau f=\psi(f)$. On $\mathfrak P$ one has
$\tau\delta=\kappa\cdot\delta\tau$, with $\kappa=d$ for $\tau=\sigma^{-1}$
and $\kappa=1/d$ for $\tau=\sigma$. Let $\delta\psi\in\Lambda(Y)$ be $\psi$
with $\delta$ applied to the coefficients. Then $\tau(\delta f)=\kappa\cdot
(\psi'(f)\,\delta f+(\delta\psi)(f))$. So the $\delta^kf$ form the jet
solution $X_{(k,0)}=\delta^kf$ of Definition~\ref{p7:def:4.1} for the Taylor
jet lift, with $\psi_l=\delta\psi$ and $\lambda_l=\kappa$ for $l=(1,0)$. Let
$F=\Lambda(f)\cong\Lambda(Y)$. On it $\tau$ is $\tilde\tau\colon r\mapsto
r^\tau\circ\psi$. Put $\kappa_0=\psi''/\psi'$ and $S_\psi=\kappa_0'-
\kappa_0^2/2$, the Schwarzian derivative of $\psi$. Consider the equations
\[
(\mathrm{FO}_\delta)\quad s\in\Lambda(Y),\ \ s^\tau\circ\psi=\kappa\cdot
(\psi'\,s+\delta\psi);\qquad
(\mathrm{Proj})\quad q\in\Lambda(Y),\ \ (q^\tau\circ\psi)\cdot\psi'^2=
q+S_\psi.
\]
(FO$_\delta$) is the equation of (FO$_{(1,0)}$) for the Taylor lift. A
solution $q$ of (Proj) is a \emph{$\tau$-invariant projective structure} on
the fiber.

We now prove Theorem~\ref{thm:jets}(b). Assume (Conn), let $s$ solve
(FO$_\delta$), and put $y=\delta f-s(f)$.

\begin{proof}[Proof of Theorem~\ref{thm:jets}\textup{(b)}]
\emph{Uniqueness of $s$.} A difference $h$ of two solutions satisfies
$h^\tau\circ\psi=\kappa\psi'h$. So $h=0$ by (R$_0$)
(Lemma~\ref{p7:lem:4.2}). Part (i) is Proposition~\ref{p7:prop:4.5} and
Lemma~\ref{p7:lem:Hlc}. If $y=0$, then $\delta$ maps $\Lambda(f)$ into itself.

\emph{Step 1: the derivation $\tilde D$.} Let $\tilde D:=\delta+s\,\partial_Y$
on $\Lambda(Y)$, with $\delta$ acting on the coefficients. The maps
$r\mapsto\tilde\tau(\tilde Dr)$ and $r\mapsto\kappa\,\tilde D(\tilde\tau r)$
are both $\tilde\tau$-derivations of $\Lambda(Y)$, that is, additive maps
$\Delta$ with $\Delta(ab)=\tilde\tau(a)\Delta(b)+\Delta(a)\tilde\tau(b)$.
They agree on $\Lambda$, because $\tau\delta=\kappa\delta\tau$. They agree on
$Y$ by (FO$_\delta$): $\tilde\tau(s)=\kappa(\delta\psi+s\psi')=\kappa\tilde
D(\psi)$. So $\tilde\tau\tilde D=\kappa\tilde D\tilde\tau$. Differentiating
(FO$_\delta$) in $Y$ gives
\[
\tilde\tau(s')=\kappa\cdot(s'+\beta),\qquad \beta:=\kappa_0\,s+\delta\psi'/
\psi',\qquad\text{and}\qquad \tilde D(\psi')=\psi'\cdot\beta.
\]

\emph{Step 2: the formal tower.} Let $\mathcal R=\Lambda(Y)[Y_0,Y_0^{-1},Y_1,
Y_2,\dots]$. It carries four operators. The derivation $\partial$ is $0$
on $\Lambda$, with $\partial Y=1$ and $\partial Y_k=Y_{k+1}$. The derivation
$\hat D$ equals $\tilde D$ on $\Lambda(Y)$, with $\hat DY_0=s'Y_0$ and $\hat
DY_{k+1}=\partial\hat DY_k-s'Y_{k+1}$. The endomorphism $\hat\tau$ equals
$\tilde\tau$ on $\Lambda(Y)$, with $\hat\tau Y_0=\kappa\psi'Y_0$ and
$\hat\tau Y_{k+1}=\psi'^{-1}\cdot\partial(\hat\tau Y_k)$. Finally
$\hat\delta:=Y_0\partial+\hat D$. On $\mathcal R$ the following
identities hold:
\[
\text{(i) } [\hat D,\partial]=-s'\cdot\partial;\qquad \text{(ii) }
\hat\tau\partial=\psi'^{-1}\cdot\partial\hat\tau;\qquad \text{(iii) }
\hat\tau\hat D=\kappa\cdot\hat D\hat\tau.
\]
In each, both sides are derivations, respectively $\hat\tau$-derivations. So
it suffices to check them on generators. (i): on $\Lambda$ both sides vanish.
On $Y$: $\hat D(1)-\partial(s)=-s'$. On $Y_k$ it is the definition of $\hat
DY_{k+1}$. (ii): on $\Lambda$ both sides vanish. On $Y$:
$1=\psi'^{-1}\partial\psi$. On $Y_k$ it is the definition of $\hat\tau
Y_{k+1}$. (iii): on $\Lambda(Y)$ it is Step 1. On $Y_0$:
$\hat\tau(s'Y_0)=\kappa(s'+\beta)\cdot\kappa\psi'Y_0=\kappa\cdot\hat D(\kappa
\psi'Y_0)$. On $Y_{k+1}$ it follows by induction on $k$, using (ii), (i) and
$\hat D(\psi'^{-1})=-\beta\cdot\psi'^{-1}$:
\begin{align*}
\hat\tau\hat DY_{k+1}&=\psi'^{-1}\partial(\hat\tau\hat DY_k)-\kappa(s'+\beta)
\cdot\hat\tau Y_{k+1}=\kappa\psi'^{-1}\partial\hat D\hat\tau Y_k-\kappa(s'+
\beta)\cdot\hat\tau Y_{k+1},\\
\kappa\hat D\hat\tau Y_{k+1}&=\kappa\hat D(\psi'^{-1}\partial\hat\tau Y_k)=
\kappa\cdot\bigl(-\beta\cdot\hat\tau Y_{k+1}+\psi'^{-1}(\partial\hat D-
s'\partial)\hat\tau Y_k\bigr)\\
&=\kappa\psi'^{-1}\partial\hat D\hat\tau Y_k-\kappa(s'+\beta)\cdot\hat\tau
Y_{k+1}.
\end{align*}

\emph{Step 3: evaluation.} Let $y\neq0$. Then $\hat DY_k\in\Lambda(Y)[Y_0,
\dots,Y_k]$ for all $k$. Define the ring homomorphism
$\mathrm{ev}\colon\mathcal R\to\mathfrak P$ by $\mathrm{ev}=\mathrm{id}$ on
$\Lambda$, $Y\mapsto f$, $Y_0\mapsto y$, and recursively
$y_{k+1}:=\mathrm{ev}(Y_{k+1})=y^{-1}\cdot(\delta(y_k)-\mathrm{ev}(\hat DY_k))$
with $y_0=y$. Then the following hold.
\begin{itemize}
\item $\mathrm{ev}\circ\hat\delta=\delta\circ\mathrm{ev}$. Both sides are
derivations along $\mathrm{ev}$. They agree on $\Lambda$, on $Y$ (because
$y+s(f)=\delta f$), and on $Y_k$ (because $\hat\delta Y_k=Y_0Y_{k+1}+\hat
DY_k$, and by the definition of $y_{k+1}$).
\item $\mathrm{ev}\circ\hat\tau=\tau\circ\mathrm{ev}$. This is clear on
$\Lambda$ and $Y$, and on $Y_0$ it is (a). On $Y_{k+1}$ it follows by
induction, using $\tau\delta=\kappa\delta\tau$, (iii) and $\hat\delta-\hat
D=Y_0\partial$:
\begin{align*}
\tau(y_{k+1})&=(\kappa\psi'(f)y)^{-1}\cdot\bigl(\kappa\delta(\tau y_k)-
\mathrm{ev}(\hat\tau\hat DY_k)\bigr)=(\kappa\psi'(f)y)^{-1}\cdot\kappa\cdot
\mathrm{ev}\bigl((\hat\delta-\hat D)\hat\tau Y_k\bigr)\\
&=\mathrm{ev}(\psi'^{-1}\partial\hat\tau Y_k)=\mathrm{ev}(\hat\tau Y_{k+1}).
\end{align*}
\end{itemize}
Moreover $\hat\delta Y=Y_0+s$, and for $j\ge1$,
\[
\hat\delta^{j+1}Y=Y_0^j\,Y_j+(\text{a polynomial in }Y_0,\dots,Y_{j-1}
\text{ over }\Lambda(Y)).
\]
So
\[
\Lambda(f,\delta f,\dots,\delta^{j+1}f)=\Lambda(f,y_0,\dots,y_j)\qquad
\text{for all }j\ge0,
\]
with $y_1=\delta y/y-s'(f)$ and $y\,y_2=\delta y_1-s''(f)\,y$ (since $\hat
DY_1=s''Y_0$). The problem is thus the tower, free of $s$,
\[
\tau y_0=\kappa\psi'\cdot y_0,\qquad \tau y_1=\kappa\cdot(y_1+\kappa_0y_0),
\qquad \tau y_2=\kappa\psi'^{-1}\cdot(y_2+\kappa_0y_1+\kappa_0'y_0),\qquad
\dots,
\]
where $\psi'$, $\kappa_0$ and $\kappa_0'$ are evaluated at $f$.

\emph{Step 4: proof of the first statement of (ii).} By (i), $y_0$ is transcendental over $F$. The
element $v:=y_1/y_0$ satisfies $\tau v=\psi'^{-1}(v+\kappa_0)$. Suppose that
$v$ is algebraic over the $\tau$-field $F(y_0)$, with minimal polynomial $R$
of degree $e$. Then $\psi'^e\cdot R^\tau((T+\kappa_0)/\psi')$ is monic of
degree $e$ and vanishes at $v$, so it equals $R$. Comparing the coefficients
of $T^{e-1}$, the element $x:=-(\text{coefficient of }T^{e-1}\text{ in }R)/e
\in F(y_0)$ satisfies $\tau x=\psi'^{-1}(x+\kappa_0)$. Write
$x=y_0^{-a}\cdot P/Q$ with $P,Q\in F[y_0]$ coprime and prime to $y_0$, and $Q$
monic of degree $k$. The map $\tau$ sends $F[y_0]$ into itself
($y_0\mapsto\kappa\psi'y_0$) and preserves degrees, coprimality and the
property of being prime to $y_0$. So $\tau Q$ divides $Q$ up to a unit,
$\tau Q=(\kappa\psi')^k\cdot Q$, and the constant term $c_0\neq0$ of $Q$
satisfies $\tau c_0=(\kappa\psi')^k\cdot c_0$ with $c_0\in F^\times$. By
(R$_0$), $k=0$. So $x=\sum_ix_iy_0^i$ is a Laurent polynomial with $x_i\in F$.
For $i\neq0$ the coefficient of $y_0^i$ gives $\tau x_i=\kappa^{-i}
\psi'^{-i-1}\cdot x_i$. By (R$_0$), $x_i=0$ unless $i=-1$. For $i=-1$, $\tau
x_{-1}=\kappa\cdot x_{-1}$ gives $x_{-1}=0$ by Lemma~\ref{p7:lem:C}, since
$\kappa\neq1$. So $x=x_0\in F$, and the coefficient of $y_0^0$ reads
$\tau(x_0)\cdot\psi'=x_0+\kappa_0$. This is excluded by (Conn). Hence $f$,
$y_0$, $y_1$ are independent over $\Lambda$, and so are $f$, $\delta f$,
$\delta^2f$.

\emph{Step 5: the projective connection.} In $\mathcal R$ put
$\mathcal Q_0=(Y_0Y_2-Y_1^2/2)/Y_0^2$ and $\mathcal Q_k=\partial^k\mathcal
Q_0$. The formulas for $\hat\tau Y_0$, $\hat\tau Y_1$, $\hat\tau Y_2$ give
\[
\hat\tau(Y_0Y_2-Y_1^2/2)=\kappa^2\cdot(Y_0Y_2-Y_1^2/2+S_\psi\cdot Y_0^2),
\qquad\text{so}\qquad \hat\tau\mathcal Q_0=\psi'^{-2}\cdot(\mathcal
Q_0+S_\psi).
\]
By (ii), with $R_0=S_\psi$ and $R_k=\partial R_{k-1}-(k+1)\cdot\kappa_0\cdot
(\mathcal Q_{k-1}+R_{k-1})$,
\[
\hat\tau\mathcal Q_k=\psi'^{-(k+2)}\cdot(\mathcal Q_k+R_k),
\]
where $R_k\in\Lambda(Y)[\mathcal Q_0,\dots,\mathcal Q_{k-1}]$ has degree at
most $1$ and $\mathcal Q_{k-1}$-coefficient $-c_k\cdot\kappa_0$ with
$c_k=k(k+3)/2$ (indeed $c_k=c_{k-1}+k+1$ and $c_0=0$). Also $\mathcal
Q_k=Y_{k+2}/Y_0$ plus an element of $\Lambda(Y)[Y_0^{\pm1},Y_1,\dots,Y_{k+1}]$.
Let $Q_k=\mathrm{ev}(\mathcal Q_k)$. Then $Q_0,Q_1,\dots$ is an affine tower
over the $\tau$-field $F$ in the sense of Definition~\ref{p7:def:3.5}
(indexed from $0$), with $A_k=\psi'^{-(k+2)}$, and
$F(y_0,\dots,y_{k+2})=F(y_0,y_1,Q_0,\dots,Q_k)$. Definition~\ref{p7:def:3.5}
and Proposition~\ref{p7:prop:3.6} are used here over $F$, which is a
$\tau$-field but not inversive. Their proofs use only that $\tau$ is an
injective endomorphism. The statement (S$_0$) of this tower, that there is
no $x\in F$ with $\tau x=\psi'^{-2}(x+S_\psi)$, says that (Proj) has no
solution.

\emph{Step 6: proof of the second statement of (ii).} Assume that (Proj) has no solution, that is,
(S$_0$). Suppose that (S$_0$), \dots, (S$_{k-1}$) hold for some $k\ge1$, and
put $E_m=F(Q_0,\dots,Q_m)$ and $E_{-1}=F$. By
Proposition~\ref{p7:prop:3.6}(a), the $Q_i$ with $i<k$ are independent over
$F$. Moreover, for $m<k$, a solution in $E_m$ of an affine equation $\tau
x=A\cdot x+B$ with $A\in F^\times$ and $B\in F[Q_0,\dots,Q_m]$ is a
polynomial in $Q_0,\dots,Q_m$ with $\deg_{Q_m}x\le\deg_{Q_m}B+1$.
\begingroup\setlength{\leftmargini}{4.5em}
\begin{itemize}
\item[(R$'$)] \emph{If $r\in E_m^\times$ with $m<k$, $\mu\in\C^\times$,
$n\in\Z$ and $\tau r=\mu\psi'^n\cdot r$, then $n=0$ and $r\in\C$.} By
Proposition~\ref{p7:prop:3.6}(a) applied to $r$ and to $1/r$, both are
polynomials in the $Q_i$, so $r\in F^\times$. Then apply (R$_0$) and
Lemma~\ref{p7:lem:C}.
\item[(Conn$'$)] \emph{There is no $r\in E_m$ with $m<k$ and $\tau
r=\psi'^{-1}(r+\kappa_0)$.} By Proposition~\ref{p7:prop:3.6}(a),
$r=r_1Q_m+r_0$ with $r_i\in F[Q_0,\dots,Q_{m-1}]$. The coefficient of $Q_m$
gives $\tau r_1=\psi'^{m+1}\cdot r_1$, so $r_1=0$ by (R$'$). Descend to $F$,
where the statement is (Conn).
\item[(S$_k$)] Let $x\in F[Q_0,\dots,Q_{k-1}]$ with $\tau x=\psi'^{-(k+2)}
(x+R_k)$. By Proposition~\ref{p7:prop:3.6}(a), $\deg_{Q_{k-1}}x\le2$, so
$x=x_2Q_{k-1}^2+x_1Q_{k-1}+x_0$. The coefficient of $Q_{k-1}^2$ gives $\tau
x_2=\psi'^k\cdot x_2$, so $x_2=0$ by (R$'$). The coefficient of $Q_{k-1}$
gives $\tau(x_1)\cdot\psi'^{-(k+1)}=\psi'^{-(k+2)}\cdot(x_1-c_k\kappa_0)$. So
$r=-x_1/c_k\in E_{k-2}$ satisfies $\tau r=\psi'^{-1}(r+\kappa_0)$, against
(Conn$'$).
\end{itemize}
\endgroup
So (S$_k$) holds for all $k$, the $Q_k$ are independent over $F$, and (R$'$)
and (Conn$'$) hold on $E_\infty=\bigcup E_m$. The element $y_0$ is
transcendental over $E_\infty$: the constant term $r_0\neq0$ of a minimal
polynomial of degree $e$ would satisfy $\tau r_0=(\kappa\psi')^e\cdot r_0$,
against (R$'$). The element $v=y_1/y_0$ is transcendental over
$E_\infty(y_0)$, by the argument of Step 4 with $F$ replaced by $E_\infty$
and (R$_0$), (Conn) replaced by (R$'$), (Conn$'$). Indeed the denominator has
degree $0$ by (R$'$). For $i\neq0$, $\tau x_i=\kappa^{-i}\psi'^{-i-1}x_i$
gives $x_i=0$ by (R$'$) unless $i=-1$, and $x_{-1}=0$ by Lemma~\ref{p7:lem:C}.
So $x=x_0\in E_\infty$, against (Conn$'$). Hence $f,y_0,y_1,Q_0,Q_1,\dots$
are independent over $\Lambda$, and by Steps 3 and 5 so are $f,\delta
f,\delta^2f,\dots$.

\emph{Step 7: proof of (iii).} Let $q$ solve (Proj). The element
$W:=y_0^2\cdot(Q_0-q(f))$ satisfies $\tau W=\kappa^2W$. So $W=0$ by
Lemma~\ref{p7:lem:C}, since $\kappa^2\neq1$. Hence $Q_0=q(f)$, which is the
relation of (iii), because $y\,y_2=\delta y_1-s''(f)\,y$. By (ii) of Step 2
on $\Lambda(Y)$, the derivatives $q^{(k)}=\partial^kq$ satisfy
$\tilde\tau q^{(k)}=\psi'^{-(k+2)}\cdot(q^{(k)}+R_k(q,\dots,q^{(k-1)}))$.
This is the recursion of Step 5 with $\mathcal Q_i$ replaced by $q^{(i)}$.
By induction on $k$, $W_k:=Q_k-q^{(k)}(f)$ satisfies $\tau
W_k=\psi'^{-(k+2)}\cdot W_k$. Indeed $W_i=0$ for $i<k$ gives
$R_k(Q_0,\dots,Q_{k-1})=R_k(q,\dots,q^{(k-1)})(f)$. So $y_0^{k+2}\cdot W_k$
is multiplied by $\kappa^{k+2}$ under $\tau$, and it vanishes by
Lemma~\ref{p7:lem:C}. So $Q_k\in F$ for all $k$, and $y_k\in F(y_0,y_1)$ by
Step 5. By Step 3, $\Lambda(f,\delta^kf:k\ge0)=\Lambda(f,\delta
f,\delta^2f)$, and its transcendence degree is $3$ by the first statement of
(ii).
\end{proof}

No fiber is known for which the hypotheses of Theorem~\ref{thm:jets}(b)(iii)
hold, that is, a solution of (Proj) together with (Conn), a solution of
(FO$_\delta$) and $y\neq0$. (Proj) is solvable for power fibers
($q=-1/(2Y^2)$), which violate (Conn), and for Möbius fibers ($q=0$, since
$S_\psi=0$). So the candidates are Möbius fibers with (Conn), a quadratic
solution $s$ of (FO$_\delta$) and $\delta f\neq s(f)$. For these the relation
of (iii) would read $\delta y_1-s''(f)\cdot y-y_1^2/2=0$. Whether this case
occurs is Problem~\ref{p11:prob:6}.

\begin{corollary}[no invariant projective structure on unicritical
fibers]\label{p7:cor:4.9}
Let $\Lambda\supset\mathcal Z$ be inversive, $\psi=a+bY^t$ with $t\ge2$ and
$a\neq0$, and $f\in\mathfrak P$ transcendental over $\Lambda$ with $\tau
f=\psi(f)$. Then (Proj) has no solution. So, if $\delta\Lambda\subset
\Lambda$, (FO$_\delta$) has a solution $s$ and $\delta f\neq s(f)$, all
$\delta$-jets of $f$ are algebraically independent over $\Lambda$.
\end{corollary}

\begin{proof}
Here $\kappa_0=(t-1)/Y$ and $S_\psi=-(t^2-1)/(2Y^2)$. Let $q$ solve (Proj),
and let $\Pi$ be the set of finite poles of $q$. For finite $p\neq0$, the
order at $p$ of the left side is $\ord_{\nu(p)}(q)$, and $S_\psi$ is regular.
So $p\in\Pi$ if and only if $\nu(p)\in\Pi$. For $q_0\in\Pi$ with $q_0\neq
c_1$, the $t$ points of $\nu^{-1}(q_0)$ are finite, nonzero and distinct. So
$|\Pi\setminus\{0\}|\ge t\cdot|\Pi\setminus\{c_1\}|$. If $c_1\notin\Pi$, then
$\Pi=\emptyset$. Then the left side has order at least $2(t-1)>0$ at $0$, and
the right side has a pole of order $2$, a contradiction. If $c_1\in\Pi$ and
$0\in\Pi$, then $\Pi=\{0\}=\{c_1\}$ and $a=0$, a contradiction. Let
$c_1\in\Pi$ and $0\notin\Pi$. Then $|\Pi|\le t/(t-1)$. If $|\Pi|=1$, then
$\nu(c_1)=c_1=\nu(0)$, so $c_1=0$, a contradiction. If $|\Pi|=2$, then $t=2$
and $\Pi=\{c_1,c'\}=\nu^{-1}(c')$ with $c'=-c_1=\nu(c_1)$. This is the
Chebyshev fiber, for which $f\in\Lambda$ (Lemma~\ref{p7:lem:1.7}(a)), a
contradiction. For the last statement, (Conn) holds by
Proposition~\ref{p7:prop:4.4}(a), and Theorem~\ref{thm:jets}(b)(ii) applies.
\end{proof}

The main example of resonance is the inverse Böttcher function.

\needspace{8\baselineskip}
\begin{theorem}[the inverse Böttcher function]\label{p7:thm:4.10}
Let $\tau=\sigma$, $\Lambda=\mathcal Z$, and $P=a'+b'Y^d$ with
$a',b'\in\C$ and $b'\neq0$. The fiber degree is $t=d$. Consider the
solutions $g\in\mathfrak P$ of $g(z^d)=P(g(z))$.
\begin{enumerate}
\item[(a)] If $a'=0$, the solutions are $0$ and $c\,z^m$ with $m\in\Q$ and
$b'c^{d-1}=1$. All lie in $\mathcal Z$. If $d=2$ and $a'b'=-2$ (the
Chebyshev fiber), every solution lies in $\mathcal Z$
(Lemma~\ref{p7:lem:1.7}(a)).
\item[(b)] Let $a'\neq0$. The solutions are the constants $g_0=P(g_0)$ and,
for every $m\in\Q_{>0}$ and every $c$ with $b'c^{d-1}=1$, exactly one series
with a pole, $g=c\,z^{-m}\,H(z^m)$. Here $H\in\C[[x]]$ is the solution of
$H(x^d)=H(x)^d+(a'/c)\,x^d$ with $H(0)=1$. For $m=1$ this is the inverse
Böttcher function of $P$ at $\infty$, in the variable $1/z$. Let $g$ be a
solution with $g\notin\mathcal Z$. Then (Conn) holds and (Proj) has no
solution. (FO$_\delta$) has the unique solution $s=0$, because $\delta P=0$.
Moreover $y=\delta g\neq0$, and the resonance $\kappa\cdot\lc(P'(g))=
d^{-1}\cdot d\,b'c^{d-1}=1$ holds. Hence $z,g,\delta g,\delta^2g,
\delta^3g,\dots$ are algebraically independent over $\C$. The first-order
relation $\delta g=s(g)$ that Proposition~\ref{p7:prop:4.5} gives under
nonresonance is false here.
\item[(b$'$)] Let $a'\neq0$. A solution $g$ with a pole lies in $\mathcal Z$
only if $d=2$ and $a'b'=-2$. So for $a'\neq0$ and $(d,a'b')\neq(2,-2)$,
every nonconstant solution, the inverse Böttcher
function among them, has all its $\delta$-jets algebraically independent, together with
$z$, over $\C$.
\item[(c)] In the family $P_c=a'+c+b'Y^d$ with $a'\neq0$, the $c$-direction
is not resonant: $\ell=1/(d\,a')$ has $\tau(\ell)\,a'=1/d\neq1=\lambda_l\,
a_l$. So the equation of (FO$_{(0,1)}$) has no solution
(Proposition~\ref{p7:prop:4.4}(c)).
\end{enumerate}
\end{theorem}

\begin{proof}
Let $q=\ord g$ for a solution $g\neq0$. If $q<0$, the leading terms give
$c=b'c^d$. The case $q>0$ is impossible for $a'\neq0$. Let $q=0$ and
$a'\neq0$. Then $g=g_0+u$ with $P(g_0)=g_0\neq0$, so $P'(g_0)\neq0$. If
$u\neq0$, then $d\,\ord u=\ord(\sigma u)=\ord(P(g_0+u)-P(g_0))=\ord u$,
which is impossible. Let $q<0$, and write $g=c\,z^{-m}(1+u)$ with $\ord
u>0$. The equation reads $1+\sigma u=(1+u)^d+(a'/c)\,z^{dm}$. The series
$H(z^m)-1$ is a solution $u$. Two solutions $u_1\neq u_2$ would give
$\sigma(u_1-u_2)=(1+u_1)^d-(1+u_2)^d$, of order $\ord(u_1-u_2)$ on the right
and $d\,\ord(u_1-u_2)$ on the left. The series $H$ exists and is unique: the
coefficient of $x^k$ gives $d\,H_k=H_{k/d}-[k=d]\,a'/c-(\text{terms in }H_j,
j<k)$.

(a) For $a'=0$ and $g=c\,z^q(1+u)$, the equation $1+\sigma u=(1+u)^d$ forces
$u=0$.

(b) A solution $g\notin\mathcal Z$ is transcendental over the base
$\mathcal Z$ (Proposition~\ref{p7:prop:2.1}), and the fiber is unicritical
with $a=a'\neq0$. Apply Proposition~\ref{p7:prop:4.4}(a) and
Corollary~\ref{p7:cor:4.9}. The function $s=0$ solves (FO$_\delta$) because
$\delta P=0$. The solution $g$ has a pole, so $\delta g\neq0$. Then apply
Theorem~\ref{thm:jets}(b)(ii), and Lemma~\ref{p7:rem:3.2} for independence
over $\C$ together with $z$.

(c) Apply Proposition~\ref{p7:prop:4.4}(c) with $a_l=1$, $b_l=0$ and $t=d$.

(b$'$) Let $g=c\,z^{-m}H(z^m)\in\mathcal Z$. The substitution $z\mapsto
z^{1/m}$ is an automorphism of $\mathfrak P$ preserving $\mathcal Z$. So
$H\in\C[[x]]\cap\mathcal Z=\C(x)$ (Lemma~\ref{p7:rem:3.2}), and
$R(x):=c\,x^{-1}H(x)\in\C(x)$ satisfies $R(x^d)=P(R(x))$ with $R\sim c/x$ at
$0$. Let $D=\deg R\ge1$, let $e(x)$ be the ramification index of $R$ at $x$,
and let $s_d\colon x\mapsto x^d$.

(1) \emph{Poles.} Let $S=R^{-1}(\infty)$. Then $S=(P\circ R)^{-1}(\infty)=
s_d^{-1}(S)$, so $S\subset\{0,\infty\}$, and the ramification of $R$ over
$\infty$ is $D-|S|\ge D-2$.

(2) \emph{Symmetry.} For $\zeta^d=1$, $P(R(\zeta x))=R(x^d)=P(R(x))$. So
$R(\zeta x)^d=R(x)^d$, and $R(\zeta x)/R(x)$ is a constant in $\mu_d$. By the
behavior at $0$ it equals $\zeta^{-1}$: $R(\zeta x)=\zeta^{-1}R(x)$.

(3) \emph{The fiber over $a'$.} Let $A=R^{-1}(0)$. Then $A\subset\C^\times$,
because $0$ is a pole and $R(\infty)=0$ would give $0=P(0)=a'$. Moreover
$\sum_{w\in A}e(w)=D$. For $w\in A$, comparing the local degrees of $R\circ
s_d$ and $P\circ R$ at $w$ gives $e(w^d)=d\,e(w)$, and $R(w^d)=P(0)=a'$. Let
$Z_1=\{w^d:w\in A\}\subset R^{-1}(a')$. Each $u\in Z_1$ has at most $d$
preimages in $A$, all with $e(w)=e(u)/d$. So $D\ge\sum_{u\in Z_1}e(u)\ge
\sum_{w\in A}e(w)=D$. Hence $R^{-1}(a')=Z_1$, $e\ge d$ on $Z_1$, $|Z_1|\le
D/d$, and the ramification of $R$ over $a'$ is $D-|Z_1|\ge D(1-1/d)$.

(4) \emph{Counting.} By (2), the fibers over the $d$ distinct values
$\zeta^ia'$ are the sets $\zeta^{-i}Z_1$, with the same ramification. The
Riemann--Hurwitz formula for $R$ gives
$2D-2\ge d\cdot(D-|Z_1|)+(D-2)\ge(d-1)\cdot D+D-2$. So $(d-2)\cdot D\le0$, and
$d=2$, with equality throughout. So $e=2$ on $Z_1$, and the
finite critical values of $R$ are among $a'$ and $-a'$.

(5) Let $u\in Z_1$. Then $R(u)=a'\neq0$ is not a critical point of $P$, so
$e(u^2)=e(u)=2$, and $R(u^2)=P(a')$ is a finite critical value of $R$. So
$P(a')=\pm a'$. The equality $P(a')=a'$ gives $b'a'^2=0$, which is excluded.
So $a'+b'a'^2=-a'$, that is, $a'b'=-2$.

The last statement of (b$'$) is (b).
\end{proof}
\section{The functions \texorpdfstring{$G_{d,t}$}{G} at rotated and rescaled arguments}\label{sec:laws}

This section proves Theorem~\ref{thm:laws}. The notation of the introduction
is used: laws $\lambda=(d,t)$, the functions $G_\lambda$ and
$G_{\lambda,j}=(z\,d/dz)^jG_\lambda$, the numbers $H_\lambda=dt-1$,
arguments $x=\xi z^q$, readings $G_{\lambda,j}(x)$, linkage and slots.

The proof has two parts. Inside one block of commensurable laws there is a
common substitution $z\mapsto z^D$, and each reading of the block satisfies a
polynomial fiber over $\mathcal Z$ for it. The fibers are iterates of the
fiber of $G_\lambda$ at shifted arguments, and we call their polynomials chain
polynomials. Their critical points have explicit infinite orbits, so the
fibers are never geometrically special, and the pair theorem of
Section~\ref{sec:pairsrat} applies. A right-factor lemma for chain
polynomials then shows that two such fibers are dependent over a base only
when they are linked readings of one law. Derivatives are added by
Theorem~\ref{thm:jets}(a). Across blocks there is no common substitution. We
pass to Kähler differentials. Each slot contributes a flag of subspaces, the
substitution adapted to one block fixes finitely many of its flags, and it
moves every flag of every other block in an infinite orbit. A
finite-dimensional space stable under the substitution cannot lie in the sum
of the moving flags.

The results of Sections~\ref{p7:sec:7.1}--\ref{p7:sec:7.4} hold for every
integer $d\ge2$. In this section they are applied with a substitution degree
$D$ that is a common power of the degrees of the laws involved.

\subsection{Readings and terminals}\label{sec:readings}

For $b\in\Q_{>0}$ let $\sigma_b$ be the automorphism $z^{1/n}\mapsto z^{b/n}$
of $\mathfrak P$. It preserves $\mathcal Z$, and $\sigma_b\sigma_{b'}=
\sigma_{bb'}$. For a power series $F=\sum F_nz^n\in\C[[z]]$ and an argument
$x=\xi z^q$ we write $F(x)=\sum_nF_n\xi^nz^{qn}\in\mathfrak P$. Then
\[
\delta^j\bigl(G_\lambda(x)\bigr)=q^j\,G_{\lambda,j}(x),\qquad
\sigma_b\bigl(G_{\lambda,j}(\xi z^q)\bigr)=G_{\lambda,j}(\xi z^{qb}).
\]
We write $\mu_n$ for the group of $n$-th roots of unity.

Two rules hold for every law $\lambda=(d,t)$, every argument $x$ and every
$j\ge0$:
\begin{align}
G_{\lambda,j}(\omega x)&=\omega\,G_{\lambda,j}(x)\qquad(\omega\in\mu_{H_\lambda}),
\label{eq:R1}\tag{R1}\\
G_{\lambda,j}(x)&=x+d^j\sum_{\ell_1+\dots+\ell_t=j}\binom{j}{\ell_1,\dots,\ell_t}
\prod_{b=1}^tG_{\lambda,\ell_b}(x^d).\label{eq:R2}\tag{R2}
\end{align}
Rule \eqref{eq:R2} is $(z\,d/dz)^j$ applied to the equation of $G_\lambda$,
since $(z\,d/dz)\bigl(F(z^d)\bigr)=d\,(zF')(z^d)$. For \eqref{eq:R1}, put
$F_\omega(z)=\omega^{-1}G_\lambda(\omega z)$ for $\omega\in\mu_{H_\lambda}$.
Then $\omega^d\in\mu_{H_\lambda}$ and
$F_\omega(z)=z+\omega^{dt-1}F_{\omega^d}(z^d)^t=z+F_{\omega^d}(z^d)^t$. The
coefficient of $z^n$ on the right involves only coefficients of index less
than $n$. So, by induction on $n$, all $F_\omega$ have the coefficients of
$G_\lambda$. Apply $(z\,d/dz)^j$. For $j\ge1$, \eqref{eq:R2} reads
\begin{equation}\label{eq:triang}
G_{\lambda,j}(x)=d^j\,t\,G_{\lambda,0}(x^d)^{t-1}\,G_{\lambda,j}(x^d)+
\bigl(\text{a polynomial over }\mathcal Z\text{ in the }G_{\lambda,\ell}(x^d),\
\ell<j\bigr),
\end{equation}
and the coefficient $d^jtG_{\lambda,0}(x^d)^{t-1}$ is not $0$, because
$G_\lambda(u)=u+u^{dt}+\cdots$.

Linkage is an equivalence relation. It is symmetric because $\mu_{H_\lambda}$
is a group. If $x^{d^u}=\omega y^{d^v}$ and $y^{d^a}=\omega'w^{d^b}$, then
$x^{d^{u+a}}=\omega^{d^a}\omega'^{\,d^v}w^{d^{b+v}}$, so it is transitive.

\emph{Terminals.} Let a finite list of readings be given. For each slot
$(\lambda,c)$ that occurs, a \emph{terminal} is an element $x^*\in c$ such
that every listed argument $x$ of the slot satisfies $x^{d^u}=\omega x^*$
with $u\ge0$ and $\omega\in\mu_{H_\lambda}$. A terminal exists. If
$x_1,\dots,x_m$ are the listed arguments of the slot and
$x_i^{d^{u_i}}=\omega_ix_1^{d^{v_i}}$, then $x^*=x_1^{d^V}$ with $V=\max v_i$
works, because $x_i^{d^{u_i+V-v_i}}=\omega_i^{d^{V-v_i}}x^*$. The pair
$(u,\omega)$ is determined by $x$ and $x^*$. Indeed $x^{d^u}=\omega x^*$ and
$x^{d^{u'}}=\omega'x^*$ with $u'>u$ would give
$(x^*)^{d^{u'-u}-1}\in\C$, which is impossible since $x^*=\xi z^q$ with
$q>0$. Let $T_{\lambda,c,\ell}$, $\ell\ge0$, be indeterminates. Applying
\eqref{eq:R2} $u$ times and then \eqref{eq:R1} expresses a reading of the
slot as
\begin{equation}\label{eq:Bs}
G_{\lambda,j}(x)=B\bigl(G_{\lambda,0}(x^*),\dots,G_{\lambda,j}(x^*)\bigr),
\end{equation}
where $B=B(T_{\lambda,c,0},\dots,T_{\lambda,c,j})$ is a polynomial with coefficients in
$\Z[\omega,x,x^d,\dots,x^{d^{u-1}}]\subset\mathcal Z$. For the $s$-th reading
of the list we write $B_s$. These are the polynomials of
Theorem~\ref{thm:laws}(ii).

\emph{Phases.} Every class contains an argument whose phase has order prime
to $d$: replace $x$ by $x^{d^u}$ with $u$ large. For an argument $x=\xi z^q$
of a law $(d,t)$ with $\xi$ of order prime to $d$, and for $j\ge0$, let
$\xi^{(j)}$ be the unique element of the group generated by $\xi$ with
$(\xi^{(j)})^{d^j}=\xi$, and put
\[
x_j=\xi^{(j)}z^{q/d^j},\qquad\text{so that}\qquad x_0=x,\quad x_j^d=x_{j-1},
\quad(x_i)_j=x_{i+j}.
\]

Two laws $(d,t)$ and $(d',t')$ are \emph{commensurable} if $d^h=d'^{h'}$ for
some $h,h'\ge1$. This is an equivalence relation, and commensurable degrees
have the same prime divisors. A \emph{block} is a class of commensurable
laws. Finitely many laws of one block have a common positive power of their
degrees.

\subsection{Chain polynomials}\label{sec:chain}

Fix a law $\lambda=(d,t)$ and an argument $x=\xi z^q$ with $\xi$ of order
prime to $d$. Put
\[
U_0(X)=X,\qquad U_j(X)=x_j+U_{j-1}(X)^t\quad(j\ge1).
\]
We write $U^x_j$ when the argument must be named. The equation of
$G_\lambda$ at $x_j$ reads $G_\lambda(x_j)=x_j+G_\lambda(x_{j-1})^t$. So
\begin{equation}\label{eq:chain}
G_\lambda(x_L)=U_L\bigl(G_\lambda(x)\bigr),\qquad
U^x_{i+j}=U^{x_i}_j\circ U^x_i .
\end{equation}
The polynomial $U_L$ is monic of degree $t^L$, and for $L\ge1$ its
coefficient of $X^{t^L-1}$ is $0$. By the chain rule
\begin{equation}\label{eq:chainderiv}
U_L'=\prod_{0\le j<L}t\,U_j^{\,t-1}.
\end{equation}
Let $\mathcal R=\bigcup_n\C[z^{1/n}]$. For $w\in\mathcal R\setminus\{0\}$ let
$\deg w\in\Q_{\ge0}$ be its largest exponent. Points are points of an
algebraically closed field $K\subset\mathfrak P$ containing $\mathcal Z$.

\begin{lemma}\label{lem:chain}
Let $L\ge1$.
\begin{enumerate}
\item[(a)] Every finite critical point $p$ of $U_L$ is a simple zero of
$U_j$ for exactly one $j=j(p)\in\{0,\dots,L-1\}$. The local degree of $U_L$
at $p$ is $t$. Moreover $U_i(p)\in\mathcal R$ and $\deg
U_i(p)=q\,t^{i-j-1}/d^{j+1}$ for $j<i\le L$. Every $j\in\{0,\dots,L-1\}$
occurs.
\item[(b)] $U_L$ has exactly $L$ finite critical values. The only critical
point over the value $U_L(0)$ is $0$. The $t^L$ zeros of $U_L$ are simple.
\item[(c)] If $w\in\mathcal R$ and $\deg w\ge q$, then $U_i(w)\ne0$ and $\deg
U_i(w)=t^i\deg w$ for all $i\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{eq:chainderiv}, $p$ is a zero of some $U_j$ with $j<L$. Take
$j$ least. Then $U_{j+1}(p)=x_{j+1}$ has degree $q/d^{j+1}$. Suppose that
$U_i(p)\in\mathcal R$ has degree $q\,t^{i-j-1}/d^{j+1}$. Then $U_i(p)^t$ has
degree $q\,t^{i-j}/d^{j+1}>q/d^{i+1}=\deg x_{i+1}$. So $U_{i+1}(p)$ has
degree $q\,t^{i-j}/d^{j+1}$. Hence $U_i(p)\ne0$ for $i>j$, and $j$ is unique.
By \eqref{eq:chainderiv} and the minimality of $j$, $U_j'(p)\ne0$. So $p$ is
a simple zero of $U_j$, $U_L'$ vanishes at $p$ to order $t-1$, and the local
degree is $t$. Each $U_j$ has a zero in $K$, and by uniqueness $j$ is the
least index for it.

(b) The critical value $U_L(p)$ has degree $q\,t^{L-j(p)-1}/d^{j(p)+1}$, a
strictly decreasing function of $j(p)$. It depends only on $j(p)$, because
$U_L(p)=U^{x_{j+1}}_{L-j-1}(x_{j+1})$ by \eqref{eq:chain}. So there are $L$
critical values, and they are not $0$. A critical point over $U_L(0)$ has
$j(p)=0$, that is, $p=0$. A multiple zero of $U_L$ would be a critical point
with critical value $0$.

(c) One has $\deg(w^t)=t\deg w>q/d$, so $\deg U_1(w)=t\deg w$. Inductively
$\deg(U_i(w)^t)=t^{i+1}\deg w>q/d^{i+1}$.
\end{proof}

Now let $D=d^h$ with $h\ge1$ and $\xi^D=\xi$. Put $\tau=\sigma_D^{-1}=
\sigma_{1/D}$ and $P=U_h$. Then $\tau(x_j)=x_{j+h}$, by the uniqueness of
$\xi^{(j)}$. So by \eqref{eq:chain}, with $f=G_\lambda(x)$,
\begin{equation}\label{eq:Psetting}
\tau f=P(f),\qquad P^{\tau^{r-1}}\circ\dots\circ P^\tau\circ P=U_{rh},\qquad
\tau^{-m}f=G_\lambda(\sigma_{D^m}x),
\end{equation}
and $\sigma_{D^m}x=x^{D^m}$ is an argument of the same class, with the same
phase. So $f$ satisfies a polynomial fiber over $\mathcal Z$ for the
inverse substitution $\tau$ of degree $D$, with twisted iterates $U_{rh}$.
Let $\nu=\tau^{-1}\circ P$ on $\PP^1(K)$, as in
Definition~\ref{p7:def:1.6}.

\begin{lemma}\label{lem:dyn}\leavevmode
\begin{enumerate}
\item[(a)] For every finite critical point $p$ of $P$ and every $k\ge1$,
$\nu^k(p)\in\mathcal R$, $\deg\nu^k(p)\ge q\,(Dt^h)^{k-1}$, and $\nu^k(p)$ is
not a critical point of $P$. In particular every finite critical value of
$\nu$ has an infinite forward orbit.
\item[(b)] There is no nonempty finite set $\Sigma$ of finite points with
$\nu^{-1}(\Sigma)\subset\Sigma$.
\item[(c)] Let $\Lambda$ be a base and $f=G_\lambda(x)\notin\Lambda$. Then
$f$ is transcendental over $\Lambda$, $P$ is not geometrically special over
$\Lambda$, and $\Lambda\langle f\rangle=\bigcup_{b\ge0}\Lambda(\tau^{-b}f)$
is a base, algebraic over $\Lambda(f)$.
\item[(d)] $G_\lambda(x)\notin\mathcal Z$. So $G_\lambda(x)$ is
transcendental over $\mathcal Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:chain}(a), $P(p)\in\mathcal R$ has degree
$q\,t^{h-j-1}/d^{j+1}\ge q/D$. So $\nu(p)=\sigma_D(P(p))$ has degree at least
$q$. By Lemma~\ref{lem:chain}(c), a point $w\in\mathcal R$ with $\deg w\ge q$
is a zero of no $U_j$. So it is not a critical point of $P$, by
\eqref{eq:chainderiv}, and $\deg\nu(w)=Dt^h\deg w$.

(b) The map $\nu$ maps finite points onto finite points. So
$\nu\colon\nu^{-1}(\Sigma)\to\Sigma$ is onto. Hence $\nu^{-1}(\Sigma)=\Sigma$,
and every point of $\Sigma$ has exactly one preimage, which lies in $\Sigma$.
Since $\deg P\ge2$, this preimage is a critical point of $P$. Take
$q_0\in\Sigma$, its preimage $p\in\Sigma$ and the preimage $p'\in\Sigma$ of
$p$. Then $p$ and $p'$ are critical points and $p=\nu(p')$. This contradicts
(a).

(c) Transcendence is Proposition~\ref{p7:prop:2.1}. By
Proposition~\ref{p7:prop:2.8}(b), the support of an admissible function
consists of points $\nu^k(v)$ with $v$ a critical value whose forward orbit
is finite. By (a) the only such $v$ is $\infty$, a fixed point. Every
signature has at least two points in its support. So $P$ is not
geometrically special, and $\Lambda\langle f\rangle$ is a base by
Proposition~\ref{p7:prop:2.8}(d). It is algebraic over $\Lambda(f)$, because
$\tau^{-b}f$ is a root of $(U_{bh})^{\tau^{-b}}(X)=f$.

(d) Suppose that $G_\lambda(\xi z^q)\in\C(z^{1/n})$, and enlarge $n$ so that
$m=qn\in\Z$. With $w=z^{1/n}$, the function $R(w)=G_\lambda(\xi w^m)$ is
rational and invariant under $w\mapsto\zeta w$ for $\zeta^m=1$. So
$R=S(w^m)$ with $S$ rational, and $G_\lambda(u)=S(\xi^{-1}u)$ is rational. If
$G_\lambda$ has a pole at $a\ne0$, then by the equation of $G_\lambda$ it has
a pole at every $d$-th root of $a$, and so infinitely many poles. So
$G_\lambda$ is a Laurent polynomial, hence a polynomial, of some degree
$e\ge1$, and $e=dte$. This is impossible. Transcendence follows by
Proposition~\ref{p7:prop:2.1}, since $\mathcal Z$ is a base
(Proposition~\ref{p7:prop:1.5}).
\end{proof}

\begin{lemma}[right factors]\label{lem:rightfactor}
Let $L\ge0$, and let $U^x_L=A\circ B$ with $A,B\in K[X]$ nonconstant. Then
\[
B=c\,(U^x_i)^e+b,\qquad 0\le i\le L,\quad e\mid t,\quad 1\le e<t,\quad
c\in K^\times,\ b\in K,
\]
and $e=1$ if $i=L$.
\end{lemma}

\begin{proof}
Induction on $L$, for all arguments at once. If $L=0$, then $B$ is linear.
Let $L\ge1$.

Suppose that $A'(B(0))=0$. If $B(p)=B(0)$, then $U_L(p)=U_L(0)$ and $U_L$ has
local degree greater than $1$ at $p$. So $p=0$ by Lemma~\ref{lem:chain}(b).
Hence $B=cX^e+b$. The local degree of $U_L$ at $0$ is $t=e\cdot e_A(b)$ with
$e_A(b)>1$. This is the statement with $i=0$.

Suppose that $A'(B(0))\ne0$. Then $A$ has a formal inverse at $B(0)$. For
$\omega^t=1$ one has $U_L(\omega X)=U_L(X)$, so $A(B(\omega X))=A(B(X))$, and
$B(\omega X)$, $B(X)$ have the same constant term. So $B(\omega X)=B(X)$, and
$B=B_1\circ U^x_1$ with $B_1\in K[X]$. By \eqref{eq:chain}, $A\circ B_1\circ
U^x_1=U^{x_1}_{L-1}\circ U^x_1$, so $A\circ B_1=U^{x_1}_{L-1}$. By induction
$B_1=c\,(U^{x_1}_i)^e+b$ with $e=1$ if $i=L-1$, and $B=c\,(U^x_{i+1})^e+b$.
\end{proof}

\subsection{Two dependent readings over a base}\label{sec:twodependent}

The next lemma is the step that replaces a classification of pairs. It does
not distinguish equal laws from different laws.

\begin{lemma}\label{lem:pairG}
Let $\lambda=(d,t)$ and $\lambda'=(d',t')$ be laws with $d^h=d'^{h'}=D$ for
some $h,h'\ge1$. Let $x=\xi z^q$ and $y=\eta z^r$ be arguments with
$\xi^D=\xi$ and $\eta^D=\eta$, and let $\tau=\sigma_D^{-1}$. Let $\Lambda$ be
a base (so $\mathcal Z\subset\Lambda$), and suppose that $f=G_\lambda(x)$ and
$g=G_{\lambda'}(y)$ are not in $\Lambda$ and are algebraically dependent over
$\Lambda$. Then $\lambda=\lambda'$, and $x$ and $y$ are $\lambda$-linked.
\end{lemma}

\begin{proof}
The phases $\xi$ and $\eta$ have orders prime to $D$, hence to $d$ and $d'$.
Let $U_j=U^x_j$ for the law $\lambda$, let $P=U_h$, and let $Q=U^y_{h'}$ for
the law $\lambda'$. By Lemma~\ref{lem:dyn}(c), $\Lambda\langle f\rangle$ and
$\Lambda\langle g\rangle$ are bases, and $P$ is not geometrically special.
By Theorem~\ref{p7:thm:2.13}(a), $t^h=\deg P=\deg Q=t'^{h'}$. By
Theorem~\ref{p7:thm:2.13}(b) there are $m\ge0$ and $J\ge0$ with the following
property. Put $g_*=\tau^{-m}g=G_{\lambda'}(y_*)$ with $y_*=y^{D^m}$ (see
\eqref{eq:Psetting}), and $V_j=U^{y_*}_j$ for the law $\lambda'$. Then
\begin{equation}\label{eq:pairbeta}
f=\beta(g_*),\qquad\alpha\circ\beta=V_{Jh'},\qquad\alpha,\beta\in\Lambda(Y).
\end{equation}
Case (b2) of Theorem~\ref{p7:thm:2.13} is excluded because $P$ is not
geometrically special. Apply $\tau^r$ to $f=\beta(g_*)$. Since $g_*$ is
transcendental over $\Lambda$,
\begin{equation}\label{eq:pairtau}
U_{rh}\circ\beta=\beta^{\tau^r}\circ V_{rh'}\qquad(r\ge1).
\end{equation}

\emph{$\beta$ is a polynomial.} Let $\Sigma$ be the set of finite poles of
$\beta$, and let $\nu_*=\tau^{-1}\circ V_{h'}$. Let $p$ be finite with
$\nu_*(p)\in\Sigma$. Then $\beta^\tau$ has a pole at $V_{h'}(p)$, and by
\eqref{eq:pairtau} with $r=1$, $U_h(\beta(p))=\infty$. So $p\in\Sigma$. By
Lemma~\ref{lem:dyn}(b) for the law $\lambda'$ and the argument $y_*$,
$\Sigma=\emptyset$. So $\beta$ is a polynomial, and it is not constant.
Since $\alpha\circ\beta$ has no finite pole and $\beta$ takes every finite
value, $\alpha$ is a polynomial.

\emph{The laws agree.} Let $n=\deg\beta$ and choose $r$ with $rh'>2(n-1)$.
By Lemma~\ref{lem:chain}(b), $V_{rh'}$ has $rh'$ finite critical values. At
most $n-1$ of them are critical points of $\beta^{\tau^r}$, and at most $n-1$
of them are values of $V_{rh'}$ at critical points of $\beta$. Choose a
critical value $w$ of neither kind and a critical point $p$ of $V_{rh'}$ over
$w$. The right side of \eqref{eq:pairtau} has local degree $t'\cdot1$ at
$p$, by Lemma~\ref{lem:chain}(a). The left side has local degree $1\cdot e$,
where $e\in\{1,t\}$ is the local degree of $U_{rh}$ at $\beta(p)$. So
$t'=e=t$. Then $t^h=t'^{h'}$ gives $h=h'$, and $d=d'$.

\emph{The form of $\beta$.} By \eqref{eq:pairbeta} and
Lemma~\ref{lem:rightfactor}, $\beta=c\,V_i^{\,e}+b$ with $0\le i\le Jh$,
$e\mid t$ and $1\le e<t$. Here $c,b\in\Lambda$, because $\beta\in\Lambda[Y]$
and $V_i$ is monic over $\mathcal Z$. Since $\tau(y_{*,j})=y_{*,j+h}$,
\eqref{eq:pairtau} with $r=1$ reads
\begin{equation}\label{eq:pairform}
P\circ\beta=\tau(c)\,V_{i+h}^{\,e}+\tau(b).
\end{equation}
Suppose that $e>1$. At each of the $t^{i+h}$ simple zeros of $V_{i+h}$
(Lemma~\ref{lem:chain}(b)) the right side of \eqref{eq:pairform} has local
degree $e$, with $1<e<t$. The local degree of the left side is that of
$\beta$, or $t$ times it. So $\beta$ is ramified at $t^{i+h}$ points, while
$\deg\beta-1=t^ie-1<t^{i+h}$. Hence $e=1$.

By \eqref{eq:chain}, $V_{i+h}=W\circ V_i$ with $W=U^{y_{*,i}}_h$, and
\eqref{eq:pairform} gives $\tau(c)\,W(X)+\tau(b)=P(cX+b)$. Both $W$ and $P$
are monic of degree $T=t^h$ with vanishing coefficient of $X^{T-1}$. So
$\tau(c)=c^T$ and $Tc^{T-1}b=0$, that is, $b=0$. From $\tau(c)=c^T$ one gets
$\ord(c)/D=T\ord(c)$, so $\ord c=0$. If $c$ were not constant, with first
nonconstant exponent $u>0$, the first nonconstant exponents of $\tau(c)$ and
$c^T$ would be $u/D$ and $u$. So $c\in\C^\times$.

\emph{Linkage.} By \eqref{eq:pairbeta} and \eqref{eq:chain},
$G_\lambda(x)=c\,V_i(g_*)=c\,G_\lambda(y')$ with $y'=y_{*,i}$. The argument
$y'$ is $\lambda$-linked to $y$, since $y'^{\,d^i}=y_*=y^{D^m}$. Now
$G_\lambda(u)=u+u^{dt}+(\text{terms of higher degree})$. Comparing the terms
of least order gives $x=c\,y'$, and then the terms $x^{dt}=c\,y'^{\,dt}$ give
$c^{dt}=c$. So $x=c\,y'$ with $c\in\mu_{H_\lambda}$, and $x$ is
$\lambda$-linked to $y$.
\end{proof}

\subsection{The connection and the first-order equation}\label{sec:connG}

\begin{lemma}\label{lem:connG}
In the setting of \eqref{eq:Psetting}, let $\Lambda$ be an inversive field
with $\mathcal Z\subset\Lambda\subset\mathfrak P$. Then there is no
$R\in\Lambda(X)$ with $(R^\tau\circ P)\,P'=R+P''/P'$, and no
$S\in\Lambda(X)$ with $S^\tau\circ P=D\,(P'S+\delta P)$, where $\delta P$ is
$P$ with $\delta$ applied to its coefficients. Hence, if $f=G_\lambda(x)$ is
transcendental over $\Lambda$, the functions $\delta^af$, $a\ge0$, are
algebraically independent over $\Lambda$.
\end{lemma}

\begin{proof}
The jet of $f(ze^\varepsilon)$ is a jet solution for the jet lift of $P$
obtained by substituting $ze^\varepsilon$ in the coefficients. Its
first-order part is $\delta P$, the multiplier is $\kappa=D$, and the index
sets lie in $\N\times\{0\}$. The two nonexistence statements are (Conn) and
(FO$_{(1,0)}$). So the last sentence follows from
Theorem~\ref{thm:jets}(a), applied with the substitution degree $D$.

\emph{Connection.} Let $R$ be a solution. If $p$ is finite and not critical,
then $P''/P'$ is regular at $p$ and $P'(p)\ne0$. So $R$ has a pole at $p$ if
and only if it has one at $\nu(p)$. By Lemma~\ref{lem:dyn}(a) the points
$\nu^k(0)$, $k\ge1$, are not critical and pairwise distinct. If $R$ had a
pole at $\nu(0)$, it would have one at every $\nu^k(0)$. So $R$ is regular at
$\nu(0)$, and $(R^\tau\circ P)P'$ is regular at $0$. By
\eqref{eq:chainderiv} and Lemma~\ref{lem:chain}(a), $P'$ has a zero of order
$t-1\ge1$ at $0$, so $P''/P'$ has a simple pole at $0$. Hence $R$ has a pole
at $0$. Let $\nu^k(p)=0$ with $k\ge1$. No $\nu^i(p)$ with $0\le i<k$ is
critical, since otherwise the critical point $0$ would be a positive iterate
of a critical point, contrary to Lemma~\ref{lem:dyn}(a). So $R$ has a pole at
$p$. The set $\bigcup_{k\ge0}\nu^{-k}(0)$ therefore consists of poles of $R$.
So it is finite, and it contains its preimages. This contradicts
Lemma~\ref{lem:dyn}(b).

\emph{First order.} Let $S$ be a solution. If $S^\tau$ has a pole at $P(p)$
with $p$ finite, then $S$ has a pole at $p$. So the set of finite poles of
$S$ contains its preimages under $\nu$, and by Lemma~\ref{lem:dyn}(b) $S$ is a
polynomial. Let $T=t^h=\deg P$. Then $\deg_X\delta P\le T-2$. If $\deg
S=s\ge2$, the left side has degree $sT>T-1+s$. So $S=cX+b$, and the
coefficients of $X^T$ and $X^{T-1}$ give $\tau(c)=DTc$ and $0=DTb$. If
$c\ne0$, then $\ord c=0$, and the leading coefficients give $1=DT$. So $S=0$
and $\delta P=0$. But $(\delta P)(0)=\delta(P(0))\ne0$, because
$P(0)\in\mathcal R$ has positive degree by Lemma~\ref{lem:chain}(a).
\end{proof}

\subsection{One block}\label{sec:oneblock}

\begin{proposition}\label{prop:block}
Let $(\lambda_1,c_1),\dots,(\lambda_n,c_n)$ be distinct slots with pairwise
commensurable laws $\lambda_i=(d_i,t_i)$, and let $x_i=\xi_iz^{q_i}\in c_i$
with $\xi_i$ of order prime to $d_i$. Then the functions
$\delta^aG_{\lambda_i}(x_i)$, $1\le i\le n$, $a\ge0$, are algebraically
independent over $\mathcal Z$.
\end{proposition}

\begin{proof}
The $d_i$ have the same prime divisors, and the phases $\xi_i$ have orders
prime to them. Choose $D$ that is a power $d_i^{h_i}$ of every $d_i$ and
satisfies $\xi_i^D=\xi_i$ for all $i$. Put $\tau=\sigma_D^{-1}$,
$f_i=G_{\lambda_i}(x_i)$ and $P_i=U^{x_i}_{h_i}$, so that $\tau
f_i=P_i(f_i)$.

\emph{Scalars.} Suppose that the $f_i$ are dependent over $\mathcal Z$, and
let $f_1,\dots,f_m$ be a minimal dependent subfamily after renumbering. By
Lemma~\ref{lem:dyn}(d), $m\ge2$. Put $\Lambda_2=\mathcal Z$ and
$\Lambda_k=\Lambda_{k-1}\langle f_k\rangle$ for $3\le k\le m$. By induction
$\Lambda_{k-1}$ is a base, algebraic over $\mathcal Z(f_3,\dots,f_{k-1})$.
The function $f_k$ is transcendental over it, because $f_3,\dots,f_k$ are
independent. So $\Lambda_k$ is a base, algebraic over $\mathcal
Z(f_3,\dots,f_k)$, by Lemma~\ref{lem:dyn}(c). Let $\Lambda=\Lambda_m$. By
minimality the families $f_1,f_3,\dots,f_m$ and $f_2,f_3,\dots,f_m$ are
independent. So $f_1$ and $f_2$ are transcendental over $\Lambda$, in
particular not in $\Lambda$. Since $f_1,\dots,f_m$ are dependent, $f_1$ and
$f_2$ are dependent over $\Lambda$. By Lemma~\ref{lem:pairG} the slots of $f_1$ and
$f_2$ coincide, a contradiction.

\emph{Jets.} We prove by induction on $k$ that the family
$\{\delta^af_i:i\le k,\ a\ge0\}\cup\{f_i:i>k\}$ is independent over
$\mathcal Z$. The case $k=0$ is the scalar statement. Let $E$ be the field
generated over $\mathcal Z$ by the family with $f_k$ and its derivatives
omitted. Since $\tau\delta=D\,\delta\tau$,
\[
\tau\,\delta^af_i=D^a\,\delta^a\bigl(P_i(f_i)\bigr)=D^a\bigl(P_i'(f_i)\,
\delta^af_i+A_{i,a}\bigr),\qquad A_{i,a}\in\mathcal Z[f_i,\delta f_i,\dots,
\delta^{a-1}f_i].
\]
So $\tau E\subset E$. Applying $\tau^{-1}$ shows by induction on $a$ that
$\tau^{-1}\delta^af_i$ is algebraic over $E$. Indeed $\tau^{-1}f_i$ is a root
of $P_i^{\tau^{-1}}(X)=f_i$, and the coefficient
$(P_i')^{\tau^{-1}}(\tau^{-1}f_i)$ is not $0$. So $\tau^{-1}E$ is algebraic
over $E$, hence $\tau^{-b}E$ over $\tau^{-b+1}E$ for every $b\ge1$, and
$\Lambda=\bigcup_b\tau^{-b}E$ is an inversive field algebraic over $E$. By
the induction hypothesis $f_k$ is transcendental over $E$, hence over
$\Lambda$. By Lemma~\ref{lem:connG} the $\delta^af_k$ are independent over
$\Lambda$. Together with the independence of the generators of $E$, this is
the statement for $k$.
\end{proof}

\subsection{Different blocks}\label{sec:blocksdiff}

Let $\Omega=\Omega_{\mathfrak P/\mathcal Z}$ be the $\mathfrak P$-vector space
of Kähler differentials of $\mathfrak P$ over $\mathcal Z$, with the
universal derivation $u\mapsto du$.

\begin{lemma}\label{lem:diffcrit}
Elements $u_1,\dots,u_n\in\mathfrak P$ are algebraically independent over
$\mathcal Z$ if and only if $du_1,\dots,du_n$ are linearly independent over
$\mathfrak P$.
\end{lemma}

\begin{proof}
Suppose that $u_1,\dots,u_n$ are dependent. Take a nonzero $F\in\mathcal
Z[X_1,\dots,X_n]$ of least total degree with $F(u)=0$. Some $\partial
F/\partial X_i$ is nonzero, because the characteristic is $0$. It has smaller
degree, so it does not vanish at $u$. Then $\sum_i(\partial F/\partial
X_i)(u)\,du_i=d(F(u))=0$ is a nontrivial relation.

Conversely, let $u_1,\dots,u_n$ be independent, and extend them to a
transcendence basis $\mathcal B$ of $\mathfrak P$ over $\mathcal Z$. The field
$\mathfrak P$ is algebraic over $\mathcal Z(\mathcal B)$, and separable since
the characteristic is $0$. So each derivation $\partial/\partial b$ of
$\mathcal Z(\mathcal B)$, $b\in\mathcal B$, extends to a derivation $D_b$ of
$\mathfrak P$ over $\mathcal Z$. It induces a $\mathfrak P$-linear map
$\Omega\to\mathfrak P$ with $db'\mapsto[b=b']$ for $b'\in\mathcal B$. Hence
the $db$, $b\in\mathcal B$, are linearly independent, and so are
$du_1,\dots,du_n$.
\end{proof}

So the transcendence degree over $\mathcal Z$ of a field generated by finitely
many elements of $\mathfrak P$ is the dimension of the span of their
differentials.

An automorphism $s$ of $\mathfrak P$ with $s(\mathcal Z)=\mathcal Z$ induces
an additive bijection $s_*$ of $\Omega$ with $s_*(a\,du)=s(a)\,d(su)$. Indeed
$u\mapsto d(su)$ is a derivation of $\mathfrak P$ over $\mathcal Z$ with
values in $\Omega$, viewed as a $\mathfrak P$-module through $s$. The map
$s_*$ carries subspaces to subspaces of the same dimension, and
$(s^{-1})_*=(s_*)^{-1}$.

For a slot $(\lambda,c)$ and $k\ge0$ let $W^k_{\lambda,c}\subset\Omega$ be
the span of the $dG_{\lambda,j}(x)$ with $x\in c$ and $j\le k$, and let
$W_{\lambda,c}=\bigcup_kW^k_{\lambda,c}$. For $b\in\Q_{>0}$ and a
$\lambda$-class $c$, let $\sigma_bc$ be the class of $\sigma_b(x)$, $x\in c$.
It is well defined, because $\sigma_b$ is a field automorphism fixing $\C$,
so $x^{d^u}=\omega y^{d^v}$ implies $\sigma_b(x)^{d^u}=\omega\,
\sigma_b(y)^{d^v}$. For a fixed law the map $c\mapsto\sigma_bc$ is a bijection
of the set of classes, with inverse $c\mapsto\sigma_{1/b}c$.

\begin{lemma}\label{lem:flags}\leavevmode
\begin{enumerate}
\item[(a)] For every $x\in c$, $W^k_{\lambda,c}$ is spanned by
$dG_{\lambda,0}(x),\dots,dG_{\lambda,k}(x)$.
\item[(b)] $(\sigma_b)_*W^k_{\lambda,c}=W^k_{\lambda,\sigma_bc}$.
\item[(c)] For the slots of one block the sum of the spaces $W_{\lambda,c}$
is direct, and $\dim W^k_{\lambda,c}=k+1$.
\item[(d)] Let $\lambda=(d,t)$ and let $(\lambda,c)$ be a slot. There is
$k_0\ge1$ with $\sigma_{d^k}c=c$ for all multiples $k$ of $k_0$. If
$\lambda'=(d',t')$ is not commensurable with $\lambda$, then $\sigma_{d^k}c'\ne
c'$ for every $\lambda'$-class $c'$ and every $k\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $M_k(x)$ be the span of the $dG_{\lambda,j}(x)$ with $j\le k$. Since
$dx=0$ in $\Omega$, \eqref{eq:triang} and \eqref{eq:R2} for $j=0$ give
\[
dG_{\lambda,j}(x)\in d^jt\,G_{\lambda,0}(x^d)^{t-1}\,dG_{\lambda,j}(x^d)+
M_{j-1}(x^d)
\]
with a nonzero coefficient, where $M_{-1}=0$. So $M_k(x)=M_k(x^d)$. By
\eqref{eq:R1}, $M_k(\omega x)=M_k(x)$ for $\omega\in\mu_{H_\lambda}$. If
$x^{d^u}=\omega y^{d^v}$, then $M_k(x)=M_k(x^{d^u})=M_k(y^{d^v})=M_k(y)$.

(b) $(\sigma_b)_*dG_{\lambda,j}(x)=dG_{\lambda,j}(\sigma_bx)$, and the same
holds for $\sigma_{1/b}$.

(c) Choose in each slot an argument whose phase has order prime to $d$. By
(a), $W^k_{\lambda,c}$ is spanned by the differentials of the
$G_{\lambda,j}(x)$, $j\le k$, at this argument. By
Proposition~\ref{prop:block}, since $\delta^aG_\lambda(x)=q^aG_{\lambda,a}(x)$,
these readings are independent over $\mathcal Z$ for all slots of the block
together. Apply Lemma~\ref{lem:diffcrit}.

(d) Let $x=\xi z^q\in c$ with $\xi$ of order $n$ prime to $d$, and let $k_0$
be the order of $d$ modulo $n$. For $k_0\mid k$ one has $\sigma_{d^k}x=\xi
z^{qd^k}=x^{d^k}$, which is linked to $x$. Let $y=\eta z^r\in c'$, and suppose
that $\sigma_{d^k}y=\eta z^{rd^k}$ is $\lambda'$-linked to $y$. Comparing
exponents gives $r\,d^k\,d'^{\,u}=r\,d'^{\,v}$ for some $u,v\ge0$. So
$d^k=d'^{\,v-u}$ with $v-u\ge1$, and the laws are commensurable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:laws}]
\emph{Step 1: the sum of all $W_{\lambda,c}$, over all slots of all laws, is
direct.} For a block $\mathfrak B$ let $V_{\mathfrak B}=\bigoplus
W_{\lambda,c}$, the sum over the slots with $\lambda\in\mathfrak B$, which is
direct by Lemma~\ref{lem:flags}(c). We prove by induction on $n$ that the sum
of $V_{\mathfrak B}$ over any $n$ distinct blocks is direct. Let
$v_1+\dots+v_n=0$ with $v_i\in V_{\mathfrak B_i}$, and suppose that $v_1\ne0$.
There are a finite set $\Sigma$ of slots of $\mathfrak B_1$ and $k\ge0$ with
\[
v_1\in F:=\bigoplus_{(\lambda,c)\in\Sigma}W^k_{\lambda,c}.
\]
Let $d_0$ be a positive power of the degree $d$ of every law in $\Sigma$. By
Lemma~\ref{lem:flags}(d) there is a power $D$ of $d_0$ with $\sigma_Dc=c$ for
all $(\lambda,c)\in\Sigma$. By Lemma~\ref{lem:flags}(b), $(\sigma_D)_*F=F$.
Let $V'=V_{\mathfrak B_2}+\dots+V_{\mathfrak B_n}$. By the induction
hypothesis $V'=\bigoplus_{\iota\in\mathcal I}W_\iota$, where $\mathcal I$ is
the set of slots of the laws in $\mathfrak B_2,\dots,\mathfrak B_n$. The map
$\iota=(\lambda',c')\mapsto\sigma_D\iota=(\lambda',\sigma_Dc')$ is an
injective map of $\mathcal I$ into itself, with inverse induced by
$\sigma_{1/D}$. By Lemma~\ref{lem:flags}(b), $(\sigma_D)_*$ and its inverse
map $V'$ into itself, with $(\sigma_D)_*W_\iota=W_{\sigma_D\iota}$. By
Lemma~\ref{lem:flags}(d) the map $\iota\mapsto\sigma_D\iota$ has no finite
orbit, because no law of $\mathfrak B_2,\dots,\mathfrak B_n$ is commensurable
with a law of $\mathfrak B_1$, and every power of $D$ is a power of the
degree of a law of $\mathfrak B_1$.

The space $I=F\cap V'$ is finite-dimensional, and it contains
$v_1=-(v_2+\dots+v_n)\ne0$. Since $(\sigma_D)_*$ maps $F$ and $V'$ into
themselves and preserves dimensions, $(\sigma_D)_*I=I$. Let $\mathcal
T\subset\mathcal I$ be the set of $\iota$ such that some element of $I$ has a
nonzero component in $W_\iota$. It is nonempty, and it is finite because $I$
has a finite basis. If $v\in I$ has a nonzero component in $W_\iota$, then
$(\sigma_D)_*v\in I$ has a nonzero component in $W_{\sigma_D\iota}$. So
$\sigma_D\mathcal T\subset\mathcal T$, and $\mathcal T$ is a finite union of
finite orbits. This is a contradiction. So $v_1=0$, and the remaining
relation is trivial by the induction hypothesis.

\emph{Step 2: part (i).} Let $x_{\lambda,c}$ be the chosen arguments. By
Lemma~\ref{lem:flags}(a) and (c), the differentials
$dG_{\lambda,j}(x_{\lambda,c})$, $j\le k$, form a basis of
$W^k_{\lambda,c}$. By Step 1 the differentials of all readings
$G_{\lambda,j}(x_{\lambda,c})$, over all slots and all $j$, are linearly
independent. Part (i) follows from Lemma~\ref{lem:diffcrit}.

\emph{Step 3: part (ii).} By (i), applied to the terminals of the slots of
the list, the substitution $T_{\lambda,c,\ell}\mapsto
G_{\lambda,\ell}(x^*_{\lambda,c})$ is injective on $\mathcal
Z[T_{\lambda,c,\ell}]$. By \eqref{eq:Bs} it carries $B_s$ to the $s$-th
reading. So a polynomial $F\in\mathcal Z[Y_1,\dots,Y_S]$ vanishes at the
readings if and only if $F(B_1,\dots,B_S)=0$. For the last sentence of (ii):
values in different slots are independent by (i), applied with these values
as the chosen arguments of their slots. In one slot both values are
nonconstant polynomials over $\mathcal Z$ in the single element
$G_\lambda(x^*)$, so they are dependent.

\emph{Step 4: part (iii).} By Lemma~\ref{lem:diffcrit} the transcendence
degree is the dimension of the span of the differentials of the listed
readings. In a slot the listed readings have orders at most $k=k_{\lambda,c}$,
so their differentials lie in $W^k_{\lambda,c}$. They contain the
differentials of $G_{\lambda,0}(x),\dots,G_{\lambda,k}(x)$ at one $x$ of the
slot, which span $W^k_{\lambda,c}$ by Lemma~\ref{lem:flags}(a). By Step 1 the
span is $\bigoplus W^{k_{\lambda,c}}_{\lambda,c}$, of dimension
$\sum(k_{\lambda,c}+1)$ by Lemma~\ref{lem:flags}(c).
\end{proof}

\subsection{Remarks}\label{sec:lawsremarks}

\emph{Special cases.} For one law and the single argument $x=z$, part (i)
says that $G,\delta G,\delta^2G,\dots$ are algebraically independent over
$\mathcal Z$. By Lemma~\ref{p7:rem:3.2}, $z,G,\delta G,\delta^2G,\dots$ are
then algebraically independent over $\C$, and by
Lemma~\ref{lem:coefficients} over $\Q$. For $\xi=1$ and $j=0$, two arguments
$z^q$ and $z^{q'}$ are $\lambda$-linked if and only if $q/q'\in d^{\Z}$,
because $\omega$ must then be $1$. So the functions $G_{\lambda_i}(z^{q_i})$
are algebraically independent over $\mathcal Z$ as soon as no two entries
have the same law and $q_i/q_j$ in $d_i^{\Z}$. Over a subfield of $\mathcal
Z$, such as $\C(z)$, the ideal of relations is the contraction of the ideal
in (ii).

\emph{Comparison with polynomial Mahler functions of several bases.}
Medvedev, Nguyen and Scanlon call $f$ \emph{$p$-Mahler of non-exceptional
polynomial type} if $f(t^p)=P(f(t))$ for a polynomial $P$ over $\C(t)^{\rm
alg}$ that is not linear and not conjugate to a monomial or to $\pm$ a
Chebyshev polynomial $C_N$ \cite{MNS}. Here conjugacy may be twisted by an
automorphism $\sigma$: $P\circ L=L^\sigma\circ Q$ for a linear polynomial
$L=\alpha X+\beta$, with $L^\sigma=\sigma(\alpha)X+\sigma(\beta)$
\cite[footnote~3]{MNS}. They prove that a $p$-Mahler and a $q$-Mahler
function of non-exceptional polynomial type are algebraically independent
over $\C(t)$ when $p$ and $q$ are multiplicatively independent
\cite[Theorem~1.1]{MNS}. They also prove that such an $f$ is algebraically
independent over an algebraically closed field $K$ from any functions
$g_1,\dots,g_n$ that satisfy difference equations over $K$ for an
independent substitution \cite[Theorem~1.2]{MNS}. For Mahler functions this
applies with $K=\C(t)^{\rm alg}$, as in \cite[Section~3]{MNS}.

The function $f=G_\lambda(z^q)$ satisfies $f(z^{1/d})=f(z)^t+c$ with
$c=z^{q/d}$. So it is $1/d$-Mahler of polynomial type with $P=X^t+c$. We
check that $P$ is non-exceptional for twists by the substitutions $\sigma_r$,
$r\in\Q_{>0}$, which multiply orders by $r$ and preserve leading
coefficients. A relation $Q\circ L=L^\sigma\circ P$ gives $P\circ
L^{-1}=(L^{-1})^\sigma\circ Q$, so it suffices to exclude $P\circ
L=L^\sigma\circ Q$ with $L=\alpha X+\beta$. The only finite critical point
of $P\circ L$ is $-\beta/\alpha$, with multiplicity $t-1$. If $Q=X^t$, the
only finite critical point of $L^\sigma\circ Q$ is $0$. So $\beta=0$, and
$\alpha^tX^t+c=\sigma(\alpha)X^t$, which is impossible since $c\ne0$. If
$Q=\pm C_t$ with $t\ge3$, then $L^\sigma\circ Q$ has $t-1$ distinct finite
critical points, which is impossible. Let $Q=\pm C_2=\pm(X^2-2)$. Its finite
critical point is $0$, so $\beta=0$ and $\alpha^2X^2+c=\pm\sigma(\alpha)
(X^2-2)$. Hence $\sigma(\alpha)=\pm\alpha^2$ and $c=-2\alpha^2$. So
$\sigma(c)=-2\sigma(\alpha)^2=-2\alpha^4=-c^2/2$. With $\sigma=\sigma_r$,
comparing orders gives $r=2$, and comparing leading coefficients gives
$1=-1/2$. This is a contradiction.

Hence, for two laws whose degrees are multiplicatively independent, the
independence of $G_\lambda(z^q)$ and $G_{\lambda'}(z^{q'})$ over $\C(z)$ is
a case of \cite[Theorem~1.1]{MNS}. Independence over $\C(z)$ and over
$\mathcal Z$ are the same, since $\mathcal Z$ is algebraic over $\C(z)$. The
independence of one value from several values of laws of one block, whose
degrees are multiplicatively independent of its own, holds over
$\C(z)^{\rm alg}\supset\mathcal Z$ by \cite[Theorem~1.2]{MNS}. Both theorems need two
independent substitutions. They do not apply to arguments of one law, to
commensurable laws, or to derivatives. Theorem~\ref{thm:laws} covers these,
together with the joint independence of three or more laws and the complete
ideal of relations.

\emph{The inputs from the equation.} The proof uses the equation of
$G_\lambda$ through the rules \eqref{eq:R1} and \eqref{eq:R2},
Lemma~\ref{lem:chain}, Lemma~\ref{lem:dyn}(d), and the expansion
$G_\lambda(u)=u+u^{dt}+\cdots$ in the linkage step of
Lemma~\ref{lem:pairG} and in \eqref{eq:triang}.
\section{Triangular families}\label{p7:sec:7.5}

This section proves parts (a)--(d) of Theorem~\ref{thm:families}. Each
family is a triangular tower over $\mathcal Z$ or over the base $\Lambda_U$
generated by the jets of $U$. For each one we check the finitely many
conditions of Theorems~\ref{p7:thm:B} and~\ref{thm:jets} and of the results
of Sections~\ref{p7:sec:7.2}--\ref{p7:sec:7.3}.

\subsection*{Notation}
Throughout this section $d\ge2$, $\sigma$ is the substitution $g(z)\mapsto g(z^d)$, and $\delta=z\,d/dz$.
The fields $\Puis$ and $\Zalg$, bases, the operator $\tau\in\{\sigma,\sigma^{-1}\}$ and jet solutions are as in Sections~\ref{p7:sec:7.1} and~\ref{p7:sec:7.4}.
Put
\[
U=\sum_{k\ge0}z^{d^k},\qquad U_a=\delta^aU,\qquad\text{so that}\qquad U_a=z+d^a\cdot\sigma U_a .
\]
Let $t\ge2$.
The series $W_c\in\Z_{\ge0}[[z,c]]$ is the unique solution without constant term of
\[
W_c=U+c+(\sigma W_c)^t ,
\]
where $\sigma$ acts on $z$ only.
It exists and is unique because the coefficient of $z^ic^j$ on the right involves only coefficients of lower index, since $W_c$ has no constant term and $t\ge2$.
Put $W=W_0$ and $V_i=\partial_c^iW_c|_{c=0}$.
The series $K_c$ is defined in Lemma~\ref{p7:lem:K1.1}.
Unless stated otherwise $\tau=\sigma^{-1}$.
Then $\tau U_a=z^{1/d}+d^aU_a$.

\subsection{The jets of \texorpdfstring{$U$}{U}}\label{p7:sec:5.1}

The functions $U_a$ are the simplest fibers of the section.
They are affine, with constant multipliers, and the decoupled case of the affine theory decides them completely.
We first prove Theorem~\ref{thm:families}(a): the functions $z,U_0,\dots,U_m$ are algebraically independent over $\C$ for every $m$, and $\Lambda_U=\Zalg(U_a:a\ge0)$ is a base.

\begin{proof}[Proof of Theorem~\ref{thm:families}\textup{(a)}]
\emph{Independence.} With $\tau=\sigma^{-1}$ the $U_a$ satisfy $\tau U_a=d^aU_a+z^{1/d}$.
So they are decoupled affine fibers over the base $\Zalg$, with pairwise distinct multipliers $d^a$ and the inhomogeneous terms $c_a=z^{1/d}$.
By Proposition~\ref{p7:prop:3.7} they are algebraically dependent over $\Zalg$ if and only if, for some $a$, there is $h\in\Zalg$ with $\tau h-d^ah=z^{1/d}$.
Write $h=R(z^{1/n})$ with $R$ a rational function, and put $s=z^{1/(nd)}$.
The equation reads
\[
R(s)-d^aR(s^d)=s^n .
\]
A pole $p\notin\{0,\infty\}$ of $R$ gives poles of $R(s^d)$, hence of $R$, at all $d$-th roots of $p$.
Repeating this gives infinitely many poles.
So $R=\sum r_ks^k$ is a Laurent polynomial, and
\[
r_k=d^a\,r_{k/d}+[k=n],
\]
where $r_{k/d}:=0$ if $d\nmid k$.
Suppose that $r_k\ne0$ for some $k\ne0$, and let $k$ be such an index with least $|k|$.
Then $r_{k/d}=0$, so $k=n$.
But then $r_{dn}=d^ar_n\ne0$, $r_{d^2n}\ne0$, and so on.
This gives infinitely many nonzero terms.
If $r_k=0$ for all $k\ne0$, the identity at $k=n$ fails.
So no $h$ exists, and $U_0,\dots,U_m$ are algebraically independent over $\Zalg$.
Since $\Zalg$ is algebraic over $\C(z)$, the functions $z,U_0,\dots,U_m$ are algebraically independent over $\C$.

\emph{The base.} Put $\Lambda_{(a)}:=\Zalg(U_0,\dots,U_a)$ and $\Lambda_{(-1)}:=\Zalg$.
Each step $\tau y=d^ay+z^{1/d}$ over $\Lambda_{(a-1)}$ is a M\"obius fiber with the invariant point $\infty$.
It is of affine type.
Indeed, a second invariant point would be a point $p\in\Lambda_{(a-1)}$ with $\tau p=d^ap+z^{1/d}$, by Lemma~\ref{p7:lem:2.4}(a).
Then $\tau(U_a-p)=d^a(U_a-p)$, so $U_a-p\in\C$ by Lemma~\ref{p7:lem:C}, against the independence just proved.
By the independence and Theorem~\ref{p7:thm:B}(a), $U_a$ does not lie in the $\tau$-closure of $\Lambda_{(a-1)}$.
By Theorem~\ref{p7:thm:B}(b), inductively in $a$, each $\Lambda_{(a)}=\Lambda_{(a-1)}(U_a)$ is a base.
The field $\Lambda_U$ is the union of the increasing chain of the $\Lambda_{(a)}$.
It is $\tau$-closed by Lemma~\ref{p7:lem:1.4}, and so it is a base.
\end{proof}

The affine fiber of Section~\ref{p7:sec:7.5.9} uses the following consequence.

\begin{lemma}\label{p7:prop:5.1}
Let $B\subset\N$ be finite and $a\notin B$. There is no $s\in\C(z)(U_b:b\in B)$ with $s=z+d^a\cdot\sigma s$.
\end{lemma}

This statement is called $(S_B)$.

\begin{proof}
Suppose such an $s$ exists.
Then $U_a-s=d^a\cdot\sigma(U_a-s)$.
By Lemma~\ref{p7:lem:C}, $U_a-s\in\C$.
So $U_a$ is algebraic over $\C(z)(U_b:b\in B)$, against Theorem~\ref{thm:families}(a).
\end{proof}

\subsection{The function \texorpdfstring{$W$}{W}}\label{p7:sec:5.2}

The first nonlinear fiber is $W$.
Over $\Lambda_U$ it is unicritical with nonzero constant term, and a valuation shows that it does not lie in the base.

\begin{proposition}\label{p7:prop:5.2}
Let $d,t\ge2$.
Then $W\notin\Lambda_U$.
For every $m\ge0$, $W$ is transcendental over $\C(z,U_0,\dots,U_m)$.
The fiber of $W$ over $\Lambda_U$ is generic, and $\Lambda_U\langle W\rangle$ is a base.
\end{proposition}

\begin{proof}
The equation $W=U+(\sigma W)^t$ reads $\tau W=\tau U+W^t$.
This is a unicritical fiber over $\Lambda_U$ with $a=\tau U=z^{1/d}+U\ne0$ and $b=1$.
Let $v$ be minus the total degree in the $U_a$ on $\Lambda_U=\Zalg(U_a:a\ge0)$.
The field $\Lambda_U$ is a rational function field over $\Zalg$ in the $U_a$ by Theorem~\ref{thm:families}(a).
The operator $\tau$ acts on the $U_a$ by an invertible affine substitution, so $v\circ\tau=v$.
Moreover $v(a)=-1$, $v(b)=0$, and $t\nmid1$.
By Lemma~\ref{p7:lem:3.3}, $W\notin\Lambda_U$.
By Theorem~\ref{p7:thm:B}(a), with Proposition~\ref{p7:prop:2.1} over the base $\Lambda_U$, the function $W$ is transcendental over $\Lambda_U$, hence over $\C(z,U_0,\dots,U_m)$ for every $m$.
Since $a\ne0$, the fiber is not of type~(P).
By Theorem~\ref{p7:thm:2.5}, $\Lambda_U\langle W\rangle$ is a base.
\end{proof}

\subsection{The mixed derivatives of \texorpdfstring{$W$}{W}}\label{p7:sec:5.3}

The mixed derivatives of $W_c$ in $z$ and in the parameter $c$ are coded by jets.
The next paragraphs set up the identity that makes them a jet solution of the fiber of $W$.

\subsubsection*{The jet identity}

For a finite down-closed $I\ne\emptyset$ in $\N^2$ let $\mathfrak a_I\subset\C[\varepsilon,c]$ be the span of the monomials $\varepsilon^ac^i$ with $(a,i)\notin I$.
It is an ideal, and $\Jet_I=\C[\varepsilon,c]/\mathfrak a_I$ is a local algebra of dimension $|I|$ with nilpotent maximal ideal.
A jet with coefficients in a commutative $\Q$-algebra $A$ is an element
\[
g=\sum_{(a,i)\in I}g_{a,i}\,\frac{\varepsilon^ac^i}{a!\,i!}\in\Jet_I\otimes A .
\]
Write $[g]_{a,i}=g_{a,i}$.
Let $S$ be the algebra automorphism $\varepsilon\mapsto d\varepsilon$, $c\mapsto c$ of $\Jet_I$.
So $[Sg]_{a,i}=d^ag_{a,i}$.
If $g_{0,0}=1$ and $\beta\in\Q$, then $g^\beta$ is the binomial series in the nilpotent element $g-1$.
It satisfies $g^\beta g^{\beta'}=g^{\beta+\beta'}$ and $(g^\beta)^p=g^{\beta p}$ for integers $p$.
For a derivation $D$ of $A$, applied coefficientwise, $D(g^\beta)=\beta\,g^{\beta-1}\,Dg$.

\emph{The transport.} Put
\[
X=\sum_{(a,i)\in I}X_{a,i}\,\frac{\varepsilon^ac^i}{a!\,i!},\qquad u=\sum_aU_a\,\frac{\varepsilon^a}{a!},
\]
jets with coefficients in $\C[[z]]$, where $X_{a,i}=\delta^a\partial_c^iW_c|_{c=0}$.
By Taylor's formula $f(ze^\varepsilon)=\sum_a\delta^af\cdot\varepsilon^a/a!$, and since $\delta$ and $\partial_c$ commute, $X$ and $u$ are the images in $\Jet_I\otimes\C[[z]]$ of the series $W_c(ze^\varepsilon)$ and $U(ze^\varepsilon)$.
Substituting $z\mapsto ze^\varepsilon$ in $W_c=U+c+(\sigma W_c)^t$ gives $W_c(ze^\varepsilon)=U(ze^\varepsilon)+c+W_c(z^de^{d\varepsilon})^t$, that is,
\begin{equation}\label{p7:eq:W1.1}
X=u+c+(S\sigma X)^t\qquad\text{in }\Jet_I\otimes\C[[z]].
\end{equation}
Here $\sigma$ acts on the coefficients, and $c$ denotes the class of $c$, which is zero if $(0,1)\notin I$.
In coordinates, for $Y\in\Jet_I\otimes A$ put $\Phi_u(Y)=u+c+(SY)^t$.
Then
\begin{equation}\label{p7:eq:W1.2}
\begin{aligned}
[\Phi_u(Y)]_{0,0}&=u_0+Y_{0,0}^t,\\
[\Phi_u(Y)]_{a,i}&=r_{a,i}+d^a\,t\,Y_{0,0}^{t-1}\,Y_{a,i}+B_{a,i}\qquad\text{for }(a,i)\ne(0,0),
\end{aligned}
\end{equation}
with $r_{a,0}=u_a$, $r_{0,1}=1$ and $r_{a,i}=0$ otherwise.
Here $B_{a,i}$ is an integer polynomial in the $Y_{a',i'}$ with $(a',i')\le(a,i)$ componentwise and $(a',i')\ne(a,i)$.
Indeed, the coefficient of $\varepsilon^ac^i$ in a product of $t$ jets is a sum of products of $t$ coefficients whose indices add up to $(a,i)$.
In each such product either one index is $(a,i)$ and the others are $(0,0)$, or all indices are strictly smaller than $(a,i)$.

We now prove Theorem~\ref{thm:families}(b): the functions $z$, $\delta^aU$ and $\delta^a\partial_c^iW_c|_{c=0}$, for all $a,i\ge0$, are algebraically independent over $\C$.

\begin{proof}[Proof of Theorem~\ref{thm:families}\textup{(b)}]
Apply $\tau$ to the coefficients of~\eqref{p7:eq:W1.1} and then $S^{-1}$.
Since $S$ fixes $c$, this gives
\[
\tau X=\Theta(\mathbf a+X^t),\qquad \kappa=d,\qquad \mathbf a=S^{-1}\tau u+c\in\Jet_I\otimes\Lambda_U,\qquad \mathbf b=1 .
\]
Here $\Theta=S$ is the automorphism $\varepsilon\mapsto\kappa\varepsilon$ of Section~\ref{p7:sec:7.4}.
The coefficients are $[\mathbf a]_0=\tau U$, $a_{(1,0)}=d^{-1}\tau U_1$, $a_{(0,1)}=1$ and $b_l=0$.
So $X$ is a jet solution, in the sense of~\eqref{p7:eq:4.1}, for the generic unicritical fiber of Proposition~\ref{p7:prop:5.2}.
Condition (Conn) holds by Proposition~\ref{p7:prop:4.4}(a).
For (FO$_l$) use Proposition~\ref{p7:prop:4.4}(c).
A solution would give $\ell\in\Lambda_U$ with $\tau(\ell)\cdot b=\lambda_l(t\cdot b\cdot\ell+b_l)$.
With $b=1$ and $b_l=0$ this is $\tau\ell=\lambda_lt\cdot\ell$, and $\lambda_lt\in\{dt,t\}$ is not $1$.
Hence $\ell=0$ by Lemma~\ref{p7:lem:C}.
Then $\tau(\ell)\cdot a=\lambda_la_l$ gives $a_l=0$.
But $a_{(1,0)}=\tau U_1/d\ne0$ and $a_{(0,1)}=1$.
So both conditions (FO$_{(1,0)}$) and (FO$_{(0,1)}$) hold.
The function $W$ is transcendental over $\Lambda_U$ by Proposition~\ref{p7:prop:5.2} and Proposition~\ref{p7:prop:2.1}.
Theorem~\ref{thm:jets}(a) shows that the $X_{a,i}$ are algebraically independent over $\Lambda_U$.
Together with Theorem~\ref{thm:families}(a) this gives the statement.
\end{proof}

The proof uses three facts about the fiber: its constant term $a$ is nonzero, $W$ is transcendental, and the first-order jets $a_l$ of the constant term are nonzero.

\subsection{The M\"obius fiber}\label{p7:sec:7.5.4a}\label{p7:sec:5.4}

The fiber $K$ has degree one.
For a M\"obius fiber the criterion asks for two inputs.
The first is that the fiber has no finite invariant set, the type (G0) of Section~\ref{p7:sec:7.1}.
The second is that the first-order equations (FO$_l$) have no solution.
For $K$ both reduce, through the $(z-1)$-adic valuation of $\C(z,U_0,\dots,U_m)$, to statements over the residue field, where $\sigma$ becomes an explicit automorphism.
In this subsection $\tau=\sigma$.
The letters $F$, $\Omega$ and $k_1$ are local to the subsection, and $K$ denotes the M\"obius fiber.

\emph{The equation.} Consider
\begin{equation}\label{p7:eq:K0.1}
K_c\cdot(1+\sigma K_c)=U+c ,
\end{equation}
where $\sigma$ acts on $z$ only and $K_c\in(z,c)\cdot\Z[[z,c]]$.
Put $K=K_0$ and $K^{(i)}=\partial_c^iK_c|_{c=0}$.

\begin{lemma}\label{p7:lem:K1.1}
Equation~\eqref{p7:eq:K0.1} has exactly one solution in $\mathfrak n=(z,c)\cdot\Z[[z,c]]$.
For it, $K=K_0=z+\cdots$, so $K\ne0$.
\end{lemma}

\begin{proof}
For $f\in\mathfrak n$ put $\Theta(f)=(U+c)/(1+\sigma f)$.
It lies in $\mathfrak n$, by the geometric series and because $U+c\in\mathfrak n$.
If $f\equiv g\bmod\mathfrak n^r$, then $\sigma f\equiv\sigma g\bmod\mathfrak n^r$ and $\Theta(f)\equiv\Theta(g)\bmod\mathfrak n^{r+1}$.
So $\Theta$ has a unique fixed point.
\end{proof}

\emph{Jets.} As in Section~\ref{p7:sec:5.3}, for a finite down-closed $I\subset\N^2$ (componentwise order, $0=(0,0)\in I$) let $\Jet_I=\C[\varepsilon,c]/(\varepsilon^ac^i:(a,i)\notin I)$.
A jet with coefficients in $A$ is $g=\sum_{j\in I}g_j\,\varepsilon^ac^i/(a!\,i!)$ with $j=(a,i)$, and $[g]_j=g_j$.
The automorphism $S$ is $\varepsilon\mapsto d\varepsilon$, so $[Sg]_j=d^{a_j}g_j$.
Products are $[gh]_j=\sum_{k+l=j}C(j;k,l)\,g_kh_l$ with $C(j;k,l)=\binom{a_j}{a_k}\binom{i_j}{i_k}$.
Write $|j|=a_j+i_j$.
The basic indices are $l=(1,0)$ and $l=(0,1)$.

\emph{The transport.} Let $X=\sum X_j\,\varepsilon^ac^i/(a!\,i!)$ and $u=\sum_aU_a\,\varepsilon^a/a!$ be the images of $K_c(ze^\varepsilon)$ and $U(ze^\varepsilon)$.
Substituting $z\mapsto ze^\varepsilon$ in~\eqref{p7:eq:K0.1} gives
\begin{equation}\label{p7:eq:K1.1}
X\cdot(1+S\sigma X)=u+c\qquad\text{in }\Jet_I\otimes\C[[z]].
\end{equation}
Put $r_{(a,0)}=U_a$, $r_{(0,1)}=1$ and $r_j=0$ otherwise.
In coordinates~\eqref{p7:eq:K1.1} reads
\begin{equation}\label{p7:eq:K1.2}
X_j\cdot(1+\sigma K)+{\sum}'\,C(j;k,l)\cdot X_k\cdot d^{a_l}\cdot\sigma X_l+d^{a_j}\cdot K\cdot\sigma X_j=r_j ,
\end{equation}
where $\sum'$ runs over $k+l=j$ with $k\ne0$ and $l\ne0$.
For $j=0$ this is $K(1+\sigma K)=U$.
Since $K\ne0$, $1+\sigma K=U/K$, and~\eqref{p7:eq:K1.2} becomes
\begin{equation}\label{p7:eq:K1.3}
\begin{gathered}
\sigma K=\frac UK-1,\qquad X_j=\alpha_j+\beta_j\cdot\sigma X_j,\qquad \beta_j=d^{a_j}\beta,\quad \beta=-\frac{K^2}U,\\
\alpha_j=\frac KU\Bigl(r_j-{\sum}'\,C(j;k,l)\,X_k\,d^{a_l}\,\sigma X_l\Bigr).
\end{gathered}
\end{equation}
For a basic $l$, $\alpha_l=\iota_l\cdot K/U$ with $\iota_{(1,0)}=U_1$ and $\iota_{(0,1)}=1$.

\emph{Fields.} Fix $m$ and put $F=F_m=\C(z,U_0,\dots,U_m)\subset\C((z))$.
By Theorem~\ref{thm:families}(a), $z,U_0,\dots,U_m$ are algebraically independent, so $F$ is a rational function field.
It satisfies $\sigma F\subset F$, with $\sigma U_a=(U_a-z)/d^a$.
Extend $\sigma$ to the algebraically closed field $\Puis$ by $z^{1/n}\mapsto z^{d/n}$.
Let $\Omega$ be the algebraic closure of $F$ in $\Puis$.
Then $\sigma\Omega\subset\Omega$.
Lemma~\ref{p7:lem:C} holds for $\tau=\sigma$: if $g\in\Puis$, $\lambda\in\C^\times$ and $g=\lambda\cdot\sigma g$, then $g\in\C$, and $g=0$ unless $\lambda=1$.

\subsubsection*{Absence of finite invariant sets}

Let $v_1$ be the $(z-1)$-adic valuation of $F=\C(U_0,\dots,U_m)(z)$.
Let $O_1$ be its valuation ring and $k_1=\C(u_0,\dots,u_m)$ its residue field, where $u_a$ is the class of $U_a$.
The map $\sigma$ sends $\C[z,U_0,\dots,U_m]$ into itself, and $\sigma(z-1)=(z-1)\cdot\varepsilon$ with $\varepsilon\equiv d\bmod(z-1)$.
For $f\in\C[z,U]$ not divisible by $z-1$ the class of $\sigma f$ is $f(1,T(u))\ne0$, where
\[
T(u_0,u_1,\dots,u_m)=\Bigl(u_0-1,\ \frac{u_1-1}d,\ \dots,\ \frac{u_m-1}{d^m}\Bigr).
\]
So $v_1\circ\sigma=v_1$ and $\sigma O_1\subset O_1$, and $\sigma$ induces on $k_1$ the automorphism $T^*\colon f\mapsto f\circ T$.
With $\tilde u_a=u_a+1/(d^a-1)$ for $a\ge1$ one has $T^*u_0=u_0-1$ and $T^*\tilde u_a=d^{-a}\tilde u_a$.
Put $k_0=\C(\tilde u_1,\dots,\tilde u_m)$ and $\theta=T^*|_{k_0}$.
Then $k_1=k_0(u_0)$.

\begin{lemma}\label{p7:lem:K2.2}
If $g\in k_0$, $N$ is a nonzero integer and $g-\theta^Ng=c\in\C$, then $c=0$.
\end{lemma}

\begin{proof}
The field $k_0$ embeds in the iterated Laurent series field $\C((\tilde u_1))\cdots((\tilde u_m))$, compatibly with $\theta$, which multiplies each monomial by a scalar.
The coefficient of $\tilde u^0$ in $g-\theta^Ng$ is $0$.
\end{proof}

\begin{lemma}\label{p7:lem:K2.3}
If $h\in\C[u_0,\tilde u]$ is irreducible and $h\circ T^N=c\cdot h$ with $N\ge1$ and $c\in\C^\times$, then $h\in\C[\tilde u]$.
\end{lemma}

\begin{proof}
Write $h=\sum_{k\le p}h_k(\tilde u)\,u_0^k$ with $h_p\ne0$.
Then $h\circ T^N=\sum\theta^N(h_k)\cdot(u_0-N)^k$.
In degree $p$ this gives $\theta^Nh_p=c\cdot h_p$.
In degree $p-1$ it gives $\theta^Nh_{p-1}-pN\cdot\theta^Nh_p=c\cdot h_{p-1}$.
Take a monomial $\tilde u^\gamma$ of $h_p$.
The map $\theta^N$ multiplies it by a scalar $e_\gamma$, and $e_\gamma=c$.
The coefficients of $\tilde u^\gamma$ in the second identity give $e_\gamma h_{p-1,\gamma}-pN\,e_\gamma h_{p,\gamma}=c\,h_{p-1,\gamma}$.
So $pN\,c\,h_{p,\gamma}=0$, and $p=0$.
\end{proof}

The next lemma is the core of the argument.
It is purely algebraic: $F$ is treated as the abstract rational function field $\C(z,U_0,\dots,U_m)$, $v_1$ is defined on it algebraically, and no analytic behavior of $U$ at $z=1$ is used.

\begin{lemma}[reduced chain lemma]\label{p7:lem:K2.4}
There is no system $(n';l_t,\bar\sigma_t,r_t)_{t\in\Z/n'}$ with $n'\ge1$, where $l_t$ is a finite extension field of $k_1$, $\bar\sigma_t\colon l_{t+1}\to l_t$ is a field isomorphism extending $T^*$, and $r_t\in\PP^1(l_t)$, such that
\[
\bar\sigma_t(r_{t+1})=\frac{u_0}{r_t}-1\qquad\text{for all }t,
\]
with the conventions $u_0/0-1=\infty$ and $u_0/\infty-1=-1$.
\end{lemma}

\begin{proof}
\emph{Step 1: $l_t=k_t(u_0)$, where $k_t$ is the algebraic closure of $k_0$ in $l_t$.}
Call an irreducible $h\in\C[u]$ ramified in $l_t$ if the discrete valuation ring $\C[u]_{(h)}$ has an extension to $l_t$ with ramification index greater than $1$.
The set $D_t$ of these $h$, up to scalars, is finite.
Since $\bar\sigma_t$ is an isomorphism over $T^*$, $h\in D_{t+1}$ if and only if $h\circ T\in D_t$.
Going round the cycle, $h\mapsto h\circ T^{n'}$ permutes the finite set $D_0$.
So each $h\in D_0$ satisfies $h\circ T^N=c\cdot h$ for some $N\ge1$, and $h\in\C[\tilde u]$ by Lemma~\ref{p7:lem:K2.3}.
The same holds for every $D_t$.
The places of the function field $k_0(u_0)/k_0$ other than $\infty$ are the irreducible $h\in\C[u]$ of positive degree in $u_0$, with the same valuation rings.
So $l_t/k_0(u_0)$ is unramified at all finite places.
So is $l_t/k_t(u_0)$, since ramification indices multiply.
The field $l_t$ is a function field of one variable with exact constant field $k_t$, of some genus $g\ge0$.
Put $N_t=[l_t:k_t(u_0)]$.
The Riemann--Hurwitz formula in characteristic $0$ \cite[Theorem~3.4.13]{Stichtenoth09} gives $2g-2=-2N_t+\deg\mathrm{Diff}$, where $\mathrm{Diff}$ is supported above $\infty$ and $\deg\mathrm{Diff}=\sum_{Q\mid\infty}(e_Q-1)\deg Q\le N_t-1$.
So $-2\le-N_t-1$, and $N_t=1$.
Consequently $\bar\sigma_t$ maps $k_{t+1}$ isomorphically onto $k_t$, extending $\theta$, and maps $u_0$ to $u_0-1$.
It preserves degrees in $u_0$ and maps leading coefficients to leading coefficients.

\emph{Step 2: the degree chain.}
Let $b_t=\deg_{u_0}r_t\in\Z\cup\{\pm\infty\}$, with $\deg0=-\infty$ and $\deg\infty=+\infty$.
When $b_t$ is finite, let $c_t\in k_t^\times$ be the leading coefficient, so that $r_t=c_tu_0^{b_t}(1+O(1/u_0))$.
The relation is $r_t=u_0/(1+\bar\sigma_tr_{t+1})$.
Hence:
\begin{enumerate}
\item[(i)] if $b_{t+1}\ge2$ or $b_{t+1}=+\infty$, then $b_t=1-b_{t+1}<0$.
\item[(ii)] if $b_{t+1}=1$, then $b_t=0$ and $c_t=1/\bar\sigma(c_{t+1})$.
\item[(iii)] if $b_{t+1}<0$, then $b_t=1$ and $c_t=1$.
\item[(iv)] if $b_{t+1}=0$ and $c_{t+1}\ne-1$, then $b_t=1$ and $c_t=1/(1+\bar\sigma c_{t+1})$.
\item[(v)] if $b_{t+1}=0$ and $c_{t+1}=-1$, then $b_t\ge2$ or $b_t=+\infty$.
\end{enumerate}
Suppose that some $b_t\notin\{0,1\}$.
By~(i) some $b_j$ is negative.
Going backwards from $j$: $b_{j-1}=1$ and $c_{j-1}=1$ by~(iii), $b_{j-2}=0$ and $c_{j-2}=1$ by~(ii), $b_{j-3}=1$ and $c_{j-3}=1/2$ by~(iv), $b_{j-4}=0$ and $c_{j-4}=2$, and so on.
The degrees alternate between $1$ and $0$ with $c=1/q$ and $c=q$ for $q=1,2,3,\dots$, since rational constants are fixed by $\bar\sigma$.
Case~(v) never occurs, and no $b$ is negative again.
This contradicts periodicity.
So all $b_t$ lie in $\{0,1\}$.
By~(ii) and~(iv) they alternate, and $n'$ is even.
For $b_{t+2}=0$ one gets $c_t=1/\bar\sigma(c_{t+1})=1+\bar\sigma\bar\sigma(c_{t+2})$.
Going round the cycle, $c_t=n'/2+\Theta(c_t)$, where $\Theta$ is an automorphism of $k_t$ extending $\theta^{n'}$.
Take the trace to $k_0$.
The element $g=\mathrm{Tr}(c_t)$ satisfies $g-\theta^{n'}g=[k_t:k_0]\cdot n'/2\ne0$, against Lemma~\ref{p7:lem:K2.2}.
\end{proof}

\begin{proposition}[no invariant finite set]\label{p7:prop:K2.5}
Let $\mu(x)=U/x-1$ on $\PP^1(\Omega)$.
There is no finite nonempty $P\subset\PP^1(\Omega)$ with $\mu(P)=\sigma(P)$.
Likewise, for every automorphism $\bar\sigma$ of an algebraic closure $\bar k_1$ of $k_1$ extending $T^*$, there is no finite nonempty $\bar P\subset\PP^1(\bar k_1)$ with $\bar\mu(\bar P)=\bar\sigma(\bar P)$, where $\bar\mu(x)=u_0/x-1$.
\end{proposition}

This property is called (A$^*$) below.

\begin{proof}
Let $P$ be such a set.
The map $\pi=\sigma^{-1}\circ\mu$ is a bijection of $P$.
Take a cycle $p_0,p_1,\dots,p_n=p_0$ with $\sigma(p_{t+1})=\mu(p_t)$.
The field $L=F(P)$ is a finite extension of $F$ with $\sigma L=\sigma F(\mu(P))\subset L$.
The set of extensions of $v_1$ to $L$ is finite, and $w\mapsto w\circ\sigma$ maps it to itself because $v_1\circ\sigma=v_1$.
So there is $w_0$ with $w_0\circ\sigma^N=w_0$ for some $N\ge1$.
Put $w_t=w_0\circ\sigma^t$ and let $l_t$ be the residue field of $w_t$, a finite extension of $k_1$.
The map $\sigma$ sends the valuation ring of $w_{t+1}$ into that of $w_t$.
So it induces an embedding $\bar\sigma_t\colon l_{t+1}\to l_t$ extending $T^*$.
Then $[l_{t+1}:k_1]\le[l_t:k_1]$.
Since the sequence is periodic, with period $nN$, all these degrees are equal and the $\bar\sigma_t$ are isomorphisms.
Let $r_t\in\PP^1(l_t)$ be the reduction of $p_t$ at $w_t$.
Reduction commutes with $\sigma$, that is, $\mathrm{red}_t(\sigma p)=\bar\sigma_t(\mathrm{red}_{t+1}p)$.
It also commutes with $\mu$, whose matrix $\left(\begin{smallmatrix}-1&U\\1&0\end{smallmatrix}\right)$ has entries in $O_1$ and determinant $-U$, a unit.
So $\bar\sigma_t(r_{t+1})=u_0/r_t-1$, with period $nN$.
This contradicts Lemma~\ref{p7:lem:K2.4}.

For $\bar P$: the field $l=k_1(\bar P)$ is finite over $k_1$ with $\bar\sigma l\subset l$, hence $\bar\sigma l=l$.
A cycle of $\bar P$ gives a system as in Lemma~\ref{p7:lem:K2.4} with all $l_t=l$.
\end{proof}

\begin{corollary}\label{p7:cor:K2.6}
For every $d\ge2$ and $m\ge0$, $K$ is transcendental over $\C(z,U_0,\dots,U_m)$.
\end{corollary}

\begin{proof}
Otherwise $P=\{K\}\subset\PP^1(\Omega)$ satisfies $\mu(P)=\sigma(P)$ by~\eqref{p7:eq:K1.3}.
This contradicts Proposition~\ref{p7:prop:K2.5}.
\end{proof}

\subsubsection*{Tensors and connections}

In the rest of this subsection a \emph{base datum} is one of $(F,\sigma,w=U,\Omega)$ or $(k_1,T^*,w=u_0,\bar k_1)$, the latter with a chosen extension $\bar\sigma$.
For a base datum put $\mu(x)=w/x-1$ and $b=-x^2/w=1/\mu'(x)$.
Let $\sigma_0$ be the endomorphism of the rational function field in $x$ that extends $\sigma$ and satisfies $\sigma_0(x)=\mu(x)$.
So $\sigma_0r=r^\sigma\circ\mu$, where $r^\sigma$ is $r$ with $\sigma$ applied to the coefficients.
By Proposition~\ref{p7:prop:K2.5} both base data have property (A$^*$).

\begin{lemma}\label{p7:lem:K3.1}
For a nonzero rational function $r$ in $x$, $n\in\Z$ and $p\in\PP^1(\Omega)$ put $o_n(r;p)=\ord_pr$ for finite $p$ and $o_n(r;\infty)=\ord_\infty r+2n$.
Then $\sum_po_n(r;p)=2n$, $o_n(r^\sigma;\sigma q)=o_n(r;q)$, and
\[
o_n(b^n\cdot\sigma_0r;p)=o_n(r^\sigma;\mu(p))\qquad\text{for every }p\in\PP^1(\Omega).
\]
\end{lemma}

Here $o_n$ is the order of the tensor $r\cdot(\partial/\partial x)^{\otimes n}$.
The identity says that $b^n\sigma_0r\cdot\partial^n$ is the pull-back of $r^\sigma\cdot\partial^n$ by $\mu$.

\begin{proof}
For $p\ne0,\infty$: $\mu(p)$ is finite, $\mu-\mu(p)$ is a local parameter at $p$, and $b$ is a unit at $p$.
For $p=0$: $\mu(0)=\infty$, $1/\mu=x/(w-x)$ is a local parameter, and $\ord_0b^n=2n$.
So the order is $\ord_\infty r^\sigma+2n$.
For $p=\infty$: $\mu(\infty)=-1$, $\mu+1=w/x$ is a local parameter, and $\ord_\infty b^n=-2n$.
So $o_n=(-2n+\ord_{-1}r^\sigma)+2n$.
\end{proof}

\begin{corollary}\label{p7:cor:K3.2}
If $r$ is rational in $x$ over the base field, $\lambda\in\C^\times$, $n\ne0$ and $r=\lambda\cdot b^n\cdot\sigma_0r$, then $r=0$.
\end{corollary}

\begin{proof}
If $r\ne0$, the set $P=\{p:o_n(r;p)\ne0\}$ is finite and nonempty, since the sum is $2n\ne0$.
By Lemma~\ref{p7:lem:K3.1}, $p\in P$ if and only if $\mu(p)\in\sigma(P)$.
So $\mu(P)=\sigma(P)$, against (A$^*$).
\end{proof}

\begin{lemma}[no invariant affine connection]\label{p7:lem:K3.3}
There is no $r$ rational in $x$ over the base field with $r=2/x+b^{-1}\cdot\sigma_0r$.
\end{lemma}

\begin{proof}
Since $b^{-1}=\mu'$, the equation says $r\,dx=2\,dx/x+\mu^*(r^\sigma dx)$.
Residues are invariant under the automorphism $\mu$ of $\PP^1$.
Put $\rho(r;p)=\Res_p(r\,dx)$ for finite $p$ and $\rho(r;\infty)=\Res_\infty(r\,dx)+2$.
For $p\ne0,\infty$: $\rho(r;p)=\rho(r^\sigma;\mu(p))$.
For $p=0$: $\rho(r;0)=2+\Res_\infty(r^\sigma dx)=\rho(r^\sigma;\infty)$.
For $p=\infty$: $\rho(r;\infty)=(-2+\Res_{-1}(r^\sigma dx))+2=\rho(r^\sigma;-1)$.
Also $\rho(r^\sigma;\sigma q)=\sigma(\rho(r;q))$, and $\sum_p\rho(r;p)=2$.
So the support $P$ of $\rho(r;\cdot)$ is finite and nonempty, and $\mu(P)=\sigma(P)$, against (A$^*$).
\end{proof}

\subsubsection*{First order}

It remains to exclude solutions of the equations (FO$_l$) for the fiber of $K$.

\begin{lemma}\label{p7:lem:K4.1}
Let $l$ be basic and let $s$ be rational in $x$ over $F$ with $s=a_l+b_l\cdot\sigma_0s$, where $a_l=\iota_lx/U$ and $b_l=d^{l_1}b$, $l_1$ the first coordinate of $l$.
Then $s$ is a polynomial in $x$ of degree at most $2$.
\end{lemma}

\begin{proof}
One has $o_1(a_l;p)\ge0$ for all $p$, the value at $\infty$ being $-1+2$.
Let $P=\{p:o_1(s;p)<0\}$.
By Lemma~\ref{p7:lem:K3.1}, $o_1(s-a_l;p)=o_1(s^\sigma;\mu(p))$.
If $p\in P$, then $o_1(s-a_l;p)=o_1(s;p)<0$, so $\mu(p)\in\sigma(P)$.
If $\mu(p)\in\sigma(P)$, then $o_1(s-a_l;p)<0$, so $o_1(s;p)<0$.
Hence $\mu(P)=\sigma(P)$, and $P=\emptyset$ by (A$^*$).
So $s$ has no finite pole and $\ord_\infty s\ge-2$.
\end{proof}

Write $s=a+b\cdot x+c\cdot x^2$ with $a,b,c\in F$.
The equation $s=\iota\cdot x/U+\lambda\cdot b(x)\cdot\sigma_0s$, with $\iota=\iota_l$ and $\lambda=d^{l_1}$, is equivalent, by comparing coefficients and using $\sigma_0x=(U-x)/x$, to
\begin{equation}\label{p7:eq:K4.1}
a=-\lambda\cdot U\cdot\sigma c,\qquad b=\frac\iota U-\lambda\cdot\sigma b+2\lambda\cdot\sigma c,\qquad c=-\frac\lambda U\cdot(\sigma a-\sigma b+\sigma c).
\end{equation}
Here the letter $b$ denotes the coefficient of $x$, and $b(x)=-x^2/U$ is the function of the base datum.

\begin{lemma}\label{p7:lem:K4.2}
The system~\eqref{p7:eq:K4.1} has no solution $(a,b,c)\in F^3$ for $(\iota,\lambda)=(1,1)$, nor, if $m\ge1$, for $(\iota,\lambda)=(U_1,d)$.
\end{lemma}

\begin{proof}
Let $v=\min(v_1(a),v_1(b),v_1(c))$.
The elements $U$ and $\iota$ of $O_1$ are units, with classes $u_0$ and $\bar\iota\in\{1,u_1\}$, and $\bar\iota\in k_0^\times$.

\emph{Case $v<0$.}
Write $(a,b,c)=(z-1)^v(a',b',c')$.
Since $\sigma((z-1)^vy)=(z-1)^v\varepsilon^v\sigma y$, dividing~\eqref{p7:eq:K4.1} by $(z-1)^v$ and reducing gives a nonzero $(\bar a,\bar b,\bar c)\in k_1^3$.
It solves~\eqref{p7:eq:K4.1} over the reduced base datum with $\iota$ replaced by $0$ and $\lambda$ by $\lambda'=\lambda d^v$.
Equivalently $\bar s=\bar a+\bar bx+\bar cx^2\ne0$ satisfies $\bar s=\lambda'\cdot b\cdot\sigma_0\bar s$ over $(k_1,T^*,u_0)$.
This is impossible by Corollary~\ref{p7:cor:K3.2} with $n=1$.

\emph{Case $v\ge0$.}
Reducing, $(\bar a,\bar b,\bar c)\in k_1^3=k_0(u_0)^3$ solves~\eqref{p7:eq:K4.1} with $U,\iota,\sigma$ replaced by $u_0,\bar\iota,\bar\sigma=T^*$.
For a monic irreducible $q\in k_0[u_0]$ let $\bar\sigma q=q^\theta(u_0-1)$.
Then $\ord_{\bar\sigma q}(\bar\sigma f)=\ord_qf$.
The $\bar\sigma^Nq$ for $N\in\Z$ are pairwise distinct.
Indeed, if $\bar\sigma^Nq=q$ with $N\ne0$, the coefficients of $u_0^{e-1}$, $e=\deg q$, give $q_1-\theta^Nq_1=-Ne$, against Lemma~\ref{p7:lem:K2.2}.
Let $q_0=u_0$ and let $\Pi$ be the finite set of $q$ at which one of $\bar a,\bar b,\bar c$ has a pole.
The system~\eqref{p7:eq:K4.1} gives $\Pi\subset\bar\sigma\Pi\cup\{q_0\}$.
Solving~\eqref{p7:eq:K4.1} in the form
\[
\bar\sigma\bar c=-\frac{\bar a}{\lambda u_0},\qquad \bar\sigma\bar b=\frac{\bar\iota/u_0-\bar b}\lambda+2\bar\sigma\bar c,\qquad \bar\sigma\bar a=-\frac{u_0\bar c}\lambda+\bar\sigma\bar b-\bar\sigma\bar c
\]
gives $\bar\sigma\Pi\subset\Pi\cup\{q_0\}$.
Suppose $q\in\Pi$.
The $\bar\sigma^kq$ ($k\ge0$) are distinct and $\Pi$ is finite.
So there is a largest $k$ with $q,\dots,\bar\sigma^kq\in\Pi$.
Then $\bar\sigma^{k+1}q\in(\Pi\cup\{q_0\})\setminus\Pi$, so $\bar\sigma^{k+1}q=q_0$, and $q'=\bar\sigma^{-1}q_0=u_0+1\in\Pi$.
From $\Pi\subset\bar\sigma\Pi\cup\{q_0\}$ and $u_0+1+i\ne q_0$ it follows that $u_0+2,u_0+3,\dots\in\Pi$.
These are infinitely many.
So $\Pi=\emptyset$ and $\bar a,\bar b,\bar c\in k_0[u_0]$.
But then the second equation gives $\bar\iota/u_0=\bar b+\lambda\bar\sigma\bar b-2\lambda\bar\sigma\bar c\in k_0[u_0]$, which is false.
\end{proof}

\begin{proposition}\label{p7:prop:K4.3}
For basic $l$ with first coordinate $l_1\le m$ there is no $s\in\mathbb E_{\{0\}}=F(x_0)$ with $s=a_l+b_l\cdot\sigma_0s$.
\end{proposition}

Here $x_0$ is the variable $x$ of the base datum, which stands for $K=X_0$.

\begin{proof}
By Lemma~\ref{p7:lem:K4.1} such an $s$ is a polynomial $a+bx+cx^2$ with $a,b,c\in F$.
Its coefficients solve~\eqref{p7:eq:K4.1} with $(\iota,\lambda)=(1,1)$ for $l=(0,1)$ and $(\iota,\lambda)=(U_1,d)$ for $l=(1,0)$.
This is excluded by Lemma~\ref{p7:lem:K4.2}.
\end{proof}

\subsubsection*{The independence theorem for the M\"obius fiber}

We now prove Theorem~\ref{thm:families}(c): the functions $z$, $\delta^aU$ and $\delta^a\partial_c^iK_c|_{c=0}$, for all $a,i\ge0$, are algebraically independent over $\C$.

\begin{proof}[Proof of Theorem~\ref{thm:families}\textup{(c)}]
Take $\tau=\sigma$.
The fiber is $\sigma K=U/K-1$ over $\Lambda_U$, and the jets satisfy~\eqref{p7:eq:K1.3}.
This is~\eqref{p7:eq:4.1} with $\kappa=1/d$.
A finite subset of $\PP^1(\overline{\Lambda_U})$ lies in $\PP^1(\Omega)$ for the field $\Omega$ attached to some $m$.
So by Proposition~\ref{p7:prop:K2.5} the fiber has no finite invariant set: it is of type (G0).
By Corollary~\ref{p7:cor:K2.6}, $K$ is transcendental over every $\C(z,U_0,\dots,U_m)$. The field $\Lambda_U$ is algebraic over the union of these fields, so $K$ is transcendental over $\Lambda_U$, in particular $K\notin\Lambda_U$.
By Theorem~\ref{p7:thm:2.5}, applied to a fiber of type (G0), $\Lambda_U(K)$ is a base.
Condition (Conn) holds by Proposition~\ref{p7:prop:4.4}(b).

For (FO$_l$), Proposition~\ref{p7:prop:4.4}(d) shows that a solution $s$ is a quadratic polynomial.
A descent from $\Lambda_U$ to $\C(z,U_0,\dots,U_m)$ reduces the question to Lemma~\ref{p7:lem:K4.2}.
Suppose a quadratic $s$ solves (FO$_l$) with coefficients in $\C(z^{1/n},U_0,\dots,U_m)$.
Then $s=(s^\sigma\circ\psi/\lambda_l-\psi_l)/\psi'$ has coefficients in $\C(z^{1/n'},U_0,\dots,U_m)$ with $n'=n/\gcd(n,d)$.
So one may assume $\gcd(n,d)=1$.
The automorphisms $g_\zeta\colon z^{1/n}\mapsto\zeta z^{1/n}$, for $\zeta^n=1$, fix the $U_a$ and satisfy $g_\zeta\circ\sigma=\sigma\circ g_{\zeta^d}$.
The map $\zeta\mapsto\zeta^d$ permutes $\mu_n$.
So the average of the $g_\zeta s$ is a solution with coefficients in $\C(z,U_0,\dots,U_m)$.
Lemma~\ref{p7:lem:K4.2} excludes this.

Theorem~\ref{thm:jets}(a) now gives the algebraic independence over $\Lambda_U$ of all $\delta^a\partial_c^iK_c|_{c=0}$.
With Theorem~\ref{thm:families}(a) this is the statement.
\end{proof}

The M\"obius fibers excluded by (G0) are decided by other results of Sections~\ref{p7:sec:7.2}--\ref{p7:sec:7.4}.
For affine fibers the jets form an affine tower over $\Lambda$, and for multiplicative fibers the logarithmic jets do (Proposition~\ref{p7:prop:4.6}).
Pairs are decided by Theorem~\ref{p7:thm:2.7}(a) and~(d).
The following examples show that for these fibers relations do occur.

\begin{example}\label{p7:ex:5.4}
(1) Let $d=2$ and $Y=U+2Y(z^2)$.
This fiber is affine, with constant multiplier $2=d$, over $\Zalg(U)$.
Proposition~\ref{p7:prop:3.7} gives the relation from $h=-U$: $Y-2U_1+U\in\C$.

(2) The fiber $Y\cdot(U-z)=U\cdot\sigma Y$ is multiplicative, and its solution $Y=U$ lies in $\Lambda_U$.
\end{example}

\subsection{The affine fiber}\label{p7:sec:7.5.9}

The fiber $V=1+U\cdot\sigma V$ is affine over $\Lambda_U$, and its multiplier $U$ is not constant.
The decoupled case does not apply.
The proof follows the affine tower lemma, Proposition~\ref{p7:prop:3.6}, by hand.

We now prove Theorem~\ref{thm:families}(d). The series $V\in\Z[[z]]$ with $V=1+U\cdot\sigma V$ exists and is unique, since the coefficient of $z^n$ on the right involves only coefficients of $V$ of index less than $n$.

\begin{proof}[Proof of Theorem~\ref{thm:families}\textup{(d)}]
By Theorem~\ref{thm:families}(a), $z,U_0,\dots,U_m$ are algebraically independent.
Put $F_B:=\C(z)(U_b:b\in B)$. By Lemma~\ref{p7:prop:5.1}, for $a\notin B$ no $s\in F_B$ satisfies $s=z+d^a\sigma s$.

\emph{Claim: for every finite $B\ni0$ no $s\in F_B$ satisfies $s=1+U_0\cdot\sigma s$.}
The proof is by induction on $|B|$.

Let $B=\{0\}$.
Then $F_B=\C(z)(T)$ with $T=U_0$ and $\hat\sigma T=T-z$, where $\hat\sigma$ denotes $\sigma$ on $F_B$.
Write $s=N/D$ in lowest terms, with $D$ monic of degree $q$ in $T$.
The map $\hat\sigma$ preserves B\'ezout identities.
So $(N-D)/D=T\cdot\hat\sigma N/\hat\sigma D$ gives $D=\hat\sigma D/\gcd(T,\hat\sigma D)$, hence $D=\hat\sigma D$.
If $q\ge1$, write $D=T^q+\delta_1T^{q-1}+\cdots$.
The coefficients of $T^{q-1}$ give $x=z+\sigma x$ for $x=-\delta_1/q\in\C(z)$, against $(S_\emptyset)$.
So $s$ is a polynomial of degree $p$ in $T$, while $1+T\cdot\hat\sigma s$ has degree $p+1$.
This is a contradiction.

Let $|B|\ge2$.
Pick $b\in B\setminus\{0\}$ and put $B'=B\setminus\{b\}$.
Then $F_B=F_{B'}(T)$ with $T=U_b$ and $\hat\sigma T=(T-z)/d^b$.
As before $D=d^{bq}\hat\sigma D$, and $q\ge1$ gives $x=z+d^b\sigma x$ in $F_{B'}$, against $(S_{B'})$.
So $s=\sum_{i\le p}s_iT^i$.
If $p=0$, then $s\in F_{B'}$, against the induction hypothesis.
If $p\ge1$, the coefficients of $T^p$ give $s_p=d^{-bp}\cdot U_0\cdot\sigma s_p$, with $s_p\ne0$ a Laurent series.
Comparing orders gives $\ord s_p=1+d\cdot\ord s_p$.
This is impossible for $d\ge3$.
For $d=2$ it gives $\ord s_p=-1$, and the leading coefficients give $1=d^{-bp}$, which is false.
This proves the claim.

Suppose $V$ were algebraic over $\mathbb F_m=F_{\{0,\dots,m\}}$, with minimal polynomial $X^e+r_1X^{e-1}+\cdots$.
Apply $\sigma$ and use $\sigma V=(V-1)/U_0$, as in the proof of Proposition~\ref{p7:prop:3.6}.
This gives $s=-r_1/e\in\mathbb F_m$ with $s=1+U_0\sigma s$, against the claim.
So $z,U_0,\dots,U_m,V$ are algebraically independent.
\end{proof}
\section{Non-triangular towers}\label{sec:blocks}

This section proves parts (e)--(g) of Theorem~\ref{thm:families}. The three
towers are not triangular in any order of the coordinates, so
Theorem~\ref{p7:thm:B} does not apply to them. In all three, growth along the
real axis excludes transcendence degree $0$. For the coupled quadratic system
transcendence degree $1$ is excluded through the symmetries of the system.
For the two towers of (f) and (g) it is excluded by a count of pole orders at
a place at infinity of a plane curve. This count uses no automorphism preserving
$\mathcal Z$, so it works for $p=z^k+z^d$ as well as for $p=z^d$, with one
proof.

\subsection{The coupled quadratic system}\label{p7:sec:7.5.8}

The proof uses two symmetries: the sign change $Y\mapsto-Y$, which the
transport ignores, and the translation along $(1,1)$ induced by $z\mapsto\omega
z$. A first example shows that such a system can be degenerate.

\begin{example}\label{p7:ex:7.5.8}
Let $A=z+B(z^d)^2$ and $B=z+A(z^d)\cdot B(z^d)$ in $z\C[[z]]$. Then $g=A-B$
satisfies $g=-\sigma B\cdot\sigma g$. If $g\ne0$, then $\ord g=d+d\cdot\ord
g$, so $\ord g=-d/(d-1)<0$, which is impossible. So $A=B$, both equal the
solution of $G=z+G(z^d)^2$, and $z,A,B$ are dependent.
\end{example}

The system of Theorem~\ref{thm:families}(e) is
\begin{equation}\label{p7:eq:N6.1}
A(z)=z+A(z^d)^2+B(z^d)^2,\qquad B(z)=z+A(z^d)\cdot B(z^d),\qquad A,B\in z\Z[[z]],
\end{equation}
with transport $\varphi=(z+Y_A^2+Y_B^2,\ z+Y_AY_B)$. Write $A_1=\sigma A$,
$B_1=\sigma B$ and $w=(A,B)$.

\begin{lemma}\label{p7:lem:7.5.8}
The system \eqref{p7:eq:N6.1} has a unique solution $A,B\in z\C[[z]]$, and
$A,B\in z\Z_{\ge0}[[z]]$. The series $A$ and $B$ converge on $|z|<1$.
\end{lemma}

\begin{proof}
The coefficient of $z^n$ on the right of \eqref{p7:eq:N6.1} involves only
coefficients of index at most $n/d<n$. So the recursion determines $A$ and
$B$ uniquely, with nonnegative integer coefficients. The sum
$S=A+B=2z+A_1^2+B_1^2+A_1B_1$ is dominated coefficientwise by the solution
$T$ of $T=2z+\sigma T^2$. This follows by induction on the coefficient
index, since $A_1^2+B_1^2+A_1B_1\le(A_1+B_1)^2$ coefficientwise. The Picard
iterates $T^{(0)}=0$, $T^{(k+1)}=2z+(\sigma T^{(k)})^2$ increase
coefficientwise to $T$. By induction $T^{(k)}(x)\le4x$ on $[0,1/2]$, because
$2x+16x^{2d}\le4x$ there. Put $M_0=2$ and $M_{m+1}=2+M_m^2$. Then
$T^{(k)}\le M_m$ on $[0,2^{-1/d^m}]$, by induction on $m$ and $k$. So $T$,
$A$ and $B$ converge on $|z|<1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:families}\textup{(e)}]
\emph{Transcendence degree $0$ is impossible.}
The function $A$ is increasing on $(0,1)$, and $A(x)\ge x+A(x^d)^2$.
If $A$ were bounded with supremum $a_*$, then $a_*\ge1+a_*^2$, which is impossible.
So $A(x_0)\ge2$ for some $x_0<1$, $A(x_0^{1/d^k})\ge2^{2^k}$, and $\log A(x)\ge c\cdot(1-x)^{-\log_d2}$ along this sequence.
A function algebraic over $\C(z)$ and analytic on $(0,1)$ is $O((1-x)^{-\kappa})$ as $x\to1$ for some $\kappa$, by its Puiseux expansion at $1$.
So $A$ is transcendental over $\C(z)$.

\emph{Transcendence degree $1$ is impossible.}
Suppose that $\trdeg_{\C(z)}\C(z)(A,B)=1$.
Put $K_0=\C(z)$ and $V=(V_A,V_B)$.
The ideal $\mathfrak p=\{P\in K_0[V]:P(w)=0\}$ is prime of height $1$, so $\mathfrak p=(P)$ with $P$ irreducible of total degree $D\ge1$.

\emph{Step 1: $P^\sigma$ is irreducible over $K_0$ and divides $P\circ\varphi$.}
Let $\mathfrak q\subset K_0[Y]$ be the ideal of $\sigma w=(A_1,B_1)$.
The group $\mu_d$ acts on $\C((z))$ by $z\mapsto\zeta z$, with fixed field $\C((z^d))$, which contains $A_1$ and $B_1$.
It acts on $K_0$ with fixed field $\C(z^d)$.
The ideal $\mathfrak q$ is stable under this action, so it is generated by $\mathfrak q\cap\C(z^d)[Y]$, by Galois descent \cite[Lemma~2.3.8]{GilleSzamuely06}.
The map $\sigma\colon K_0\to\C(z^d)$ is an isomorphism carrying $w$ to $\sigma w$, so $\mathfrak q\cap\C(z^d)[Y]=(P^\sigma)$.
Hence $\mathfrak q=(P^\sigma)$, and $P^\sigma$ is irreducible in $K_0[Y]$.
Since $P(\varphi(\sigma w))=P(w)=0$, $P^\sigma$ divides $P\circ\varphi$.
The top forms $\varphi^{\mathrm{top}}=(Y_A^2+Y_B^2,\ Y_AY_B)$ have no common zero.
So $P\circ\varphi$ has degree $2D$, with top form $P^{\mathrm{top}}\circ\varphi^{\mathrm{top}}$.

\emph{Step 2: $P(-V)=(-1)^D\cdot P(V)$.}
Since $\varphi(-Y)=\varphi(Y)$, $P^\sigma(-Y)$ also divides $P\circ\varphi$.
Suppose that $P^\sigma(-Y)$ is not associate to $P^\sigma(Y)$.
Then $P\circ\varphi=c\cdot P^\sigma(Y)\cdot P^\sigma(-Y)$ with $c\in K_0^\times$, and on top forms $P^{\mathrm{top}}\circ\varphi^{\mathrm{top}}=\pm c\cdot(P^{\sigma,\mathrm{top}})^2$.
Let $S\subset\PP^1(\bar K_0)$ be the zero set of the binary form $P^{\mathrm{top}}$.
It is nonempty since $D\ge1$.
Let $q$ be the map $[Y_A:Y_B]\mapsto[Y_A^2+Y_B^2:Y_AY_B]$, that is, $q(\xi)=\xi+1/\xi$, of degree $2$ with critical values $\pm2$.
The zero set of the left side is $q^{-1}(S)$, with $2|S|-|S\cap\{\pm2\}|$ points.
The zero set of the right side is $\bar\sigma(S)$ for an extension $\bar\sigma$ of $\sigma$ to $\bar K_0$, with $|S|$ points.
So $S\subset\{2,-2\}\subset\PP^1(\C)$ and $\bar\sigma(S)=S$, and $q^{-1}(S)\subset\{1,-1\}$ is disjoint from $S$.
This is a contradiction.
So $P^\sigma(-Y)=u\cdot P^\sigma(Y)$, with $u=(-1)^D$ by the top forms, and $P(-V)=(-1)^D\cdot P(V)$.

\emph{Step 3: translation invariance.}
Let $\omega\ne1$ with $\omega^d=1$, and let $\iota$ be the automorphism $z\mapsto\omega z$ of $\C((z))$.
By \eqref{p7:eq:N6.1}, $\iota(A)=A+(\omega-1)z$ and $\iota(B)=B+(\omega-1)z$.
So $\iota(w)=w+\beta\cdot a$ with $a=(1,1)$ and $\beta=(\omega-1)z$.
Applying $\iota$ to $P(w)=0$ shows that $P^\iota(V+\beta\cdot a)$ lies in $\mathfrak p$.
It is irreducible of degree $D$, so $P^\iota(V+\beta\cdot a)=c_2\cdot P(V)$ with $c_2\in K_0^\times$.
Replace $V$ by $-V$ and use Step~2 for $P$ and for $P^\iota$.
This gives $P^\iota(V-\beta\cdot a)=c_2\cdot P(V)$.
So $P^\iota(V+2\beta\cdot a)=P^\iota(V)$, that is, $P(V+h\cdot a)=P(V)$ with $h=\iota^{-1}(2\beta)\ne0$.
Then $P(V+kh\cdot a)=P(V)$ for all integers $k$, so $P(V+\theta\cdot a)=P(V)$ identically in a variable $\theta$.

\emph{Step 4: contradiction.}
So $P=p_0(V_A-V_B)$ for a polynomial $p_0$ in one variable, and $A-B$ is algebraic over $K_0$.
Now $A-B=\sigma(Q(w))$ with $Q=V_A^2-V_AV_B+V_B^2$.
So $Q(w)$ is algebraic over $K_0$, because $\sigma^{-1}\colon\C((z^d))\to\C((z))$ is an isomorphism mapping $\C(z^d)$ onto $\C(z)$.
So there is $0\ne m\in K_0[X]$ with $m(Q(V))\in\mathfrak p=(P)$.
Take $v_0\in\bar K_0^2$ with $P(v_0)=0$.
By Step~3, $P(v_0+\theta\cdot a)=0$ for all $\theta\in\bar K_0$, so $m(Q(v_0+\theta\cdot a))=0$ for all $\theta$.
So the polynomial $Q(v_0+\theta\cdot a)=Q(a)\cdot\theta^2+\cdots$ takes finitely many values, and it is constant.
But $Q(a)=Q(1,1)=1$.
This is a contradiction.
So the transcendence degree is $2$.
\end{proof}

\subsection{Pole orders under a H\'enon-type map}\label{sec:poleorders}

The next lemma counts pole orders. It is stated for pairs of integers, and
the situation it describes follows the statement.

\begin{lemma}[pole orders under a H\'enon-type map]\label{p7:lem:H}
Let $s\ge1$, $m=2s$ and $D_0\ge1$. Let $(A_l,B_l)_{l\ge0}$ be pairs of
integers with $\max(A_0,B_0)>0$ and $A_0,B_0\le D_0$. Assume that for every
$l$ there are a real number $A'_l$ and an integer $e_l\in\{1,\dots,s\}$ with
\begin{gather*}
(A_{l+1},B_{l+1})=\Bigl(\frac{A'_l}{e_l},\ \frac{s\cdot A_l}{e_l}\Bigr),\\
A'_l=\max(B_l,m\cdot A_l)\ \text{if }B_l\ne m\cdot A_l,\qquad A'_l\le m\cdot A_l\ \text{if }B_l=m\cdot A_l .
\end{gather*}
Then $\max(A_l,B_l)>0$ for every $l$, and there is $l_0\le\log_2D_0+2$ such
that $A_l\ge2^{l-l_0}$ for all $l\ge l_0$.
\end{lemma}

The rule describes the following situation.
Let $v$ be a discrete valuation of a field $\mathbb F$, trivial on a subfield $\Bbbk$.
Let $u_1,u_2\in\mathbb F$ with $(A,B)=(-v(u_1),-v(u_2))$, let $c\in\Bbbk$ and $\epsilon,\epsilon'\in\{1,-1\}$, and put $h(u)=(c+\epsilon\cdot u_2+\epsilon'\cdot u_1^m,\ u_1^s)$.
When $\max(A,B)>0$, minus the valuations of the two coordinates of $h(u)$ are $(A',sA)$ with $A'$ as stated.
Indeed $\max(B,mA)>0$ is then the largest pole order, $c$ has pole order $0$, and cancellation is possible only when $B=mA$.
Division by $e$ corresponds to passing to a subfield over which $v$ has ramification index $e$.

\begin{proof}
Call a pair $(A,B)$ of type~(1) if $A>0$ and $mA>B$, of type~(2) if $B>0$ and $B>mA$, and of type~(3) if $B=mA>0$.
A pair with $\max(A,B)>0$ has exactly one type.
Indeed, if $mA>B$ and $A\le0$ then $B<0$, and if $B>mA$ and $B\le0$ then $A<0$.

Type~(1): $(A_{l+1},B_{l+1})=(mA/e,sA/e)$.
This is again of type~(1), since $m\cdot mA>sA$.
Moreover $A_{l+1}=mA/e\ge2A$ because $e\le s=m/2$.

Type~(2): $(A_{l+1},B_{l+1})=(B/e,sA/e)$ with $B/e>0$ and $m\cdot B>sA$.
The last inequality is clear if $A\le0$, and if $A>0$ then $mB>m^2A>sA$.
So the new pair is of type~(1), and $A_{l+1}$ is a positive integer.

Type~(3): $B_{l+1}=sA/e>0$ and $A_{l+1}=A'/e\le mA/e$.
If $A'>A/2$, the new pair has type~(1), since $m\cdot A'>sA$ and $A'>0$, and $A_{l+1}$ is a positive integer.
If $A'<A/2$, it has type~(2), since $sA>mA'$.
If $A'=A/2$, it has type~(3), and $A_{l+1}=A/(2e)\le A/2$.

So the types along the sequence are as follows: type~(3) for the first $m_0\ge0$ steps, then possibly one step of type~(2), then type~(1) forever.
During the steps of type~(3), $A$ is a positive integer, $A_0=B_0/m\le D_0/2$, and $A$ is at least halved at each step.
So $m_0\le\log_2D_0$.
Hence $\max(A_l,B_l)>0$ for every $l$.
At the first index $l_0\le m_0+1$ of type~(1), $A_{l_0}\ge1$, and from then on $A$ at least doubles.
\end{proof}

\subsection{The transformation and the series}\label{sec:pseries}

From now on $p$ is either $z^d$ with $d\ge2$, or $z^k+z^d$ with $d>k\ge2$. In
both cases $k$ denotes the local degree of $p$ at $0$, so $k=d$ for $p=z^d$.
From here to the end of the section $\sigma g=g\circ p$. For $p=z^d$ this is
the substitution of the rest of the paper.

\begin{lemma}\label{p8:lem:6.1}\leavevmode
\begin{enumerate}
\item[(a)] The polynomial $p$ has nonnegative integer coefficients, and it is
increasing and convex on $[0,\infty)$. There is a unique $z_*\in(1/2,1]$ with
$p(z_*)=z_*$. One has $p(x)<x$ on $(0,z_*)$, and $\mu_*:=p'(z_*)>1$. For
$p=z^d$, $z_*=1$ and $\mu_*=d$.
\item[(b)] For $0<|z|<z_*$ one has $|p(z)|\le p(|z|)<|z|$. For $0\le x\le1/2$
one has $p(x)\le2x^2\le x$ and $p(p(x))\le8x^4$.
\item[(c)] For $x_0\in(0,z_*)$ let $q_m\in(0,z_*)$ be the point with
$p^m(q_m)=x_0$. Then $q_m$ increases to $z_*$, and $z_*-q_m\ge\mu_*^{-m}(z_*-x_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $p=z^d$ this is clear. Let $p=z^k+z^d$. The function
$p(x)/x=x^{k-1}+x^{d-1}$ is increasing on $(0,\infty)$. At $x=1/2$ it is at
most $1/2+1/4$, since $k\ge2$ and $d\ge3$, and at $x=1$ it equals $2$. So
$z_*\in(1/2,1)$ exists, is unique, and $p(x)<x$ on $(0,z_*)$. Moreover
$p'(z_*)=kz_*^{k-1}+dz_*^{d-1}=k+(d-k)z_*^{d-1}>1$.

(b) The first statement holds because $p$ has nonnegative coefficients. For
$0\le x\le1/2$, $x^d\le x^2$ and $x^k+x^d\le2x^2\le x$. Then
$p(p(x))\le2p(x)^2\le8x^4$.

(c) The map $p$ is an increasing bijection of $[0,z_*]$ onto itself. So
$q_m$ exists, and $q_m>q_{m-1}$ because $p(x)<x$. The limit is a fixed point
of $p$ in $(0,z_*]$, which is $z_*$. Since $p'$ is increasing,
$z_*-q_{m-1}=p(z_*)-p(q_m)\le\mu_*(z_*-q_m)$.
\end{proof}

\begin{lemma}\label{p8:lem:6.2}\leavevmode
\begin{enumerate}
\item[(a)] The equation $F(z)=z+F(p(z))^2+F(p(p(z)))$ has a unique solution
$F\in z\C[[z]]$, and $F\in z\Z_{\ge0}[[z]]$. It converges on $|z|<z_*$. On
$(0,z_*)$ it is increasing, and $F(x)\ge x+F(p(x))^2$.
\item[(b)] The system
\begin{equation}\label{p7:eq:H5.1}
A(z)=z-1+B(p(z))+A(p(z))^4,\qquad B(z)=A(p(z))^2,\qquad A(0)=B(0)=1,
\end{equation}
has a unique solution in $\C[[z]]^2$, and $A-1,B-1\in z\Z_{\ge0}[[z]]$. The
series $A$ and $B$ converge on $|z|<z_*$. On $(0,z_*)$ they are increasing,
$B\ge1$, and $A(x)\ge x+A(p(x))^4>1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $p$ has order $k\ge2$ at $0$, the coefficient of $z^n$ on the right
involves only coefficients of $F$ of index at most $n/k<n$. So $F$ exists and
is unique, and its coefficients are nonnegative integers, because $p$ has
nonnegative integer coefficients. The iterates $F^{(0)}=0$,
$F^{(i+1)}=z+(F^{(i)}\circ p)^2+F^{(i)}\circ p\circ p$ increase
coefficientwise to $F$. On $[0,1/4]$, Lemma~\ref{p8:lem:6.1}(b) gives
$p(x)\le x$, and $F^{(i)}(y)\le2y$ for $y\in[0,1/4]$ implies
$F^{(i+1)}(x)\le x+16x^4+16x^4\le2x$. Put $M_0=1$ and $M_{m+1}=1+M_m+M_m^2$,
and let $q_m$ be as in Lemma~\ref{p8:lem:6.1}(c) for $x_0=1/4$. For $x\in[0,q_m]$
the points $p(x)$ and $p(p(x))$ lie in $[0,q_{m-1}]$. So, by induction on $m$
and $i$, $F^{(i)}\le M_m$ on $[0,q_m]$. Since $q_m\to z_*$ and the coefficients
are nonnegative, $F$ converges on $|z|<z_*$. It is increasing on $(0,z_*)$,
and $F(x)\ge x+F(p(x))^2$ because $F(p(p(x)))\ge0$.

(b) Write $A=1+a$ and $B=1+b$. Since $(A\circ p)^4=B^2$, the system reads
$b=2(a\circ p)+(a\circ p)^2$ and $a=z+b\circ p+2b+b^2$. The coefficient $b_n$
involves the $a_i$ with $i\le n/k<n$. The coefficient $a_n$ involves $b_n$,
the $b_i$ with $i<n$, and the $b_i$ with $i\le n/k$. So the coefficients are
determined in the order $b_1,a_1,b_2,a_2,\dots$, and they are nonnegative
integers.

The map $\mathcal T(A):=z-1+(A\circ p\circ p)^2+(A\circ p)^4$ is monotone for
the coefficientwise order on series with nonnegative coefficients. One has
$\mathcal T(1)=1+z\ge1$, and the iterates $A^{(i)}:=\mathcal T^i(1)$ increase
coefficientwise to $A$. Let $0\le x\le1/40$. By Lemma~\ref{p8:lem:6.1}(b),
$p(x)\le2x^2$ and $p(p(x))\le8x^4$. Assume that $A^{(i)}(y)\le1+2y$ for
$y\in[0,1/40]$. Then
\[
A^{(i+1)}(x)\le x-1+(1+16x^4)^2+(1+4x^2)^4\le1+x+0.001x+0.41x\le1+2x .
\]
Here $(1+16x^4)^2\le1+33x^4$ with $33x^3\le0.001$, and
$(1+4x^2)^4\le\exp(16x^2)\le1+16.4x^2$ with $16.4x\le0.41$. So
$A^{(i)}\le1.05$ on $[0,1/40]$ for all $i$. Let $q_m$ be as in
Lemma~\ref{p8:lem:6.1}(c) for $x_0=1/40$, and put $M_0=1.05$ and
$M_{m+1}=2M_m^4$. For $x\in[0,q_m]$ the points $p(x)$ and $p(p(x))$ lie in
$[0,q_{m-1}]$, and $A^{(i+1)}(x)\le x-1+M_{m-1}^2+M_{m-1}^4\le2M_{m-1}^4$. So
$A^{(i)}\le M_m$ on $[0,q_m]$ for all $i$, by induction. Hence $A$ converges
on $|z|<z_*$, and so does $B=(A\circ p)^2$, by Lemma~\ref{p8:lem:6.1}(b).
On $(0,z_*)$ the series are increasing, $B\ge1$ and $B\circ p\ge1$. So
$A(x)\ge x+A(p(x))^4>1$.
\end{proof}

\subsection{Independence}\label{sec:fgindep}

The two towers are handled by one proof. Growth along the real axis excludes
algebraic functions. A relation of transcendence degree $1$ gives a plane
curve, and its transforms under the substitution $\sigma$ are curves of
bounded degree carried into each other by the transport. Over $p=z^d$ one
could identify these curves by Galois descent. Over a general $p$ there is no
group, and a divisibility of ideals is enough. The pole orders at a place at
infinity then grow by Lemma~\ref{p7:lem:H}, while the degrees stay bounded.

\begin{proof}[Proof of Theorem~\ref{thm:families}\textup{(f)} and \textup{(g)}]
Let $K_0:=\C(z)$ and let $\overline K_0$ be an algebraic closure. For (f) put
$w:=(F,F\circ p)$ and $\varphi_c(Y_1,Y_2):=(c+Y_2+Y_1^2,\ Y_1)$. For (g) put
$w:=(A,B)$ and $\varphi_c(Y_1,Y_2):=(c-1+Y_2+Y_1^4,\ Y_1^2)$. In both cases
$w=\varphi_z(\sigma w)$ and $\sigma^{l-1}w=\varphi_{p^{l-1}(z)}(\sigma^lw)$.
Let $f_1$ be the first coordinate of $w$, that is, $F$ or $A$.

\emph{Step 1: $f_1$ is transcendental over $K_0$.} For (f), $F$ is unbounded
on $(0,z_*)$. Indeed, a supremum $b$ would satisfy $b\ge z_*+b^2$ by
Lemma~\ref{p8:lem:6.2}(a), which is impossible since $b-b^2\le1/4<z_*$. So
$F(x_0)\ge2$ for some $x_0\in(0,z_*)$. Let $q_m$ be as in
Lemma~\ref{p8:lem:6.1}(c). Then $F(q_m)\ge F(q_{m-1})^2$, so $\log F(q_m)\ge
2^m\log2$. For (g), $A(q_m)\ge A(q_{m-1})^4$ by Lemma~\ref{p8:lem:6.2}(b), so
$\log A(q_m)\ge4^m\log A(x_0)$ with $\log A(x_0)>0$. In both cases $z_*-q_m\ge
c\,\mu_*^{-m}$ with $c>0$. Along $q_m\to z_*$ this gives $\log
f_1(x)\ge c'(z_*-x)^{-\log2/\log\mu_*}$ with $c'>0$. A function algebraic over
$\C(z)$ and analytic on $(0,z_*)$ is $O((z_*-x)^{-\kappa})$ as $x\to z_*$ for
some $\kappa$, by its Puiseux expansion at $z_*$. So $f_1$ is transcendental,
and $\trdeg_{K_0}K_0(w)\ge1$.

\emph{Step 2: the ideals of the points $\sigma^lw$.} Suppose that
$\trdeg_{K_0}K_0(w)=1$. The ideal of $w$ in $K_0[Y_1,Y_2]$ is $(P)$, with $P$
irreducible of total degree $D_0\ge1$. For $l\ge0$ let $\mathfrak q_l$ be the
ideal of $\sigma^lw$ in $K_0[Y_1,Y_2]$. The map $\sigma^l$ is an isomorphism
of $K_0$ onto $\C(p^l(z))$ that carries $w$ to $\sigma^lw$. So
$\trdeg_{\C(p^l(z))}\C(p^l(z))(\sigma^lw)=1$. Since $K_0$ is algebraic over
$\C(p^l(z))$, it follows that $\trdeg_{K_0}K_0(\sigma^lw)=1$ and
$\mathfrak q_l=(P_l)$ with $P_l$ irreducible. The polynomial $P^{\sigma^l}$,
with $\sigma^l$ applied to the coefficients, has total degree $D_0$ and
vanishes at $\sigma^lw$. So $P_l$ divides it, and $1\le\deg P_l\le D_0$. Let
$\mathcal C_l\subset\mathbb A^2(\overline K_0)$ be the zero set of $P_l$. It is
a reduced curve of degree at most $D_0$.

\emph{Step 3: the maps.} Put $h_l:=\varphi_{p^{l-1}(z)}$. The polynomial
$P_{l-1}\circ h_l$ vanishes at $\sigma^lw$, so it lies in $(P_l)$. Hence
$h_l$ maps $\mathcal C_l$ into $\mathcal C_{l-1}$. For (f), $h_l$ is a
polynomial automorphism of $\mathbb A^2$. For (g) its fibers have at most $2$
points, since $Y_1^2$ and then $Y_2$ are determined. In both cases $h_l$ is
nonconstant on every irreducible component $\mathcal C'$ of $\mathcal C_l$.
The closure of $h_l(\mathcal C')$ is an irreducible component $\mathcal C''$
of $\mathcal C_{l-1}$, and $\overline K_0(\mathcal C')$ has degree $1$, for
(f), or at most $2$, for (g), over $h_l^*\overline K_0(\mathcal C'')$. A place
$v$ of $\mathcal C'$ lies over a place $u$ of $\mathcal C''$ with ramification
index $e=1$ for (f) and $e\in\{1,2\}$ for (g), and $v(h_l^*g)=e\cdot u(g)$.

\emph{Step 4: a place at infinity.} Fix $j\ge1$, a component $\mathcal C'_j$
of $\mathcal C_j$, and a place $v_j$ of it at which one of the coordinate
functions has a pole. Let $\mathcal C'_{j-i}$ be the successive images and
$v_{j-i}$ the places below, normalized with value group $\Z$. Let
$(A_i,B_i)$ be the pole orders at $v_{j-i}$ of the coordinates $(Y_1,Y_2)$ of
$\mathcal C'_{j-i}$. The pole order of a coordinate function at a place of an
irreducible plane curve is at most its degree as a function, which is at
most the degree of the curve. So $A_i,B_i\le D_0$. The coordinates of
$\mathcal C'_{j-i-1}$, pulled back, are $\varphi_c(Y_1,Y_2)$ with
$c=p^{j-i-1}(z)\in\overline K_0$, a constant of the function field. This is
the rule of Lemma~\ref{p7:lem:H} with $\epsilon=\epsilon'=1$, with $s=1$,
$m=2$ for (f), and with $s=2$, $m=4$ for (g). By that lemma, each $v_{j-i}$ is
again a place at which a coordinate has a pole.

\emph{Step 5.} Lemma~\ref{p7:lem:H} gives $A_j\ge2^{j-l_0}$ with $l_0\le
\log_2D_0+2$. This contradicts $A_j\le D_0$ for large $j$. So the
transcendence degree is not $1$. By Step~1 it is $2$, and $z$ and the two
coordinates of $w$ are algebraically independent over $\C$.
\end{proof}
\section{Open problems}\label{p11:sec:open}

We list three questions left open by the criterion. None of them is used in
any proof.

\begin{problem}[form conditions for the remaining signatures]\label{p11:prob:4}
Find explicit form conditions for dihedral structures with $N\le2t$, for
polyhedral structures and for nonisotrivial Latt\`es structures. For these
only the form condition of Proposition~\ref{p7:prop:2.8}(d)(ii) is proved,
and no instance with a solution outside the base is known.
\end{problem}

\begin{problem}[a bound on the iterate in the pair theorem]\label{p11:prob:5}
Find a bound on the iterate $J$ in Theorem~\ref{p7:thm:2.13}, so that the
criterion for towers becomes a finite check for all rational fibers.
\end{problem}

\begin{problem}[resonant jets]\label{p11:prob:6}
Decide the independence of mixed jets $\delta^a\partial_c^if$ when the
$\delta$-direction is resonant, that is, when $y=\delta f-s(f)\neq0$ in
Theorem~\ref{thm:jets}(b). Decide the independence of jets with resonance in
the parameter direction, where $\lambda_l=1$ and $\lc(\psi'(f))=1$. Decide
whether the case (iii) of Theorem~\ref{thm:jets}(b) occurs.
\end{problem}

In the first case the statement (G$_{I,l}$) in the proof of
Theorem~\ref{thm:jets}(a) is false for the resonant direction, since
$g=\delta y/y$ solves it. In the second case no derivation on $\Lambda$ plays
the role of $\delta$ in Step~1 of the proof of Theorem~\ref{thm:jets}(b).

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol
and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}